\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs,array}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Every large Latin square has a duplex: on a conjecture of Rodney},pdfauthor={Emma Vine},
  pdfsubject={Latin squares},
  pdfkeywords={Latin square, duplex, plex, transversal, Rodney's conjecture}}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\Crefname{section}{Section}{Sections}
\crefname{appendix}{Appendix}{Appendices}
\Crefname{appendix}{Appendix}{Appendices}
\crefname{table}{Table}{Tables}
\Crefname{table}{Table}{Tables}
\crefname{equation}{}{}
\Crefname{equation}{}{}
\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}
\DeclareMathOperator{\Real}{Re}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\pot}{pot}
\DeclareMathOperator{\cost}{cost}
\DeclareMathOperator{\cross}{cr}
\DeclareMathOperator{\lev}{lev}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\ev}{ev}

\DeclareMathOperator{\arr}{arr}
\DeclareMathOperator{\ch}{ch}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\bOne}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\tn}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\qn}[2]{\lVert#1\rVert_{/#2}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\wh}[1]{\widehat{#1}}
\newcommand{\gau}{\mathfrak g}
\newcommand{\sg}{\mathbf s}
\newcommand{\Fix}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cG}{\mathcal G}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cV}{\mathcal V}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cW}{\mathcal W}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\appref}{Appendix~\ref{sec:contour}}
\allowdisplaybreaks[1]

\newcommand{\leanabstract}{The theorem has been verified in Lean~4.}
\newcommand{\leansection}{%
\section*{Formal verification}
We used Lean 4.36.0 and Mathlib v4.36.0. The code is in the folder \path{latin-duplexes/lean} at
\url{https://github.com/emmavine/asymptotic-combinatorics}. The names below are in the namespace \texttt{LatinDuplexes}.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Declaration & Scope \\
\midrule
\Cref{thm:main} & \texttt{large\_latin\_square} & Squares with entries indexed by \texttt{Fin n} \\
\Cref{thm:main} & \texttt{large\_latin\_table} & Rows, columns, symbols in any three finite sets of equal size \\
\bottomrule
\end{tabular}
\end{center}
The first formal statement reads as follows. There is a natural number $n_0$ such that for every $n\ge n_0$ and every function
$L\colon[n]\times[n]\to[n]$ that is injective in each row and in each column, there is a finite set of pairs $(i,j)$ that contains exactly two
pairs in each row, exactly two in each column, and exactly two with $L(i,j)=s$ for each $s\in[n]$. The threshold does not depend on
$L$. Its existence is proved and no value is given. There are no further hypotheses, and the proof uses only the standard axioms of Lean, namely propositional
extensionality, choice and the soundness of quotients. The duplex of \cref{fig:example} is checked in the same files.

\emph{What is not formalized.} Only \cref{thm:main} is claimed in the form printed here. The formal proof has the same main steps, but most
lemmas are stated there in another form, often with other constants, and we do not give a correspondence for each of them. In particular \cref{thm:matchings} is not
formalized as an asymptotic formula with the exponential $\cD(B_0)$, see below. The remarks in the introduction, among them that the table of $\Z_6$ has no transversal, are not formalized.

\emph{What is reused.} The library written for this article has $206$ modules. It imports $117$ modules from the formalizations of four earlier articles of the
author, which are in the same repository. They concern the contour deformation and the expansion into words, from~\cite{Vine}, bounds for these words from the folder \path{latin-maximum}, the
localization of a coefficient from \path{steiner-matchings}, and elementary facts on incidences, phases and characters from \path{proper-plexes}. Three of the $206$ modules adapt proofs from these libraries and from \path{latin-splittings}, among them the proof of \cref{lem:sumset}.

\emph{Differences between the two proofs.}
\begin{itemize}
\item All probabilities in \cref{sec:dense,sec:selection,sec:patch} are replaced by finite sums and cardinalities. The exclusion of centres is a union of finitely many sets with
explicit bounds.
\item In \cref{sec:closing} there is no procedure. The formal proof considers the states that satisfy an invariant, with a bounded integer rank that counts
layers, phases, reductions and rounds, and takes a state of maximal rank in each layer. The bounds \eqref{eq:budget} are part of the invariant. The sets $R_i$ are cumulative there.
\item In case (R) a role cell is called poor with the threshold $n^{0.40}$ instead of $n^{0.38}$. In case (M) the constant in $\abs{k_j}t\le Ct_j$ is replaced by a small
power of $n$.
\item In \cref{sec:copies} the two laws $\mu$ and $\mu_{\mathbf t}$ are compared directly. For each law, the normalized sum over the perfect matchings is shown to be close
to $e^{-\sigma_\mu/2}\,\cD'\sum_u\lambda(u)^m$, where $\cD'$ is the sum of the coefficients of the formal series
$\cD_t$ for $B_0$. The formal proof only shows that $\abs{\cD'}$ is bounded below. The exponential of the traces does not appear, and the sign of $\cD'$ follows from the fact
that $\cP(\mu)\ge0$.
\item The hypotheses \textup{(H1)}--\textup{(H3)} are stated for a single $m$ with explicit error bounds, and not for sequences.
\item In \cref{sec:stationary} the localization uses the integral estimate of the earlier formalization, with two different radii, in place of \cref{lem:contour}.
\item The pairs in \cref{sec:words} are never enumerated. The form $\cL_h$ is a linear form on polynomials and \eqref{eq:wick} is its recursion. The
limits over $l$ and $h$ at the end are taken by dominated convergence for series indexed by $\mathbb N^2$.
\end{itemize}
}

\begin{document}
\title{Every large Latin square has a duplex: on a conjecture of Rodney}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{January 2, 2027}
\begin{abstract}
A duplex in a Latin square is a set of cells that meets each row, each
column and each symbol exactly twice. A conjecture attributed to Rodney
says that every Latin square of order at least two has a duplex. We prove this for
all sufficiently large orders. Nothing is assumed about the square,
and the threshold is not explicit. The starting point is an integer
weight on the cells, due to Pula, whose sum over each row, column and symbol is $2$.
It has one large negative entry. We replace it by a small set of
chosen cells together with a nonnegative real weight on other cells. The sums
remain the same. The replacement also has to respect, up to a tiny error, every assignment of angles
to the rows, columns and symbols in which the
three angles of each cell almost add up to a multiple of a full turn. Finally we take two
copies of each row, column and symbol, or fewer if the chosen cells already meet it. An asymptotic
formula for weighted perfect matchings of the copies yields the remaining cells of the duplex. \leanabstract
\end{abstract}
\maketitle
\section{Introduction}

\subsection{The question and the result}

A \emph{Latin square} of order $n$ is an $n\times n$ array filled with
$n$ symbols so that each symbol occurs once in each row and once in each
column. A \emph{transversal} is a set of $n$ cells that meets each row,
each column and each symbol once. Some squares have no transversal. The
addition table of $\Z_n$ has none when $n$ is even. What happens if each
row, column and symbol is to be met twice instead of once?

A \emph{duplex}, or $2$-plex, is a set of $2n$ distinct cells that meets
each row, each column and each symbol exactly twice. A conjecture
attributed to Rodney says that every Latin square of order at least two
has a duplex. We prove it for large orders.

\begin{theorem}\label[theorem]{thm:main}
There is an integer $n_0$ such that every Latin square of order
$n\ge n_0$ has a duplex.
\end{theorem}

\Cref{fig:example} shows a duplex in the addition table of $\Z_6$, which has
no transversal. Since the square is arbitrary in \cref{thm:main}, no
algebraic structure, randomness or quasirandomness is available.

\begin{figure}[ht]
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{|cccccc|}
\hline
\boxed{0}&\boxed{1}&2&3&4&5\\
\boxed{1}&\boxed{2}&3&4&5&0\\
2&3&\boxed{4}&\boxed{5}&0&1\\
3&4&\boxed{5}&\boxed{0}&1&2\\
4&5&0&1&\boxed{2}&\boxed{3}\\
5&0&1&2&\boxed{3}&\boxed{4}\\
\hline
\end{array}
\qquad\qquad
\begin{array}{|rrrrrr|}
\hline
-3&1&1&1&1&1\\
1&0&0&0&0&1\\
1&0&0&0&1&0\\
1&0&0&1&0&0\\
1&0&1&0&0&0\\
1&1&0&0&0&0\\
\hline
\end{array}
\]
\caption{Left: the addition table of $\Z_6$ and a duplex, in boxes. Each
row, column and symbol occurs twice among the boxed cells. Right: the
integer weight \eqref{eq:centre} centred at the first cell. It also has
sum $2$ on every row, column and symbol, but one entry is
negative.}\label{fig:example}
\end{figure}

\subsection{History}

Wanless~\cite{Wanless} states the conjecture as Rodney's and refers to
the \emph{CRC Handbook of Combinatorial Designs} of 1996. According to
Egan and Wanless~\cite{EWpart}, Dougherty reported in 1996 a communication
of Rodney from 1994, and attributed to him also the stronger statement
that there are $\lfloor n/2\rfloor$ disjoint duplexes. See also Halasz~\cite[Section~1.4]{Halasz}. We have not consulted
the Handbook or Dougherty's paper, and we rely on these three sources
for the attribution.

In 2002 Wanless formulated the stronger statement as two conjectures. Every
square of even order should split into duplexes, and every square of odd
order into duplexes and one transversal~\cite[Conjectures~2 and~3]{Wanless}. He
verified them up to order $8$, and proved the first for the multiplication tables of groups with a
non-trivial cyclic Sylow $2$-subgroup~\cite[Theorem~7]{Wanless}. Egan and Wanless~\cite{EWpart} verified the strong form at order
$9$. Cavenagh and Wanless~\cite{CW} recently studied partitions of
symmetric squares into symmetric duplexes.

For arbitrary squares, relaxations were known. Pula proved that every
Latin square has an integer weight with all sums equal
to $2$~\cite[Theorem~3]{Pula}. Halasz~\cite[Theorem~4.3]{Halasz} showed that for fixed $k$ and
large $n$ there is always a set of cells that contains exactly $k$ cells of each row and
column and each symbol at most $k+1$ times. In a more general hypergraph setting, Alon, Haxell,
Milojevi\'c and Verstra\"ete~\cite{AHMV} obtain all degrees in
$\{k,k+1,k+2\}$.

There has been great progress on transversals. Montgomery~\cite{M} proved that every
Latin square of large order $n$ has $n-1$ cells in different rows and
columns and with different symbols. His survey~\cite{Msurvey} describes the
history of this problem. Almost
every Latin square splits into transversals, by Bowtell and
Montgomery~\cite{BM}. We know of no way to deduce \cref{thm:main}
from these results. One would need a second set of cells that compensates the
missing ones exactly. We are not aware of an earlier proof that
every large Latin square has a duplex.

\subsection{What is not proved}
Our argument gives no explicit $n_0$. The exponents in the proof are so small that an
explicit value would be enormous and useless for computation. We say nothing about the orders below $n_0$. We
do not find two disjoint duplexes, and the conjectures on partitions
into duplexes remain open, also for large orders.

\subsection{Why two and not one}\label{sec:parity}
We call rows, columns and symbols \emph{letters}, and we regard a cell as
the set of its three letters. Suppose each letter $v$ is given an element
$\theta_v$ of $\T=\R/\Z$ such that the three values of each cell have
sum $0$. If $S$ is a set of cells meeting each letter exactly $k$ times,
then
\[
   k\sum_v\theta_v=\sum_{e\in S}\sum_{v\in e}\theta_v=0 .
\]
In the addition table of $\Z_n$ we may take
$x/n$, $y/n$ and $-z/n$ for the row $x$, the column $y$ and the symbol
$z$. The sum of all letters is then $\frac{n-1}2$ modulo $1$. If $n$ is even
this is $\frac12$, so $k$ must be even. This is the classical obstruction to
transversals.

For $k=2$ no such obstruction exists in any square. Fix a cell $f$, the
\emph{centre}, and put
\begin{equation}\label{eq:centre}
   \Phi_f(e)=\card{e\cap f}-n\bOne_{\{e=f\}} .
\end{equation}
For every letter $v$ we have $\sum_{e\ni v}\Phi_f(e)=2$. Indeed, each of the two
letters of $f$ that differ in type from $v$ lies in exactly one cell with $v$. This gives
$2$ if $v\notin f$. If $v\in f$, the letter $v$ itself contributes $n$ more, and the centre
compensates it. This is the weight of Pula~\cite[Theorem~3]{Pula}. It
yields $2\sum_v\theta_v=0$ whenever all cells have sum $0$. There is no integer
weight with sums $1$ when $n$ is even and the square is
$\Z_n$. This weight, and the use of two copies of each letter at the very end, are the points where our
proof distinguishes $2$ from $1$.

\subsection{Idea of the proof}\label{sec:idea}
Suppose that we have a real weight $q\ge0$ on the cells with sum $2$
at each letter, spread evenly enough. Replace each letter by two
copies, and each cell by the eight triples of copies above it, with
equal shares of its weight. We look for a perfect matching of the
copies, that is, for $m=2n$ disjoint triples that cover everything. Projected
to the square it meets each letter twice. It is a duplex if no cell is
used twice.

Let $\cP$ be the sum, over the perfect matchings, of the products of
the weights. An analysis by a complex Gaussian integral gives an asymptotic value of the form
\[
  \cP=(1+o(1))\,c\sum_{u}\lambda(u)^{m}\,\prod_x\ov{u_x},
\]
with an explicit $c>0$. The sum is over functions $u$ on the copies that are nearly unimodular
and for which the product over almost every triple is nearly $1$. We call
them \emph{stationary points}. The constant function gives a
positive term. The others come from \emph{phases} $\theta$, which assign
an element of $\T$ to each letter so that the sums over the
cells are close to $0$. They could cancel the main term. They do not if the
product over all copies is close to $1$. This means
\begin{equation}\label{eq:wish}
   2\sum_v\theta_v\approx\sum_e q_e\,\theta(e) ,
\end{equation}
where $\theta(e)$ is the small real number that represents the sum of $\theta$
over $e$. By \eqref{eq:centre} we have $2\sum_v\theta_v=\sum_e\Phi_f(e)\theta(e)$ modulo $1$.
So \eqref{eq:wish} says that $q$ should give the same value as $\Phi_f$ to
every relevant phase. There are three obstacles.

\emph{Almost exact phases.} A square may have phases whose sums over the cells
are tiny but not all $0$. The smallest
possible total size of these sums is the critical scale. In \cref{sec:core}
we show that after deleting few rows, columns, symbols and cells,
at most one direction of such phases remains. In this direction the
weight must have a prescribed first moment. We achieve it by an
eigenvector argument that keeps the variance of the weight at most
about $\frac14$. This is needed to keep the analysis uniform.

\emph{Expensive letters.} The deletions isolate a small set $Z$ of letters. All
cells at such a letter have been deleted, but the letter must still be covered twice. We keep the cells
that connect $Z$ to the centres under consideration, with their natural weights. Near these cells new small phases
may appear. \Cref{sec:selection,sec:closing} choose many centres $f$
for which the values of $\Phi_f$ on these cells can be imitated by a positive weight with controlled density. If this
fails for most centres, some phase loses a power of $n$ in size when we
restrict to a popular set of centres, and this can happen only a bounded
number of times.

\emph{The patch.} Some cells and letters are deleted
on the way. At a deleted cell the weight is $0$, but $\Phi_f$ may be $1$. We
therefore choose an actual set $T$ of deleted cells, at most $n^{0.45}$ in
number, which gives to all remaining phases nearly the same value as $\Phi_f$ gives on
the deleted cells. \Cref{sec:signatures,sec:patch} do this. Each letter
receives a \emph{signature} in a compact abelian group that records all phases at once. Three independent directions of
phases make the signatures of the deleted cells fall into few
boxes. Within a box one cell can replace another. The few exceptional
cells are replaced by sums of several cells, found by a random walk in the group.

After this, \cref{sec:weights} corrects the weight so that
\eqref{eq:wish} holds up to $n^{-20}$ for a list of phases that
represents all others. \Cref{sec:copies} passes to copies. There we also exclude repeated cells. We multiply the
eight shares of each cell by $1\pm\frac14$, with the sign given by the product of three signs on the copies.
This does not change the two-letter marginals, and it does not change
the stationary points near the top. By the asymptotic formula, $\cP$ loses less than $4\%$ of its value. If every matching used some
cell twice, the average of $\cP$ over the signs would lose at least one sixteenth, which is more than $6\%$.
\Cref{sec:stationary,sec:words} and \appref{} prove the asymptotic
formula. They can be read independently of the rest. The general method, a
contour deformation followed by an expansion into words, is taken
from~\cite{Vine}. That paper treats the uniform weight. Here the two-letter marginals are not uniform,
and the phases have to be controlled up to a power of $n$.

\Cref{tab:plan} lists the objects in the order of their construction.

\begin{table}[b]
\small
\begin{tabular}{@{}lll@{}}
\toprule
Section & Object constructed & Main statement \\
\midrule
\ref{sec:dense} & tools for dense sets of cells & \cref{lem:inverse,lem:dichotomy,lem:walk,lem:nocarry,lem:projcost} \\
\ref{sec:core} & core $H$, direction $h$, densities $\rho$ & \cref{thm:core} \\
\ref{sec:selection} & centres $F$, domain $\Xi$, weights near $Z$ & \cref{prop:plane} \\
\ref{sec:closing} & list of phases, final domain & \cref{prop:closing} \\
\ref{sec:signatures} & signatures, boxes & \cref{lem:boxes} \\
\ref{sec:patch} & patch $T$ & \cref{prop:patch} \\
\ref{sec:weights} & real weight $q$ & \cref{prop:weights} \\
\ref{sec:copies} & law on copies, end of the proof & \cref{thm:matchings} \\
\ref{sec:stationary}, \ref{sec:words}, \ref{sec:contour} & proof of \cref{thm:matchings} & \\
\bottomrule
\end{tabular}
\smallskip
\caption{Plan of the proof.}\label{tab:plan}
\end{table}

\section{Conventions and the order of the constants}\label{sec:conventions}

\subsection{Cells and letters}
Fix a Latin square of order $n$. Its rows, columns and symbols are called
\emph{letters}. They form three disjoint sets $V_1,V_2,V_3$ of size $n$, the \emph{types}, and
$V=V_1\cup V_2\cup V_3$. A \emph{cell} is the set of its row, its column
and its symbol. The set of all $n^2$ cells is denoted by $E$. Two letters of
different types lie in exactly one common cell. We refer to this property as the \emph{pair property}.

The \emph{star} of a letter $v$ is the set of the $n$ cells containing $v$. For
$A\subseteq V$ let $E(A)$ be the set of cells that contain a letter of
$A$. For a set $R$ of cells, $\deg_R(v)$ is the number of cells of $R$
containing $v$. For a family $(b_v)_{v\in V}$ in an abelian group put
$b(e)=\sum_{v\in e}b_v$. A real function of this form on a set of cells is
called \emph{additive}. If $z$ is a real function on a set $D$ of
cells,
\[
  \norm z_1=\norm z_{1,D}=\sum_{e\in D}\abs{z_e},\qquad \norm z_\infty=\max_{e\in D}\abs{z_e}.
\]
We use similar notation for functions on letters, and $\abs x$ for the Euclidean norm of $x\in\R^V$.
The \emph{star sums} of $z$ are the numbers $\sum_{e\in D,\,e\ni v}z_e$.
A set of letters is \emph{balanced} if it has the same number of letters of each type.

We write $\T=\R/\Z$, $\tn t$ for the distance of $t\in\T$ to $0$, and
$\ee(t)=e^{2\pi\ii t}$. We have $4\tn t\le\abs{\ee(t)-1}\le2\pi\tn t$. All
logarithms are natural.

\subsection{Order of the choices}\label{sec:constants}
The proof uses a chain of small exponents. They are fixed once and for
all, in the following order.

\smallskip
\noindent\emph{1. Absolute constants.}
\[
 g_0=10^{-4},\qquad t_0=10^{-30},\qquad \xi=10^{-6},\qquad\eta=10^{-7}.
\]

\noindent\emph{2. The chain.} Given $\sigma\in(0,1)$ and $\Delta\le\min(10^{-8},\sigma/10^5)$ put
\begin{equation}\label{eq:chain}
\begin{gathered}
 s_0=\frac{\Delta}{10^6},\quad \beta=\frac{s_0}{10^6},\quad
 \gamma=\frac{\beta}{10^5},\quad \kappa=\frac{\gamma}{10^4},\quad
 \upsilon=\frac{\kappa}{100},\\
 k_0=\Big\lceil\frac2\kappa\Big\rceil,\qquad
 \iota=\frac{\upsilon}{100}\,4^{-\lceil5/\kappa\rceil}.
\end{gathered}
\end{equation}
Unless stated otherwise $\Delta=\min(10^{-8},\sigma/10^5)$.

\noindent\emph{3. Three sets of values.}
\begin{itemize}
\item The \emph{first set} is the chain for $\sigma=0.004$. With its value of $\iota$ put $\omega=\iota/100$.
\item The \emph{second set} is the chain for $\sigma=\omega/20$. With its value of $\iota$ put $\alpha_0=\iota/20$.
\item The \emph{third set} is the chain for $\sigma=\omega/20$ and $\Delta=\alpha_0/1000$.
\end{itemize}
The first set is used in case (M) of \cref{thm:core}, the other two in cases (F) and (R). In \cref{sec:selection} we decide which set is in
force. From then on $\sigma,\Delta,\dots,\iota$ refer to this set. The
numbers $\omega$ and $\alpha_0$ never change.

\noindent\emph{4. Layers.} In each set let $s_i=\min(s_0+i\beta,\,0.34)$ for $i\ge0$. The number of different
values is a constant.

\smallskip
All these numbers are constants, chosen before $n$. We always assume that $n$ is
sufficiently large in terms of them, uniformly in the square. The letter $C$
denotes positive constants that depend only on the numbers above and
may change from line to line, as do the constants implied by $O(\cdot)$. Since each power of $\log n$ is at most
$n^{\epsilon}$ for every fixed $\epsilon>0$ and large $n$, such powers
and constants are absorbed whenever there is a strict gain in the exponent. Powers of $n$ that stand for cardinalities or lengths
are rounded to integers, without a change of notation. Rounding changes them by a factor between $\frac12$ and $2$, which is absorbed in the same way.
The letter $C$ is used only for constants. The symbol $\Xi$ is reserved for the set of cells on which the final weight will live, introduced in \cref{sec:states}, and for its
predecessors. \Cref{tab:exponents} collects the exponents and their roles.

\begin{table}[t]
\small
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Size & Role \\
\midrule
$\sigma$ & $0.004$ or $\omega/20$ & $n^{1-\sigma}$ bounds the cells lost per star in the core, and $\card Z$ \\
$\omega$ & $\iota/100$, first set & critical scale $n^{1+\omega/100}$, rounding of phases \\
$\alpha_0$ & $\iota/20$, second set & rare options in the free case \\
$\Delta$ & $\le\sigma/10^5$ & degree at most $n^{1-\Delta}$ in cells removed in layer $0$ \\
$s_i$ & $s_0+i\beta$ & layer $i$ removes about $n^{1+s_i}$ cells \\
$\beta$ & $s_0/10^6$ & step between layers, degree $n^{1-\beta}$ in later layers \\
$\gamma$ & $\beta/10^5$ & phases up to size $n^{1+\gamma}$ are controlled \\
$\kappa$ & $\gamma/10^4$ & gain per reduction of the centres, $G=n^\kappa$ \\
$\upsilon$ & $\kappa/100$ & $\card F\ge n^{2-\upsilon/2}$, loss in the norm of the section \\
$\iota$ & $\ll\upsilon$ & initial number of centres $\ge n^{2-\iota}$ \\
$\ell$ & $<4\log n$ & length of a list of phases \\
\bottomrule
\end{tabular}
\smallskip
\caption{The exponents, and the length $\ell$. In each set $\sigma\gg\Delta\gg s_0\gg\beta\gg\gamma\gg\kappa\gg\upsilon\gg\iota$.
The numbers $s_i$ increase from $s_0$ to $0.34$.}\label{tab:exponents}
\end{table}

In all three sets $23\kappa<\eta$ and $\gamma\le10^{-25}$. In the second and third sets
$\gamma<\omega/10^{6}$. In the first set $3\omega<\kappa/100$. In the second set $2\alpha_0<\iota$. In all sets $4^{k_0+2}\iota\le\upsilon/100$. In the third set
$|X_0|\le n^{2\Delta}$ will hold for a set $X_0$ of letters, and $2\Delta\le\alpha_0/500$. There is no circularity, because the first set does not depend on $\omega$,
and the second does not depend on $\alpha_0$.

\section{Tools for dense sets of cells}\label{sec:dense}

In this section $D$ is a set of cells from which a few stars and
cells may be missing. We show that star sums can be corrected on $D$,
and that approximate phases on $D$ are rigid.

\subsection{Correcting star sums}
For $x\in\R^V$ and a cell $e$ put
\[
  \cross_x(e)=x(e)^2-\sum_{v\in e}x_v^2=2\sum_{\{v,w\}\subset e}x_vx_w .
\]

\begin{definition}\label[definition]{def:dense}
Let $0<g\le1$, let $W\subseteq V$ contain at least $\frac9{10}n$ letters of each type, let $D$ be
a set of cells with all letters in $W$, and let $\rho\colon E\to[0,7]$. We say that
$(D,W,\rho)$ is \emph{$g$-dense}, and that the letters of $W$ are \emph{active}, if
\begin{enumerate}
\item[(i)] $\sum_{e\ni v}\rho_e=n$ for $v\in W$,
\item[(ii)] $\sum_{e\ni v,\,e\notin D}\rho_e\le gn/10$ for $v\in W$,
\item[(iii)] $\abs{\sum_{e\in E}(\rho_e-1)\cross_x(e)}\le(1-g)\,n\abs x^2$
for every $x\in\R^V$ supported on $W$.
\end{enumerate}
\end{definition}

Every active letter of a $g$-dense triple lies in at least $0.12n$ cells of $D$, since $\rho\le7$ and
$\sum_{e\in D,e\ni v}\rho_e\ge0.9n$. For $\rho=1$ condition (iii) holds with
$g=1$. We shall often use the bound
\begin{equation}\label{eq:hs}
 \Big|\sum_{e}\zeta_e\cross_x(e)\Big|\le2\Big(\sum_e\zeta_e^2\Big)^{1/2}\abs x^2 ,
\end{equation}
which follows from Cauchy--Schwarz for each pair of types and the pair property.

Let $U_W$ be the space of $y\in\R^V$ that vanish outside $W$ and have the
same sum over each type. Star sums of functions on $D$ lie in $U_W$. A \emph{real gauge} is a family $(b_v)$ that is constant
on each type, with the three constants summing to $0$.

\begin{lemma}\label[lemma]{lem:inverse}
Let $(D,W,\rho)$ be $g$-dense and let $w\colon D\to\R$ satisfy
$\rho/7\le w\le7$. For each $y\in U_W$ there is a unique $b\in U_W$ such that
$\sum_{e\in D,\,e\ni v}w_e\,b(e)=y_v$ for all $v\in W$. It depends linearly on $y$, and
\[
 \norm b_\infty\le\frac{6000}{gn}\norm y_\infty,\qquad
 \norm b_1\le\frac{6000}{gn}\norm y_1 .
\]
If $b\in\R^V$ vanishes outside $W$ and $b(e)=0$ on $D$, then $b$ agrees on $W$ with a
real gauge.
\end{lemma}

\begin{proof}
Let $b\in U_W$ have common type sum $t$. By the pair property
$\sum_{e\in E}\cross_b(e)=6t^2\ge0$. Hence by (i) and (iii)
\[
 \sum_{e\in E}\rho_e\,b(e)^2=n\abs b^2+\sum_e(\rho_e-1)\cross_b(e)+\sum_e\cross_b(e)\ge gn\abs b^2 .
\]
By (ii), $\sum_{e\notin D}\rho_e b(e)^2\le3\sum_vb_v^2\cdot\frac{gn}{10}$.
So $\sum_{D}w_eb(e)^2\ge\frac17\cdot0.7gn\abs b^2=\frac{gn}{10}\abs b^2$. The symmetric
map $\mathsf T b=(\sum_{e\in D,e\ni v}w_eb(e))_{v}$ sends $U_W$ to itself. It is
therefore positive definite there, and $b=\mathsf T^{-1}y$ exists and is unique.

The diagonal coefficient of $\mathsf T$ at $v$ is $\sum_{e\in D,e\ni v}w_e\ge\frac{0.9n}7\ge\frac n8$.
The others are at most $7$. From $\abs b\le\frac{10}{gn}\abs y$ and
Cauchy--Schwarz,
\[
 \tfrac n8\abs{b_v}\le\abs{y_v}+7\sqrt{3n}\,\abs b\le\Big(1+\frac{210}g\Big)\norm y_\infty ,
\]
which gives $\abs{b_v}\le\frac{1700}{gn}\norm y_\infty$. For the second bound let $\norm x_\infty\le1$, with $x$ supported on $W$, and let
$x'$ be its orthogonal projection to $U_W$. The orthogonal complement of $U_W$ among the vectors supported on $W$
consists of the gauges restricted to $W$. So $x'$ is $x$ plus a constant $c_i$ on
type $i$, where $c_i=(t-t_i)/n_i$, $n_i=\card{W\cap V_i}$, $t_i$ is the sum of $x$ over type $i$
and $t$ is an average of the $t_i$. Thus $\abs{c_i}\le2n/(0.9n)$ and
$\norm{x'}_\infty\le3.3$. Since $\mathsf T^{-1}$ is symmetric,
$\ip bx=\ip{b}{x'}=\ip y{\mathsf T^{-1}x'}\le\norm y_1\cdot\frac{1700\cdot3.3}{gn}$.

For the last claim, add a real gauge on $W$ to $b$ so that the result $b'$ lies in
$U_W$. Then $b'(e)=0$ on $D$, so $\abs{b'}^2\frac{gn}{10}\le0$ and $b'=0$.
\end{proof}

We use the lemma mostly with $w=1$. For a real function $z$ on $D$, or on a larger set, let
$\pot_Dz$ be the solution $b$ for the star sums of $z|_D$, and put
\[
   \pi_Dz=z-(\pot_Dz)(\cdot)\quad\text{on }D .
\]
This is the orthogonal projection to the functions on $D$ with star sums zero. It annihilates additive functions. With
constants depending on $g$,
\begin{equation}\label{eq:pot}
\begin{gathered}
 \norm{\pot_Dz}_\infty\le C\norm z_\infty,\qquad
 \norm{\pot_Dz}_1\le\frac Cn\norm z_1,\\
 \norm{\pi_Dz}_\infty\le C\norm z_\infty,\qquad
 \norm{\pi_Dz}_1\le C\norm z_1 .
\end{gathered}
\end{equation}
In the last bound we used that $\sum_{e}\abs{b(e)}\le n\norm b_1$.

\subsection{Phases}
A \emph{phase} is a family $\theta=(\theta_v)_{v\in V}$ in $\T$. A \emph{gauge} is
a phase that is constant on each type, with constants of sum $0$. Gauges vanish on
all cells. Two phases $\theta,\theta'$ are \emph{near} if there is a gauge $\gau$ with
\[
  \sum_{v\in V}\tn{\theta_v-\theta'_v-\gau_v}^2<\frac{3n}{10^4} .
\]
Nearness does not refer to any set of cells. We write
$\cost_D(\theta)=\sum_{e\in D}\tn{\theta(e)}$. A \emph{lift} of $\theta$ on
$D$ is a real function $z$ on $D$ with $z_e\equiv\theta(e)$ modulo $1$. It is
\emph{small} if $\norm z_\infty\le\frac1{100}$. The phase is \emph{exact} on $D$ if $\theta(e)=0$ for all
$e\in D$. If only the letters of some set matter, we extend a phase by $0$ to the others.

Let $W_h\subseteq V$ be a set of \emph{hot} letters. We say that $D$ has \emph{defect at most $\delta$}, for the given hot letters, if
\begin{itemize}
\item at least $0.30n^2$ cells of $E$ have three hot letters, and
\item at most $\delta n^2$ cells outside $D$ contain a hot letter.
\end{itemize}

\begin{lemma}\label[lemma]{lem:dichotomy}
There is an absolute constant $C_1$ with the following property. Let $0<\delta\le1$, let $D$ have defect at most
$\delta$ and let $\cost_D(\theta)\le\delta n^2$. Put $m_i=\frac1n\sum_{v\in V_i}\ee(\theta_v)$.
Then either $\abs{m_i}^2\le C_1\delta$ for $i=1,2,3$, or there is a gauge $\gau$ with
$\sum_v\tn{\theta_v-\gau_v}^2\le C_1\delta n$.
\end{lemma}

\begin{proof}
We may assume that $\delta$ is smaller than an absolute constant, since otherwise the second
alternative is trivial. Let $\{i,j,k\}=\{1,2,3\}$ and let $v\in V_i$ be hot.
The star of $v$ gives a bijection between $V_j$ and $V_k$. Therefore
\[
  \abs{m_j-\ee(-\theta_v)\ov{m_k}}\le\epsilon_v:=\frac1n\sum_{e\ni v}\abs{\ee(\theta(e))-1}\le2 .
\]
Summed over the hot letters of one type, the $\epsilon_v$ give at most
$(2\pi+2)\delta n$. So $\sum\epsilon_v^2\le18\delta n$. Let $h_in$ be the number of
hot letters of type $i$. Then $h_ih_j\ge0.30$ for $i\ne j$. Hence all $h_i\ge0.30$, and at least
two of them are at least $0.547$. In particular $(\abs{m_j}-\abs{m_k})^2\le60\delta$.

Suppose $\max\abs{m_i}^2>C_1\delta$ with $C_1$ large. All three moduli are then at least half of the maximum. For
$v\in V_i$ hot, $\ee(\theta_v)$ differs from a fixed unit number $\omega_i$ by at most
$2\epsilon_v/\abs{m_j}$. Thus
\begin{equation}\label{eq:hotdev}
 \sum_{v\in V_i\text{ hot}}\abs{\ee(\theta_v)-\omega_i}^2\le\frac{72\,\delta n}{\abs{m_j}^2} .
\end{equation}
The right side is at most $10^{-4}n$ if $C_1$ is large. For a type with $h_i\ge0.547$ this gives
$\abs{m_i}\ge0.547-0.453-0.01\ge0.08$. So all $\abs{m_i}\ge0.05$, and the left side of \eqref{eq:hotdev} is at most $C\delta n$
for every type.

On the cells of $D$ with three hot letters, at least $0.29n^2$ in number, compare $\ee(\theta(e))$ with $1$ and with
$\omega_1\omega_2\omega_3$. On average this gives $\abs{\omega_1\omega_2\omega_3-1}^2\le C\delta$.
We may change $\omega_3$ so that the product is $1$. Finally let $v$ be any letter, of type $i$. At least
$(h_j+h_k-1)n\ge(2\sqrt{0.30}-1)n\ge0.095n$ cells of its star have two other hot letters
$y,z$, and for these
\[
 \abs{\ee(\theta_v)-\omega_i}\le\abs{\ee(\theta(e))-1}+\abs{\ee(\theta_y)-\omega_j}+\abs{\ee(\theta_z)-\omega_k} .
\]
Square and sum over these cells and over $v$. All cells used contain a hot letter, so
the sum of the squares of the first terms is at most $C\delta n^2$. This gives $\sum_v\abs{\ee(\theta_v)-\omega_i}^2\le C\delta n$,
where $i$ is the type of $v$.
\end{proof}

If $\theta$ is near $0$ then $\abs{m_i}\ge\frac12$ for all $i$. So for small $\delta$ a phase of cost at most $\delta n^2$ that is near $0$
satisfies the second alternative. In this sense nearness improves itself.

\begin{lemma}\label[lemma]{lem:walk}
For every integer $J\ge1$ there are constants $c_J,C_J>0$ such that the following holds. Let
$D$ have defect at most $\delta$, where $\delta^Jn\le c_J$. If
$\theta^1,\dots,\theta^N$ are phases with $\cost_D(\theta^a)\le\delta n^2$, no two of which are
near, then $N\le C_Jn$.
\end{lemma}

\begin{proof}
Choose a column $y_0$ and rows $s_1,t_1,\dots,s_J,t_J$ independently and uniformly.
Given $y_{j-1}$, go to the symbol of the cell in row $s_j$ and column $y_{j-1}$, and then to the
column $y_j$ in which row $t_j$ has this symbol. For fixed rows each step is a bijection of the columns. So
each of the $2J$ cells used is uniform in $E$. Let $\cA$ be the event that all
rows $s_j,t_j$ are hot. By the proof of \cref{lem:dichotomy} at least $0.30n$ rows are hot, so
$\Prob(\cA)\ge p_J:=0.09^J$.

Put
\[
  Z_a=\ee\Big(\theta^a_{y_0}+\sum_{j}(\theta^a_{s_j}-\theta^a_{t_j})\Big).
\]
If all $2J$ cells had phase sum $0$, then $Z_a=\ee(\theta^a_{y_J})$. In general
the difference is at most the sum of $\abs{\ee(\theta^a(e))-1}$ over the $2J$ cells. On $\cA$ all these cells
contain a hot letter. Therefore
\[
 \E\bOne_{\cA}\abs{Z_a-\ee(\theta^a_{y_J})}\le2J(2\pi+2)\delta\le20J\delta .
\]
For small $c_J$ we get $\E\bOne_{\cA}\Real Z_a\ov{\ee(\theta^a_{y_J})}\ge\frac12p_J$.

Let $y$ be a uniform column, independent of everything else, and consider
$\Sigma=\E\abs{\sum_aZ_a\ov{\ee(\theta^a_y)}}^2$. Keeping only the event $\cA\cap\{y=y_J\}$ and using
Cauchy--Schwarz we find $\Sigma\ge\frac1n(\frac12Np_J)^2$. On the other hand expand the square. Let $m_i^{ab}$ be the numbers $m_i$ of \cref{lem:dichotomy} for the phase $\theta^a-\theta^b$. By independence the term of
a pair $(a,b)$ is $\abs{m_2^{ab}}^2\abs{m_1^{ab}}^{2J}$, where type $1$ consists of the rows and type $2$ of
the columns. For $a\ne b$ the phase $\theta^a-\theta^b$ costs at most
$2\delta n^2$ and is not near $0$. So \cref{lem:dichotomy} gives $\abs{m_1^{ab}}^2\le2C_1\delta$ if $\delta$ is small enough. Hence
\[
  \frac{p_J^2N^2}{4n}\le N+N^2(2C_1\delta)^J .
\]
If $c_J$ is small, the last term is at most half of the left side, and $N\le8p_J^{-2}n$.
\end{proof}

We shall use \cref{lem:walk} with $\delta=n^{-c}$ for a fixed $c>0$ and $J>1/c$. Then the
conclusion is $N\le Cn$.

\subsection{Small lifts determine the phase}
Let $(D,W,\rho)$ be $g$-dense. A set of cells $\Xi\supseteq D$ is called an \emph{extension} of $D$ by a set $Z'$ of letters if $Z'\cap W=\emptyset$,
all letters of cells of $\Xi$ lie in $W\cup Z'$, and each $v\in Z'$ lies in a cell of $\Xi$
whose two other letters are in $W$.

\begin{lemma}\label[lemma]{lem:nocarry}
Let $\Xi$ be an extension of $D$ by $Z'$, possibly with $\Xi=D$ and $Z'=\emptyset$. Let $z,z'$ be small lifts
on $\Xi$ of two phases $\theta,\theta'$ that are near, with gauge $\gau$. Then there is $b\in\R^{W\cup Z'}$ with
$z-z'=b(\cdot)$ on $\Xi$, $b_v\equiv\theta_v-\theta'_v-\gau_v$ modulo $1$ and $\abs{b_v}\le\frac14$.
\end{lemma}

\begin{proof}
Let $b_v\in(-\frac12,\frac12]$ represent $\theta_v-\theta'_v-\gau_v$. For $e\in \Xi$ the number
$N_e=z_e-z'_e-b(e)$ is an integer. We must show $N_e=0$. Call $v\in W$ \emph{rough} if $\abs{b_v}>\frac18$. There are at most
$64\cdot3n/10^4<0.02n$ rough letters. Each $v\in W$ lies in at least $0.12n$ cells of $D$, so one of them, $e$, has no rough letter except possibly $v$. Then
$\abs{N_e}\le0.02+\frac12+\frac14<1$. So $N_e=0$ and $\abs{b_v}\le0.27$. It follows that
$\abs{N_e}\le0.02+0.81<1$ for every $e\in D$, and $N_e=0$ on $D$.

Now $b_v=z_e-z'_e-\sum_{y\in e\setminus v}b_y$ for all $e\in D$ containing $v\in W$. Average over these cells. By
Cauchy--Schwarz and the pair property
\[
 \abs{b_v}\le0.02+\Big(\frac{2\cdot3n/10^4}{0.12n}\Big)^{1/2}\le0.10 .
\]
If $v\in Z'$, take a cell $e\in \Xi$ with its two other letters in $W$. Then $\abs{N_e}\le0.02+0.5+0.2<1$, so
$N_e=0$ and $\abs{b_v}\le0.22$. For every $e\in \Xi$ we obtain $\abs{N_e}\le0.02+0.66<1$.
\end{proof}

This has several consequences, which we use all the time. Let $\Xi$ be an extension of $D$ as above.

\begin{enumerate}
\item[(a)] \emph{If a phase near $0$ has a small lift $z$ on $\Xi$, then $z$ is additive on $\Xi$.}
In particular $\pi_Dz=0$. More generally, small lifts on $D$ of two near phases have the same image under $\pi_D$.
\item[(b)] \emph{A phase that is exact on $\Xi$ and near $0$ is a gauge on $W\cup Z'$.} Indeed $b(e)=0$ on
$\Xi$. By \cref{lem:inverse} $b$ is a real gauge on $W$. After subtraction of the gauge, the
cells that define the extension show that $b$ also vanishes on $Z'$.
\item[(c)] Let $\Gamma_\Xi$ be the group of phases on $W\cup Z'$ that are exact on $\Xi$, modulo
gauges. Distinct classes are not near by (b). If $D$ has defect at most $n^{-c}$ for some hot letters,
then $\card{\Gamma_\Xi}\le Cn$ by \cref{lem:walk}. We represent each class by its unique member
that vanishes at two fixed letters of $W$ of types $1$ and $2$. So $\Gamma_\Xi$ is a finite group of phases.
\item[(d)] If $z$ is a lift of $\theta$ on $D$ and $b=\pot_Dz$, then the phase $\theta-b$, in which $b$ is reduced modulo $1$, has the lift
$\pi_Dz$. We say that we \emph{correct} $\theta$ by potentials. If $\pi_Dz=0$ the corrected phase is exact on $D$.
\end{enumerate}

\begin{lemma}\label[lemma]{lem:projcost}
Let $(D,W,\rho)$ be $g$-dense and let $z$ be a small lift on $D$ of a phase near $\psi$. Then
$\norm{\pi_Dz}_1\le C\cost_D(\psi)$, where $C$ depends on $g$.
\end{lemma}

\begin{proof}
Let $b_v\in(-\frac12,\frac12]$ represent the difference of $\psi$ and the given phase, after a gauge, so that
$z_e+b(e)\equiv\psi(e)$ and $\sum_vb_v^2<3n/10^4$. At most $225\cdot3n/10^4<0.07n$ letters have
$\abs{b_v}>\frac1{15}$. Let $v\in W$ with $\abs{b_v}>\frac15$. At least
$0.05n$ cells of $D$ at $v$ have two other letters with $\abs{b_y}\le\frac1{15}$. On such a cell $\abs{z_e+b(e)}$ lies between
$0.05$ and $0.65$, so $\tn{\psi(e)}\ge0.05$. Hence the number of such letters $v$ is at most $C\cost_D(\psi)/n$. On the cells
containing one of them $\abs{z_e+b(e)}\le2$, which contributes at most $C\cost_D(\psi)$ to
$\norm{z+b(\cdot)}_{1,D}$. On the other cells $\abs{z_e+b(e)}\le0.01+0.6$, and therefore
$\abs{z_e+b(e)}\le2\tn{\psi(e)}$. Since $\pi_Dz=\pi_D(z+b(\cdot))$, \eqref{eq:pot} gives the claim.
\end{proof}

\section{The core}\label{sec:core}

\subsection{Statement}
Recall $g_0=10^{-4}$, $t_0=10^{-30}$, $\xi=10^{-6}$, and $\omega$ from \cref{sec:constants}.

\begin{definition}\label[definition]{def:core}
Let $0<\sigma<1$. A \emph{core} with loss $\sigma$ consists of the following data.
\begin{enumerate}
\item[(i)] A balanced set $Z\subseteq V$ with $\card Z\le n^{1-\sigma}$. The letters outside $Z$ are called \emph{principal}.
\item[(ii)] A set of principal letters, called \emph{hot}. The other letters are \emph{cold}.
\item[(iii)] A set $H$ of cells with principal letters, each containing a hot letter. At
least $0.30n^2$ cells of $H$ have three hot letters. Each principal letter lies in at most
$n^{1-\sigma}$ cells outside $H$ that contain a hot letter.
\item[(iv)] A function $\rho^*\colon E\to[0,7]$ such that $(H,V\setminus Z,\rho^*)$ is $g_0$-dense, where the bound in
(ii) of \cref{def:dense} is even $g_0n/20$.
\end{enumerate}
A \emph{mask} is a pair $(A,R)$ with $A\subseteq V$, $R\subseteq E$, $\card A\le n^{0.40}$,
$\card R\le n^{1.40}$, such that each principal letter outside $A$ lies in at most $10^{-8}n$ cells of $R$.
The set $D=H\setminus(R\cup E(A))$ is the corresponding \emph{masked domain}.
\end{definition}

A masked domain is $g_0$-dense with active letters $V\setminus(Z\cup A)$, since a star loses at most
$\card A+10^{-8}n$ further cells, of weight at most $7$. Outside $D$ there are at most
$3n^{2-\sigma}+n^{1.41}$ cells with a hot letter. Hence $D$ has defect at most $n^{-c}$ for a constant $c>0$, and all results of
\cref{sec:dense} apply to $D$ with $\delta=n^{-c}$.

For a centre we need a density on $H$. We call $\rho\colon E\to[0,\infty)$ an \emph{admissible density} if it
vanishes outside $H$, has star sum $n$ at each principal letter, and satisfies
\begin{equation}\label{eq:density}
 \rho\le6.06,\quad \Big(\frac1{n^2}\sum_E(\rho_e-1)^2\Big)^{1/2}\le0.505,\quad
 \Big|\sum_E(\rho_e-1)\cross_x(e)\Big|\le\Big(1-\frac{g_0}3\Big)n\abs x^2
\end{equation}
for all $x\in\R^V$ that vanish on $Z$.

\begin{theorem}\label[theorem]{thm:core}
For large $n$, every Latin square of order $n$ has a core of one of the following kinds, together with a
set $F_c$ of cells of $H$ with three hot letters. In all three cases
\begin{equation}\label{eq:extend}
\begin{minipage}{0.84\textwidth}
every phase that is exact on a masked domain $D$ agrees, on the active letters
of $D$ and up to a gauge, with a phase that is exact on $H$.
\end{minipage}
\end{equation}

\noindent\textup{\textbf{(M) One moment.}} Here $\sigma=0.004$ and all principal letters are hot. There are $h\colon E\to\R$, a number
$0<t\le n^{1+\omega/100}$ and a phase $\psi$ with the following properties.
The function $h$ vanishes outside $H$, all its star sums are $0$, $\norm h_1=1$ and $\norm h_\infty\le n^{-1.58}$. The function $th$ is a small lift
of $\psi$ on $H$. Moreover:
\begin{enumerate}
\item[(M1)] For each masked domain $D$ the function $\wh h=\pi_D(h|_D)$ satisfies
$\norm{\wh h-h}_{1,D}+\norm h_{1,H\setminus D}\le n^{-0.18}$.
\item[(M2)] If $z$ is a small lift of a phase on a masked domain $D$ and $\norm z_1\le n^{1+\xi/2}$, then
$\pi_Dz=kt\wh h$ with $k\in\Z$ and $\abs kt\le C\norm z_1$.
\item[(M3)] $\card{\Gamma_H}\le Ct\,n^{-0.55-\xi}$.
\item[(M4)] $\card{F_c}\ge n^{2-3\omega}$. For $f\in F_c$ and every real $c$ with
$\abs c\le n^{-3\omega}$ there is an admissible density $\rho$ with $\rho\ge n^{-3\omega}$ on $H$ and
$\sum_E\rho_eh_e=-\frac12n^2h_f+c$.
\end{enumerate}

\noindent\textup{\textbf{(F) Free.}} Here $\sigma=\omega/20$, all principal letters are hot and $F_c=H$. Moreover:
\begin{enumerate}
\item[(F1)] If $z$ is a small lift of a phase on a masked domain $D$ and $\norm z_1\le n^{1+\omega/300}$, then $\pi_Dz=0$.
\item[(F2)] There is an admissible density $\rho$ with $\rho\ge t_0/8$ on $H$.
\end{enumerate}

\noindent\textup{\textbf{(R) Reserve.}} Here $\sigma=\omega/20$, $F_c$ is the set of all cells of $H$ with three hot letters, and \textup{(F1)}, \textup{(F2)} hold.
Moreover there is a phase $\theta^\circ$, exact on $H$, and there are at least $\frac12n^{1.86}$ cells $e$ with three cold principal letters and
$0<\tn{\theta^\circ(e)}\le n^{-0.56}$.
\end{theorem}

The rest of this section proves the theorem. The phase $\theta^\circ$ in case (R) is a substitute for an almost exact
phase. It is exact on the core and has small non-zero values on many cells outside. This will allow us to
realize many elements of the group dual to $\Gamma_H$ in \cref{sec:initial}.

\subsection{Collecting almost exact phases}
We collect phases greedily and delete the cells on which
they are not small. The parameter $a$ below governs the cut-off $n^{-a}$.

\begin{lemma}\label[lemma]{lem:collect}
Let $(a,\tau,\epsilon)$ be $(0.60,\xi,0.005)$ or $(0.52,\omega/200,\omega/10)$.
Let $D_0$ be a set of cells with letters in $W$, where $W$ contains at least $0.95n$ letters of each type and $V\setminus W$ is balanced. Let
$D_0$ have defect at most $n^{-c}$ for some hot letters, with a fixed $c>0$. Then there are a balanced set $X\subseteq W$ and a set $R\subseteq D_0$ such that
\[
  \card R\le n^{1.01+a},\qquad\card X\le n^{a+0.02},\qquad \deg_R(v)\le n^{1-\epsilon}\quad(v\in W\setminus X),
\]
and phases $\phi_1,\dots,\phi_\ell$, $\ell<4\log n$, with lifts $\delta_i$ on
$D=D_0\setminus(R\cup E(X))$, such that
\begin{enumerate}
\item[(i)] $\norm{\delta_i}_\infty\le n^{-a}$ and $\cost_D(\phi_i)\le n^{1+\tau}$,
\item[(ii)] no $\phi_i$ is near a combination of $\phi_1,\dots,\phi_{i-1}$ with coefficients in $\{0,\pm1\}$,
\item[(iii)] if $\card A\le n^{0.40}$ and $\card{R'}\le n^{1.40}$, then each phase of cost at most
$n^{1+\tau}$ on $D\setminus(R'\cup E(A))$ is near a combination of $\phi_1,\dots,\phi_\ell$ with coefficients in $\{0,\pm1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Start with $R=X=\emptyset$ and the empty list. If (iii) fails for the current data, with a phase $\theta$ and with $A$, $R'$, add
$\theta$ to the list. Add to $R$ the set $R'$ and the at most $n^{1+\tau+a}$ cells of
$D\setminus(R'\cup E(A))$ with $\tn{\theta(e)}>n^{-a}$. Add to $X$ the letters of $A\cap W$ and all letters of $W$ with more than
$n^{1-\epsilon}$ cells in $R$. Then make $X$ balanced. If $q$ new letters have been added, this needs at most $3q$ letters in total. Properties (i) and (ii)
hold at each time, since $D$ only becomes smaller.

Suppose that at most $4\log n+1$ phases have been added. Then
$\card R\le(4\log n+1)(n^{1.40}+n^{1+\tau+a})\le n^{1.01+a}$. In each step the new letters are in $A$ or have just exceeded the bound on the
degree, and the letters that exceeded it before are already in $X$. So
\[
 \card X\le3\Big((4\log n+1)n^{0.40}+\frac{3\card R}{n^{1-\epsilon}}\Big)\le n^{a+0.02},
\]
where for $a=0.60$ we used $\tau+0.005<0.01$ and the sharper bound $\card R\le n^{1+\tau+a}(\log n)^2$. The domain $D$ has defect at most $n^{-c'}$ with a fixed $c'>0$. The $2^\ell$ combinations with coefficients in
$\{0,1\}$ are pairwise not near. Indeed, if $j$ is the last index at which two of them differ, then up to sign their difference is
$\phi_j$ minus a combination of earlier phases with coefficients in $\{0,\pm1\}$, and we use (ii). They have cost at most $\ell n^{2-a}$ on
$D$. By \cref{lem:walk} $2^\ell\le Cn$. Since $4\log2>1$, this gives $\ell<4\log n$. The procedure stops before the
assumed bound is reached, and (iii) holds at the end.
\end{proof}

In the situation of the lemma, we write $\delta_c=\sum c_i\delta_i$ for the lift of the combination with
coefficients $c_i$. We suppose that $(D,W\setminus X,\rho)$ is $g_0$-dense with the bound $g_0n/20$ in (ii) of \cref{def:dense}. \emph{Masked domains} of $D$ are defined as in
\cref{def:core}. They are $g_0$-dense.

\begin{lemma}\label[lemma]{lem:oneline}
In this situation the functions $\pi_D\delta_1,\dots,\pi_D\delta_\ell$ span a space of dimension at most one.
If this dimension is zero, then
\begin{enumerate}
\item[(i)] $\pi_{D'}z=0$ for each small lift $z$ of a phase on a masked domain $D'$ with $\norm z_1\le n^{1+\tau}$,
\item[(ii)] each phase exact on a masked domain $D'$ agrees on its active letters, up to a gauge, with a
phase that is exact on $D$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose $\pi_D\delta_i$ and $\pi_D\delta_j$ are linearly independent. Consider the phases
$x\phi_i+y\phi_j$ with integers $0\le x,y\le n^{a-0.01}$. Their lifts $x\delta_i+y\delta_j$ and the differences of these
are small, with non-zero image under $\pi_D$. By (a) in \cref{sec:dense} no two
are near. Their cost is at most $n^{2-0.005}$. This contradicts \cref{lem:walk}, since $2(a-0.01)>1$.

Let $z$ be a small lift of $\theta$ on a masked domain $D'$ and $\norm z_1\le n^{1+\tau}$. By
\cref{lem:collect}(iii) $\theta$ is near a combination with a lift $\delta_c$. So
\begin{equation}\label{eq:capture}
   \pi_{D'}z=\pi_{D'}\delta_c=\pi_{D'}\pi_D\delta_c .
\end{equation}
For the second equality note that $\delta_c-\pi_D\delta_c$ is additive. This proves (i). For (ii) let $\theta$ be exact on
$D'$, so $z=0$. Let $\phi$ be the near combination and $b=\pot_D\delta_c$. Since
$\pi_D\delta_c=0$, the phase $\phi-b$ is exact on $D$. By \cref{lem:nocarry} there are a gauge $\gau$ and $b'$ with
$-\delta_c=b'(\cdot)$ on $D'$ and $\theta-\phi-\gau\equiv b'$. Then $b+b'$ is additive and vanishes on $D'$. So it agrees on the active
letters of $D'$ with a real gauge, and $\theta$ agrees there with $\phi-b$ up to a gauge.
\end{proof}

\subsection{The critical direction}\label{sec:direction}
Apply \cref{lem:collect} to $D_0=E$, $W=V$, with all letters hot and
$(a,\tau,\epsilon)=(0.60,\xi,0.005)$. Let $H_1$ be the resulting domain and $Z_1$ the set $X$. Then $\card{Z_1}\le n^{0.62}$, and every
letter outside $Z_1$ lies in at most $n^{0.995}+\card{Z_1}\le n^{0.9955}$ cells outside $H_1$. In particular
$(H_1,V\setminus Z_1,1)$ is $\frac12$-dense, with room to spare. Put $\cT=n^{1+\xi}$.

If all $\pi_{H_1}\delta_i$ vanish, we obtain case (F) with $H=H_1$. Indeed \cref{lem:oneline} gives (F1) and \eqref{eq:extend}. The density
is given by the next remark.

\begin{remark}\label[remark]{rem:one}
Let $H$ be a set of cells with letters in $V\setminus Z$, where $Z$ is balanced and $\card Z\le\vartheta n$, and let each letter outside $Z$ lie in at most $\vartheta n$
cells outside $H$, with $\vartheta\le10^{-15}$. Solve $\sum_{e\in H,e\ni v}b(e)=n-\deg_H(v)$ by
\cref{lem:inverse}. Both type sums agree since $Z$ is balanced. Then $\rho=\bOne_H(1+b(\cdot))$ has the right star
sums, and $\abs{b(e)}\le C\vartheta$. It is an admissible density, by \eqref{eq:hs}. This is a special case of \cref{lem:correct} below.
\end{remark}

Otherwise the $\pi_{H_1}\delta_i$ span a line. Let $\cS$ be the set of all non-zero vectors $\pi_{H_1}\delta_c$, where $c\in\{0,\pm1\}^\ell$ and the
combination $\sum c_i\phi_i$ is near some phase of cost at most $\cT$ on $H_1$. This finite set is not empty, since it contains
every non-zero $\pi_{H_1}\delta_i$. Choose $th\in\cS$ of smallest norm $t=\norm{th}_1$, where $\norm h_1=1$.
Correct the corresponding combination by potentials, so that we obtain a phase $\psi$ with lift $th$ on $H_1$. Extend $h$ by
$0$ to $E$.

\begin{lemma}\label[lemma]{lem:direction}
We have $t\le C\cT$ and $\norm h_\infty\le C\ell n^{-0.60}/\cT\le n^{-1.58}$. Moreover \textup{(M1)}, \textup{(M2)}, \textup{(M3)} and \eqref{eq:extend} hold
for $H=H_1$.
\end{lemma}

\begin{proof}
The first bound is \cref{lem:projcost}. In particular $t\norm h_\infty\le Cn^{-0.59}$ once the second bound
is proved.

If $t>\cT/2$, the second bound follows from $\norm{th}_\infty\le C\ell n^{-0.60}$, which holds for all vectors of
$\cS$ by \eqref{eq:pot}. Let $t\le\cT/2$. We claim $\norm{jth}_\infty\le C\ell n^{-0.60}$ for all integers $1\le j\le\cT/t$, with
the constant of $\cS$. It holds for $j=1$. If it holds for $j$ and $j+1\le\cT/t$, then $(j+1)th$ is a small lift of $(j+1)\psi$, of
norm at most $\cT$. By \eqref{eq:capture} without a mask it equals $\pi_{H_1}\delta_c$ for some $c\in\{0,\pm1\}^\ell$, and the
claim follows for $j+1$. For $j=\lfloor\cT/t\rfloor\ge\cT/(2t)$ we get the second bound.

(M1). Let $y$ be the star sums of $h|_D$. Since $h$ has star sums $0$, they are minus those of $h$ on
$H_1\setminus D$. So $\norm y_1\le3\norm h_{1,H_1\setminus D}$ and $\norm{\wh h-h}_{1,D}\le C\norm h_{1,H_1\setminus D}$ by
\cref{lem:inverse}. Finally $\norm h_{1,H_1\setminus D}\le2n^{1.40}\norm h_\infty\le2n^{1.40}\cdot C\ell n^{-1.60}$.

(M2). By \eqref{eq:capture} $\pi_Dz=\pi_D\pi_{H_1}\delta_c$ for a combination $\phi$. Since we are on a line, $\pi_{H_1}\delta_c=sh$ with $s\in\R$. So
$\pi_Dz=s\wh h$. Since $\norm{\wh h}_1\ge\frac12$ by (M1), $\abs s\le2\norm{\pi_Dz}_1\le C\norm z_1$. Let $k$ be an integer nearest to $s/t$. The function
$(s-kt)h$ is a lift on $H_1$ of the corrected $\phi$ minus $k\psi$. It is small, because $\abs{s-kt}\le\frac t2$, and its norm is at most
$\min(\frac t2,\abs s)\le\cT$. By \eqref{eq:capture} it equals some $\pi_{H_1}\delta_{c'}$, where the combination with coefficients $c'$ is near a phase of cost at most $\cT$. If it
were not zero, it would belong to $\cS$ and have norm less than $t$. So $s=kt$.

(M3). Let $k=\lfloor n^{0.55}\cT/t\rfloor\ge1$. Consider the phases $j\psi+\chi$ with $0\le j\le k$ and $\chi\in\Gamma_{H_1}$. They have
lifts $jth$, which are small together with their differences, of maximum at most $n^{-0.04}$. If two of them are near, then $(j-j')th=\pi_{H_1}((j-j')th)=0$, so $j=j'$, and
then the two elements of $\Gamma_{H_1}$ agree by (c) in \cref{sec:dense}. \Cref{lem:walk} gives
$k\card{\Gamma_{H_1}}\le Cn$.

Finally let $\theta$ be exact on $D$. In (M2) with $z=0$ we get $s=0$, that is $\pi_{H_1}\delta_c=0$ for a combination near $\theta$. The proof of
\cref{lem:oneline}(ii) applies.
\end{proof}

If $t>n^{1+\omega/100}$, then (M2) with $\norm z_1\le n^{1+\omega/300}$ gives $\abs kt\le Cn^{1+\omega/300}<t$, so $k=0$. We are again in case (F) with
$H=H_1$. Both cases found so far have losses at most $n^{1-0.004}\le n^{1-\omega/20}$. From now on
\[
   t\le n^{1+\omega/100} .
\]

\subsection{A density with small variance}\label{sec:variance}
In case (M) the density must have the first moment $-\frac12n^2h_f$ against $h$. Its
variance must be close to $\frac14$ at most, and its spectral gap must remain positive. The
following construction uses the signs of $h$ only.

Let $P=\{e\in H_1:h_e\le0\}$. Replacing $(h,\psi)$ by $(-h,-\psi)$ if necessary we may assume that
$p:=\card P/n^2\ge\frac12-10^{-7}$. In this subsection $\E$ refers to a uniform cell of $E$. For $w\colon E\to\R$ put
\[
  m_v(w)=\frac1n\sum_{e\ni v}w_e,\qquad (Sw)(e)=\sum_{v\in e}m_v(w) .
\]
By the pair property $m_v(Sw)=m_v(w)+2\E w$. Hence $S^2w=Sw+6\E w$. The operator $S$ is symmetric, and on the functions of mean zero it is an orthogonal
projection. So
\begin{equation}\label{eq:projection}
   \E uSu\le\E u^2\qquad\text{if }\E u=0 .
\end{equation}

Let $w\ne0$ maximize $\E wSw/\E w^2$ among the functions that vanish outside $P$, and let $M$ be the maximum. Since $\E wSw=\frac1n\sum_vm_v(w)^2$ does
not decrease if $w$ is replaced by $\abs w$, we may take $w\ge0$, and we normalize $\E w=1$. Then $Sw=Mw$ on $P$. Testing with $\bOne_P$ and using Cauchy--Schwarz for each type
gives $M\ge3p\ge1.4999$.

\begin{lemma}\label[lemma]{lem:perron}
The function $\rho^0=\frac12(Sw-w)$ has star sums $n$ at all letters. Moreover
\begin{enumerate}
\item[(i)] $m_v(w)\le4.001$, $w\le8.01$, $\E w^2\le2.7$,
\item[(ii)] $\frac17Sw\le\rho^0\le6.01$,
\item[(iii)] $\E(\rho^0-1)^2\le\frac14+10^{-6}$,
\item[(iv)] $\sum_E\rho^0_eh_e=-\frac12\sum_Ew_eh_e$.
\end{enumerate}
\end{lemma}

\begin{proof}
We have $m_v(\rho^0)=\frac12(m_v(w)+2-m_v(w))=1$. Since $Mw\le Sw$ everywhere, applying $m_v$ gives $Mm_v\le m_v+2$, so
$m_v\le\frac2{M-1}\le4.001$ and $w\le\frac1M Sw\le8.01$. On $P$ we have
$\rho^0=\frac12(1-\frac1M)Sw\ge\frac17Sw$, elsewhere $\rho^0=\frac12Sw$. This gives (ii). Put
$\mathsf w=\E w^2$. From $\E(Sw)^2=\E wS^2w=M\mathsf w+6$ we get
\[
  \E(\rho^0-1)^2=\tfrac14\big(\E(Sw)^2-2\E wSw+\mathsf w\big)-1=\tfrac14\big(2-(M-1)\mathsf w\big) .
\]
Since $1=(\E w)^2\le p\mathsf w$, we have $(M-1)\mathsf w\ge\frac{3p-1}p$, and the variance is at most $\frac14(\frac1p-1)$. This proves (iii). As the
variance is not negative, $y:=(M-1)\mathsf w\le2$.

Apply \eqref{eq:projection} to $u=\bOne_P-pw$. We have $\E\bOne_PS\bOne_P\ge3p^2$ and $\E\bOne_PSw=M$. So
\[
  3p^2-2pM+p^2M\mathsf w\le p-2p+p^2\mathsf w,\qquad\text{that is}\qquad 3p+1+py\le2M=2+\frac{2y}{\mathsf w} .
\]
Hence $\mathsf w\le\frac{2y}{3p-1+py}$. The right side increases with $y$, and for $y=2$ it is $\frac4{5p-1}\le2.7$. Finally
(iv) holds since $\sum_E(Sw)h=0$ for a function $h$ with star sums $0$.
\end{proof}

We call $\rho\colon E\to[0,6.01]$ a \emph{profile} if all its star sums are $n$ and
$\E(\rho-1)^2\le\frac14+10^{-6}$. The functions $\rho^0$ and $1$ and their convex combinations are profiles.

\begin{lemma}\label[lemma]{lem:gap}
If $\rho$ is a profile, then $\abs{\sum_E(\rho_e-1)\cross_x(e)}\le(1-g_0)n\abs x^2$ for all $x\in\R^V$.
\end{lemma}

\begin{proof}
Otherwise there are a sign $\epsilon$ and $M>1-g_0$ such that the maximum of $\epsilon\sum_E(\rho_e-1)\cross_x(e)$ on the sphere $\abs x^2=3n$ is $3Mn^2$. At
a maximum point $x$,
\begin{equation}\label{eq:eigen}
   \epsilon\sum_{e\ni v}(\rho_e-1)(x(e)-x_v)=Mn\,x_v\qquad(v\in V) .
\end{equation}
Let $X_i$ be the value of $x$ at the letter of type $i$ of a uniform cell. Sum \eqref{eq:eigen} over the letters of type $i$. The left side becomes $0$ because the star sums of
$\rho-1$ are $0$. So $\E X_i=0$. The variables $X_1,X_2,X_3$ are pairwise independent by the pair property. Put
$U_i=\E X_i^2$, so $U_1+U_2+U_3=3$. By Cauchy--Schwarz in \eqref{eq:eigen}
\[
  Mn\abs{x_v}\le\Big(\sum_{e\ni v}(\rho_e-1)^2\Big)^{1/2}\Big(\sum_{e\ni v}(x(e)-x_v)^2\Big)^{1/2}
  \le(5.01n)^{1/2}(6n)^{1/2},
\]
since $\sum_{e\ni v}\rho_e^2\le6.01n$. So $\abs{x_v}\le6$.

Put $Y=2\epsilon(\rho-1)$. As $\E Y(X_1X_2+X_1X_3+X_2X_3)=\epsilon\E(\rho-1)\cross_x=3M$,
\[
  \cR:=\sum_{i<j}\E(X_iX_j-Y)^2=\sum_{i<j}U_iU_j-6M+12\,\E(\rho-1)^2 .
\]
Also $\sum_{i<j}U_iU_j=3-\frac12\sum_i(U_i-1)^2$. Hence
$\cR+\frac12\sum_i(U_i-1)^2\le6g_0+12\cdot10^{-6}\le6.2\cdot10^{-4}$. In particular $0.96\le U_i\le1.04$.

Now use the identity
$X_1X_2(X_1-X_2)=X_1(X_1X_2-X_2X_3)-X_2(X_1X_2-X_1X_3)$.
Multiply it by $X_1-X_2$ and take expectations. On the left we get $-2U_1U_2$. On the right each difference of
two products has $L^2$ norm at most $\sqrt{2\cR}$, and $\abs{X_1-X_2}\le12$. So
\[
  1.84\le2U_1U_2\le12\big(\sqrt{U_1}+\sqrt{U_2}\big)\sqrt{2\cR}\le12\cdot2.04\cdot0.0353<0.87,
\]
a contradiction.
\end{proof}

\begin{lemma}\label[lemma]{lem:correct}
Let $p^0$ be a profile, let $Z$ be balanced with $\card Z\le\vartheta n$, and let $H$ be a set of cells with letters in $V\setminus Z$ such that
$\sum_{e\ni v,\,e\notin H}p^0_e\le\vartheta n$ for $v\notin Z$, where $\vartheta\le10^{-15}$. Then there is $b\in\R^V$ with $\abs{b(e)}\le10^9\vartheta$ such that
$\rho=\bOne_H\,p^0(1+b(\cdot))$ is an admissible density. The same is true for any $\rho\ge0$ vanishing outside $H$, with star sums $n$ at the letters outside $Z$, and with
$\abs{\rho-p^0}\le10^{-5}$ on $H$.
\end{lemma}

\begin{proof}
By \cref{lem:gap} $(H,V\setminus Z,p^0)$ is $g_0$-dense. Apply \cref{lem:inverse} with $w=p^0$ to the numbers
$y_v=\sum_{e\ni v,e\notin H}p^0_e=n-\sum_{e\in H,e\ni v}p^0_e$. Their sums over the types agree since $Z$ is balanced. This gives $b$ with $\abs{b_v}\le6\cdot10^7\vartheta$, and the star
sums of $\rho$ are right. Also $\rho\ge0$ and $\abs{\rho-p^0}\le10^{-5}$ on $H$. Under this assumption $\rho\le6.06$. Outside $H$ we have $\rho=0$, and the sum of $p^0$ there is at most
$2\vartheta n^2$, since a cell with a letter in $V_1\cap Z$ is counted in the star of this letter. So
$\E(\rho-p^0)^2\le10^{-10}+6.01\cdot2\vartheta\le2\cdot10^{-10}$. The remaining claims in \eqref{eq:density} follow from
$(\frac14+10^{-6})^{1/2}+2\cdot10^{-5}\le0.505$ and from \eqref{eq:hs} and \cref{lem:gap}, since $2\cdot2\cdot10^{-5}\le\frac23g_0$.
\end{proof}

Call a letter \emph{provisionally hot} if $m_v(w)\ge t_0$. Since $w$ vanishes outside $P\subseteq H_1$, these letters are
not in $Z_1$. The $w$-mass of the cells containing a letter with $m_v(w)<t_0$ is at most $3t_0n^2$. By Cauchy--Schwarz the number of cells of $P$ with three provisionally hot letters is at least
\begin{equation}\label{eq:manyhot}
   \frac{(1-3t_0)^2n^2}{\E w^2}\ge0.34\,n^2 .
\end{equation}
Let $H^+$ be the set of cells of $H_1$ that contain a provisionally hot letter. By \cref{lem:perron}
\begin{equation}\label{eq:warm}
  \rho^0\ge\tfrac17t_0\ \text{ on }H^+,\qquad \rho^0\le\tfrac32t_0\ \text{ on cells without a provisionally hot letter.}
\end{equation}
Therefore $(H^+,V\setminus Z_1,\rho^0)$ is $g_0$-dense, with a bound smaller than $g_0n/50$ in (ii) of \cref{def:dense}.

\subsection{Prescribing the moment}\label{sec:moment}
Let $\Delta_h=\inf_{b\in\R^V}\sum_{e\in H^+}\abs{h_e-b(e)}$. \emph{In this subsection we assume $\Delta_h\ge n^{-\omega}$} and obtain case (M) with $H=H_1$, $Z=Z_1$, $\rho^*=1$ and all principal letters
hot. By \cref{lem:direction} only (M4) remains.

Put $A_f=-n^2h_f\ge0$ for $f\in P$, $\delta=n^{-2\omega}$ and $A_0=\E w_eA_e$. By \cref{lem:perron}, $0\le A_0\le8.01\norm h_1\le9$ and $\sum_E\rho^0h=\frac12A_0$. Let
\[
   F_c=\{f\in P:A_f\le A_0+\delta\} .
\]
By Markov's inequality for the probability $w_e/n^2$, the $w$-mass of $F_c$ is at least $n^2\frac{\delta}{A_0+\delta}\ge\frac{\delta n^2}{10}$. Since $w\le8.01$ we have
$\card{F_c}\ge\delta n^2/81\ge n^{2-3\omega}$.

Let $f\in F_c$ and $\abs c\le n^{-3\omega}$. Put $v=\min(A_f/A_0,1-\delta)$, or $v=0$ if $A_0=0$. Then $0\le v\le1-\delta$ and $\abs{vA_0-A_f}\le10\delta$. The profile $q=(1-v)+v\rho^0$
satisfies $q\ge\delta$ on $E$, $q\ge\frac17t_0$ on $H^+$, and $\sum_Eqh=\frac12vA_0$. Each star loses at most $n^{0.9955}$ cells of $H_1$, so \cref{lem:correct} applies with
$\vartheta=7n^{-0.0045}$. It gives an admissible density $\rho_1=\bOne_{H}q(1+b(\cdot))$ with $\abs{b(e)}\le10^9\vartheta$. Its moment differs from that of $q$ by at most
$C\vartheta\norm h_1\le\delta$.

By duality between the norms $\norm\cdot_1$ and $\norm\cdot_\infty$ there is a function $y$ supported on $H^+$ with
$\abs y\le1$, with all star sums $0$, and with $\sum y_eh_e=\Delta_h$. Put $\rho=\rho_1+sy$, where $s$ is chosen so that
$\sum\rho h=\frac12A_f+c$. Then
\[
  \abs s\le\frac{5\delta+\delta+n^{-3\omega}}{\Delta_h}\le7n^{-\omega} .
\]
So $\rho\ge\frac18t_0$ on $H^+$ and $\rho\ge\frac\delta2\ge n^{-3\omega}$ elsewhere on $H$. The star sums are unchanged, and $\rho$ is admissible by the last statement of \cref{lem:correct}. This
proves (M4).

\subsection{Rounding the phase}\label{sec:rounding}
\emph{From now on we assume $\Delta_h<n^{-\omega}$.} So on $H^+$ the function $h$ is nearly additive. We use this to replace $\psi$ by a phase of finite order.
The provisionally hot letters are now called hot. By \eqref{eq:manyhot} and $\card{E\setminus H_1}\le n^{1.63}$ the domain $H^+$ has defect at most $n^{-0.3}$.

\begin{lemma}\label[lemma]{lem:rounding}
There are an integer $j>n^{0.57}$, a phase $\theta^\circ$ with $j\theta^\circ=0$, and a lift $w^\circ$ of $\theta^\circ$ on $H_1$ such that $\norm{w^\circ}_\infty\le n^{-0.56}$,
$\pi_{H_1}w^\circ=th$, and $\theta^\circ(e)\ne0$ for at most $n^{2-0.87\omega}$ cells of $H^+$.
\end{lemma}

\begin{proof}
Let $b=\pot_{H^+}(th)$ and $u=th-b(\cdot)$ on all cells. The phase $\phi=\psi-b$ has the lift $u$ on $H_1$. On $H^+$ we
have $u=\pi_{H^+}(t(h-a))$ for every additive $a$. So $\norm u_{1,H^+}\le Ct\Delta_h\le n^{1-0.98\omega}$. Moreover
$\norm u_{\infty,H_1}\le Ct\norm h_\infty\le n^{-0.58}$, and $\pi_{H_1}u=\pi_{H_1}(th)=th\ne0$.

Let $N=\lfloor n^{1+\omega/10}\rfloor$. The phases $i\phi$ with $0\le i\le N$ have cost at most $N\norm u_{1,H^+}\le n^{2-0.88\omega}$ on $H^+$. There are more than $Cn$ of
them. By \cref{lem:walk} two are near, so for some $1\le j\le N$ the phase $j\phi$ is near $0$. If $j\le n^{0.57}$ then $ju$ would be a small lift of $j\phi$ on $H_1$, and (a) in
\cref{sec:dense} would give $jth=0$. So $j>n^{0.57}$. By the remark after \cref{lem:dichotomy} there is a gauge $\gau$ with
$\sum_v\tn{j\phi_v-\gau_v}^2\le Cn^{1-0.88\omega}$.

Let $\epsilon_v\in(-\frac12,\frac12]$ represent $j\phi_v-\gau_v$. Choose a gauge $\gau'$ with $j\gau'=\gau$, by dividing representatives of the
constants of two types by $j$. Put $\theta^\circ_v=\phi_v-\gau'_v-\epsilon_v/j$ and $w^\circ=u-\frac1j\epsilon(\cdot)$. Then $j\theta^\circ=0$, $w^\circ$ is a lift of
$\theta^\circ$ on $H_1$, $\norm{w^\circ}_\infty\le n^{-0.58}+\frac3{2j}\le n^{-0.56}$, and $\pi_{H_1}w^\circ=\pi_{H_1}u=th$.

Let $e\in H^+$ with $\theta^\circ(e)\ne0$. Then $w^\circ_e\ne0$. The number $jw^\circ_e=ju_e-\epsilon(e)$ is an integer and is not $0$. Hence $j\abs{u_e}\ge\frac14$ or $\abs{\epsilon_v}\ge\frac14$ for
some $v\in e$. In both cases $1\le4j\abs{u_e}+16\sum_{v\in e}\epsilon_v^2$. Summing over $H^+$ we get at most
$4N\norm u_{1,H^+}+16n\sum_v\epsilon_v^2\le n^{2-0.87\omega}$ such cells.
\end{proof}

\subsection{The second collection}
Let $I$ be the set of cells of $H_1$ without hot letters and with $\theta^\circ(e)\ne0$. We distinguish two cases.
\begin{itemize}
\item If $\card I\le n^{2-0.7\omega}$, put $H_2=H_1$, declare all letters outside $Z_1$ hot, and put $\rho^*=1$ and $s=0.69\omega$.
\item If $\card I>n^{2-0.7\omega}$, put $H_2=H^+$, keep the hot letters, and put $\rho^*=\rho^0$ and $s=0.87\omega$.
\end{itemize}
In both cases the set $B$ of cells of $H_2$ with $\theta^\circ(e)\ne0$ has at most $n^{2-s}$ elements, by \cref{lem:rounding}. Let $X_1$ be a balanced set of letters outside $Z_1$ that contains all letters with more than $n^{1-\omega/10}$
cells in $B$. We can choose it with $\card{X_1}\le9n^{1-s+\omega/10}$. Put
\[
   D_0=H_2\setminus(B\cup E(X_1)),\qquad W=V\setminus(Z_1\cup X_1) .
\]
It has defect at most $n^{-\omega/2}$. Apply \cref{lem:collect} to $D_0$ with $(a,\tau,\epsilon)=(0.52,\omega/200,\omega/10)$. Let $R_2$ and $X_2$ be the sets $R$ and $X$ obtained. Put
\[
   H=D_0\setminus(R_2\cup E(X_2)),\qquad Z=Z_1\cup X_1\cup X_2 .
\]
The final hot letters are the hot letters outside $Z$.

We check \cref{def:core} with $\sigma=\omega/20$. We have $\card Z\le n^{0.62}+9n^{1-0.59\omega}+n^{0.54}\le n^{1-\omega/20}$, and $Z$ is balanced. A principal letter lies in at most
\[
  n^{0.9955}+n^{1-\omega/10}+\card{X_1\cup X_2}+n^{1-\omega/10}\le n^{1-\omega/20}
\]
cells that contain a hot letter and are not in $H$. Each cell of $H$ contains a hot letter, by the definition of $H_2$. By \eqref{eq:manyhot} and the bound on the defect at least $0.30n^2$ cells of $H$ have three hot letters.
The triple $(H,V\setminus Z,\rho^*)$ is $g_0$-dense with the bound $g_0n/20$. In the second case the cells lost in a star are those just counted, of weight at most $6.01$, and
cells without hot letters, whose total weight is at most $\frac32t_0n$ by \eqref{eq:warm}.

The phase $\theta^\circ$ is exact on $H$. We claim that $\pi_H\delta_i=0$ for all lifts of the new list. Otherwise consider the phases
$x\phi_i+y\theta^\circ$ with $0\le x\le n^{0.51}$ and $0\le y\le n^{0.55}$. On $H$ they have the lifts $x\delta_i$, and differences of these are small. If two of them are near, then
$(x-x')\pi_H\delta_i=0$, so $x=x'$. Then $(y-y')\theta^\circ$ is near $0$. It has the small lift $(y-y')w^\circ$ on $H_1$. So
$(y-y')th=0$ by (a) in \cref{sec:dense}, applied to $H_1$, and $y=y'$. But there are $n^{1.06}$ phases of cost at most $n^{2-0.005}$ on $H$, contrary to \cref{lem:walk}.

Now \cref{lem:oneline} gives (F1) and \eqref{eq:extend}. An admissible density $\rho\ge\frac18t_0$ on $H$ is obtained from \cref{lem:correct} with $p^0=\rho^*$. In the
second case $\vartheta=2t_0$ and $\rho^0\ge\frac17t_0$ on $H\subseteq H^+$. Here it is important that the correction in
\cref{lem:correct} is relative. In the first case we have obtained case (F), with $F_c=H$.

In the second case we have case (R). The cells of $I$ without letters in $X_1\cup X_2$ have three cold principal letters. Their number is at least
$n^{2-0.7\omega}-n\card{X_1\cup X_2}\ge n^{2-0.7\omega}-n^{2-0.76\omega}\ge\frac12n^{1.86}$. On them $0<\tn{\theta^\circ(e)}\le n^{-0.56}$ by \cref{lem:rounding}. This completes the proof of
\cref{thm:core}.\qed

\section{Centres, and a selection in a plane}\label{sec:selection}

\subsection{Initial centres}\label{sec:initialcentres}
Fix a core from \cref{thm:core}. We choose the set of values of the exponents and a set $F_0\subseteq F_c$ of initial
centres.

In case (M) the first set is in force and $F_0=F_c$. Then $\card{F_0}\ge n^{2-3\omega}\ge n^{2-\iota}$. In case (R) the second set is in
force, and again $F_0=F_c$, so $\card{F_0}\ge0.3n^2$.

In case (F) we look at the stars. An \emph{option} at a letter $v$ is a cell $e\ni v$ whose two other letters are
principal. Two options $e,e'$ at $v$ have the same \emph{charge} if $\chi(e\setminus v)=\chi(e'\setminus v)$ for every $\chi\in\Gamma_H$, where
$\chi(e\setminus v)$ is the sum of $\chi$ over the two other letters. An option at $v$ is \emph{rare} if at most $n^{0.40}$ options at $v$ have its
charge.
\begin{itemize}
\item \emph{Case} (F$'$). If some letter has at least $n^{1-\alpha_0}$ rare options, let $v_*$ be such a letter. The second set is in force. Let $F_0$ be
the set of cells $f\in H$ with $v_*\notin f$ such that for each of the two letters $x\in f$ whose type is not that of $v_*$, the cell through $v_*$ and $x$ is a rare
option at $v_*$. The rare options give at least $n^{1-\alpha_0}$ possible letters $x$ of each of the two types. Each pair of them determines a cell. At most
$3n^{2-\sigma}+3n$ of these cells are not in $H$ or contain $v_*$. So $\card{F_0}\ge\frac12n^{2-2\alpha_0}\ge n^{2-\iota}$.
\item \emph{Case} (F$''$). Otherwise the third set is in force and $F_0=F_c=H$.
\end{itemize}
In all cases $\card{F_0}\ge n^{2-\iota}$.

\subsection{States and domains}\label{sec:states}
We shall remove cells, letters and centres in several steps. A \emph{state} consists of sets
$F\subseteq F_0$, $R\subseteq E$, $X\subseteq V$. It determines
\begin{align*}
 D&=H\setminus(R\cup E(X)),\qquad Z'=Z\setminus X,\\
 S&=\{e\in E\setminus(H\cup R\cup E(X)):\ e\text{ contains a letter of some }f\in F\},\qquad \Xi=D\cup S .
\end{align*}
The elements of $F$ are the \emph{centres}, and $\Xi$ is the \emph{domain}. Both $D$ and $\Xi$ become smaller when $F$ becomes smaller or $R,X$ larger. For $v\in Z'$ let
$S_v$ be the set of cells of $S$ in which $v$ is the only letter of $Z'$. Let
$S_0=S\setminus\bigcup_vS_v$. Put
\[
  p_e=\E_{f\in F}\card{e\cap f}=\frac1{\card F}\sum_{x\in e}\deg_F(x),\qquad
  \bar p_v=\sum_{e\in S_v}p_e .
\]
We call a state \emph{permitted} if
\begin{equation}\label{eq:permitted}
\begin{gathered}
 \card F\ge n^{2-\upsilon/2},\quad \card X\le n^{0.35},\quad\card R\le n^{1.35},\quad
 \deg_R(v)\le n^{1-\beta}\ (v\notin X),\\
 F\cap R=\emptyset,\quad F\cap E(X)=\emptyset,\quad
 \deg_F(x)=0\ \text{or}\ \deg_F(x)\ge n^{1-\upsilon}\ (x\in V).
\end{gathered}
\end{equation}

\begin{lemma}\label[lemma]{lem:sizes}
In a permitted state the following holds.
\begin{enumerate}
\item[(i)] $p_e\le3n^{-1+\upsilon/2}$ for $e\in E$, and $p_e\ge n^{-1-\upsilon}$ for $e\in S$.
\item[(ii)] $2-n^{-\beta+\upsilon}\le\bar p_v\le2$ and $\card{S_v}\ge n^{1-\upsilon}$ for $v\in Z'$.
\item[(iii)] $\deg_S(x)\le n^{1-\sigma}$ for principal letters $x$, and $\deg_{S_0}(v)\le\card Z\le n^{1-\sigma}$ for $v\in Z'$.
\item[(iv)] $D$ is a masked domain of the core, $\Xi$ is an extension of $D$ by $Z'$, and $\Xi$ has defect at most $n^{-\sigma/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have $\deg_F\le n$, and a cell of $S$ contains a letter $x$ with $\deg_F(x)>0$. Use $n^{2-\upsilon/2}\le\card F\le n^2$.

(ii) Let $v\in Z'$. The letters of a centre are principal, so $v\notin f$ and $\sum_{e\ni v}p_e=2$ as for \eqref{eq:centre}. A cell $e\ni v$ with $p_e>0$ is not in $H$ and contains a letter of a centre. If it is not
in $S_v$ then it is in $R$, or it contains a letter of $X$ or another letter of $Z$. There are at most $n^{1-\beta}+n^{0.35}+n^{1-\sigma}$ such cells. Multiply by
the upper bound for $p_e$. The second claim follows from $\bar p_v\ge1$ and (i).

(iii) Letters of centres are hot. By (iii) of \cref{def:core} the star of a principal letter has at most $n^{1-\sigma}$ cells outside $H$ with a hot
letter. A cell of $S_0$ containing $v\in Z'$ contains another letter of $Z'$.

(iv) The bounds in \eqref{eq:permitted} are stronger than those for a mask. Each $v\in Z'$ has $S_v\ne\emptyset$, and the other letters of a cell of $S_v$ are principal and not in
$X$. Outside $D$ there are at most $3n^{2-\sigma}+n^{1.35}+n^{1.35}$ cells with a hot letter.
\end{proof}

\subsection{The selection}
We are looking for centres $f$ whose function $\card{e\cap f}$ on $S$ can be replaced by a weight that
is comparable to $p_e$, without changing its value on a given space $\cV$ of functions on $\Xi$.
In this section $G=n^\kappa$, and
\[
    Q=G^{20},\qquad l=G^{-7},\qquad d=G^{-4} .
\]
Let $\cV$ be a real space of functions on $\Xi$ of dimension at most $2$, with
\begin{equation}\label{eq:meanzero}
   \sum_{e\in S_v}p_ez_e=0\qquad(z\in\cV,\ v\in Z') .
\end{equation}
Suppose there is a function $k$ on $D$ such that $z|_D=c(z)k$ for each $z\in\cV$. Put $\mathsf b(z)=c(z)\norm k_{1}/n$. This is a linear
form on $\cV$, with $\abs{\mathsf b(z)}=\norm z_{1,D}/n$.

\begin{definition}\label[definition]{def:fits}
A centre $f\in F$ \emph{fits} $\cV$ if there are $w\colon S\to\R$ and $\vartheta\in\R$ with $\abs\vartheta\le G^{-1}$ such that
\begin{equation}\label{eq:fits}
   \sum_{e\in S}\card{e\cap f}z_e=\sum_{e\in S}w_ez_e+\vartheta\,\mathsf b(z)\qquad(z\in\cV),
\end{equation}
and
\begin{gather*}
 lp_e\le w_e\le(Q+l)p_e\quad(e\in S_0),\\
 \sum_{e\in S_v}w_e=2,\qquad \frac{2lp_e}{\bar p_v}\le w_e\le\frac{2(Q+l)p_e}{\bar p_v}\quad(v\in Z',\ e\in S_v).
\end{gather*}
\end{definition}

\begin{proposition}\label[proposition]{prop:plane}
In a permitted state let $\cV$ be as above. Then at least half of the centres fit $\cV$, or there are a set $F'\subseteq F$ with $\card{F'}\ge\card F^3/(10^5n^4)$, a function $z\in\cV$ and numbers
$m_v\le0$ $(v\in Z')$ such that
\begin{gather*}
 n\le\norm z_{1,\Xi}\le2n,\qquad \norm z_{1,D}\le7nG^{-3},\qquad \sum_{v\in Z'}\abs{m_v}\le5G^2,\\
 \sum_{e\in S_0}\card{e\cap f}\abs{z_e}+\sum_{v\in Z'}\sum_{e\in S_v}\card{e\cap f}\abs{z_e-m_v}\le69G^{-4}\qquad(f\in F').
\end{gather*}
\end{proposition}

In the second case the function $z$ is nearly equal to $0$ on $D$ and nearly additive on the cells touched by the centres in $F'$. So its
distance to the additive functions drops when $F$ is replaced by $F'$. The
size of $F'$ is a power of $n$ below that of $F$. What matters is that this loss does not depend on $G$.

\emph{Idea of the proof.} Suppose that $f$ does not fit. By a separation argument there is $z\in\cV$ for which the left side of \eqref{eq:fits} is smaller than the right side for all admissible weights. This can happen only if $z$ is nearly $0$ on the cells of $S_0$ that share a letter with $f$, and nearly constant on those of each $S_v$. But $z$ depends on $f$, and we need one $z$ for many centres. Here we use that $\dim\cV\le2$. Up to scaling $z$ lies on one of four segments, and the condition on $z$ says that it lies in the intersection of three intervals, one for each letter $x$ of $f$. The interval of $x$ depends on $x$ only. If the intersection is not empty, it contains the left end point of one of the three intervals. So the point can be chosen as a function of a single letter of $f$. Then we replace the two other intervals by the intervals of two fixed letters, chosen at random, which works for many $f$ at the same time. In the intersection of these two fixed intervals a convexity argument moves $z$ to an end point, and there are only two end points.

\begin{proof}
If $\cV=0$ each centre fits, with $w_e=p_e$ on $S_0$ and $w_e=2p_e/\bar p_v$ on $S_v$. Let $\cV\ne0$.

\smallskip\emph{Step 1. Truncated minima.}
Let $\nu_v=p/\bar p_v$, a probability on $S_v$. For $z\in\cV$ let $m_v(z)$ be the minimum of $\sum_{S_v}\nu'_ez_e$ over the probabilities $\nu'$ on
$S_v$ with $\nu'\le Q\nu_v$. The function $m_v$ is concave, and $m_v\le0$ by \eqref{eq:meanzero}. We claim
\begin{equation}\label{eq:excess}
   \E_{\nu_v}(m_v(z)-z)_+\le\frac{-m_v(z)}{Q-1} .
\end{equation}
Let $A=\{e\in S_v:z_e<m_v(z)\}$ and $a=\nu_v(A)>0$. Then $a<\frac1Q$, since otherwise $\nu_v$ conditioned on $A$ would contradict the definition of $m_v$. So $1+(Q-1)(\bOne_A-a)$ takes values in $[0,Q]$ and
has mean $1$ with respect to $\nu_v$. It gives $m_v(z)\le(Q-1)\E_{\nu_v}z\bOne_A$. Therefore $\E_{\nu_v}(m_v-z)\bOne_A=am_v-\E_{\nu_v}z\bOne_A\le-m_v/(Q-1)$.

Put $t_\pm=\max(\pm t,0)$ and
\[
   \cK(z)=Q\sum_{e\in S_0}p_e(z_e)_--2\sum_{v\in Z'}m_v(z) .
\]
This is a convex function with values in $[0,\infty)$.

\smallskip\emph{Step 2. Loads at letters.} Let $x$ be a letter outside $X\cup Z'$. Consider the following list of numbers, depending on $z$. It contains $z_e$ for each $e\in S_0$ with $x\in e$. For each $v\in Z'$ whose type is not that of $x$, it contains
$a_{v,x}-m_v(z)$, where $a_{v,x}=z_e$ if the cell $e$ through $v$ and $x$ is in $S_v$, and $a_{v,x}=0$ otherwise. Let $g_x(z)$ be the sum of the positive parts and $d_x(z)$ the sum of the negative parts
of these numbers. For a centre $f$ put $B_f(z)=\sum_{e\in S}\card{e\cap f}z_e$. Exactly two letters of $f$ have a type different from that of $v$. Hence
\begin{equation}\label{eq:balance}
   \sum_{x\in f}(g_x-d_x)=B_f-2\sum_vm_v .
\end{equation}
The absent cells, with $a_{v,x}=0$, contribute nothing to $d_x$ since $m_v\le0$. So \eqref{eq:excess} and $\bar p_v\le2$ give
\begin{equation}\label{eq:lossmean}
  \E_{f\in F}\sum_{x\in f}d_x\le\sum_{S_0}p_e(z_e)_-+\sum_v\bar p_v\E_{\nu_v}(m_v-z)_+\le\frac{\cK(z)}{Q-1} .
\end{equation}

\smallskip\emph{Step 3. Segments.} Choose a basis of $\cV$ in the unit ball of the norm $\norm\cdot_{1,\Xi}/n$ with maximal absolute determinant. By replacing a basis vector we see that every vector $z$ with $\norm z_1\le n$ has coordinates
of modulus at most $1$. So each non-zero $z\in\cV$ is a positive multiple of a point on one of at most four segments $z(s)=a+sb$, $-1\le s\le1$, where $\pm a$ and $b$ are the basis vectors. In dimension one the segments are points. On them
$n\le\norm{z(s)}_1\le2n$.

By \cref{lem:sizes} $\E_F\abs{B_f(a)}\le\max p_e\cdot n\le G$ for each basis vector $a$. Outside a fraction $2/G$ of the centres, $\abs{B_f}\le2G^2$ on all segments.
For each segment and each integer $0\le q\le10G^2/d+1$ consider the interval $\{s:\cK(z(s))\le qd\}$, and mark its two end points if it is not empty. There are $O(G^6)$ marked points. By \eqref{eq:lossmean} and Markov's inequality, the condition
\begin{equation}\label{eq:marked}
   \sum_{x\in f}d_x(z(s))\le d\quad\text{at all marked points}
\end{equation}
fails for a fraction $O(G^6\cdot G^2/(Qd))=O(G^{-8})$ of the centres. We call the centres satisfying the two conditions \emph{ordinary}. They are more than $\frac56\card F$.

We claim that
\begin{equation}\label{eq:dx}
   d_x(z(s))\le2d\quad\text{if }x\text{ belongs to an ordinary centre and }\cK(z(s))\le10G^2 .
\end{equation}
Let $q$ be the least integer with $\cK(z(s))\le qd$, and let $s_-\le s\le s_+$ be the end points for $q$. Compare functions at $s$ with their linear interpolation between $s_-$ and $s_+$, which we call the \emph{chord}. Let $\epsilon_v\ge0$ be the
amount by which $m_v$ exceeds its chord at $s$. Since the first part of $\cK$ is convex, $\cK(z(s))$ is at most its chord minus $2\sum\epsilon_v$. The chord is at most $qd\le\cK(z(s))+d$. So $\sum_v\epsilon_v\le\frac d2$. In $d_x$ the terms from $S_0$ are convex, and the terms $(m_v-a_{v,x})_+$ exceed their chords by at most
$\epsilon_v$. So $d_x(z(s))\le d+\frac d2$.

\smallskip\emph{Step 4. What failure means.} Let $f$ be an ordinary centre that does not fit. The linear forms on $\cV$ given by the right side of \eqref{eq:fits}, where on $S_v$ we restrict to $w=2(l\nu_v+(1-l)\nu')$ with probabilities $\nu'\le Q\nu_v$, form a compact convex set. It does not contain
$B_f$. By strict separation there is $z\in\cV$ such that $B_f(z)$ is smaller than the minimum of these forms at $z$. That is,
\[
 B_f(z)<l\sum_{S_0}p_ez_e-Q\sum_{S_0}p_e(z_e)_-+2(1-l)\sum_vm_v(z)-\frac{\abs{\mathsf b(z)}}G .
\]
This is homogeneous in $z$, so we may take $z=z(s)$ on one of the segments. There $\abs{B_f(z)}\le2G^2$ and $\sum_{S_0}p_e\abs{z_e}\le2G$. The right side equals
$l\sum_{S_0}p_ez_e-\cK-2l\sum_vm_v-\abs{\mathsf b}/G$, and $-2\sum m_v\le\cK$. We first get $(1-l)\cK(z)\le2G^2+2lG$, so $\cK(z)\le3G^2$. Then \eqref{eq:balance} gives
\[
 \sum_{x\in f}(g_x-d_x)+\varphi(z)\le2lG+l\cK(z)\le d,\qquad \varphi(z):=Q\sum_{S_0}p_e(z_e)_-+\frac{\abs{\mathsf b(z)}}G .
\]
With \eqref{eq:dx} we obtain
\begin{equation}\label{eq:witness}
    \sum_{x\in f}g_x(z)\le7d,\qquad\varphi(z)\le7d,\qquad\cK(z)\le10G^2 .
\end{equation}

\smallskip\emph{Step 5. A common point.} Suppose that fewer than half of the centres fit. Then at least $\frac13\card F$ ordinary centres do not fit. Choose a segment that contains points $z(s)$ with \eqref{eq:witness} for a set $F_1$ of at least $\frac1{12}\card F$ of them. For each letter $x$ of a centre in $F_1$ the set
\[
   K_x=\{s\in[-1,1]:g_x(z(s))\le7d,\ \varphi(z(s))\le7d,\ \cK(z(s))\le10G^2\}
\]
is a compact interval, since $g_x$, $\varphi$ and $\cK$ are convex. For $f\in F_1$ the three intervals $K_x$, $x\in f$, have a common point. So the largest of their left end points belongs to all three. Choose a letter $x(f)$ for which it is attained, and a type such that
$x(f)$ has this type for a set $F_2$ of at least $\frac1{36}\card F$ centres. For $x$ of this type let $t_x$ be the number of $f\in F_2$ containing $x$, and let $u_x$ be the left end point of $K_x$.

Let $y$ and $y'$ be independent uniform letters of the two other types. Fix $x$. The $t_x$ centres at $x$ have different letters of each other type. So with probability at least $(t_x/n)^2$, $y$ and $y'$ each belong to one of these centres, possibly to different ones. Then $u_x\in K_y\cap K_{y'}$. The expected number of $f\in F_2$ with $u_{x(f)}\in K_y\cap K_{y'}$, where $y$ and $y'$ belong to ordinary centres, is thus at least
$\sum_xt_x^3/n^2\ge(\sum_xt_x)^3/n^4$. Fix $y,y'$ so that this holds for a set $F_3\subseteq F_2$ with $\card{F_3}\ge\card{F_2}^3/n^4$.

\smallskip\emph{Step 6. An end point.} On the interval $K_y\cap K_{y'}=[s_-,s_+]$ both $g_y-d_y$ and $g_{y'}-d_{y'}$ lie between $-2d$ and $7d$, by \eqref{eq:dx}. As a function of $s$, $g_y-d_y$ is a linear function minus the sum of $m_v$ over the $v\in Z'$ whose type is not that of $y$. So at each $s$ the excesses $\epsilon_v$ over the chords between $s_-$ and $s_+$ satisfy $\sum\epsilon_v\le9d$, if we sum over these $v$. The same holds for $y'$. Every type differs from that of $y$ or from that of $y'$. Hence
$\sum_{v\in Z'}\epsilon_v\le18d$.

Let $f\in F_3$. The function $L_f=\sum_{x\in f}(g_x-d_x)$ is linear minus $2\sum_vm_v$, by \eqref{eq:balance}. So it lies at most $36d$ below its chord. At $s=u_{x(f)}$ it is at most $21d$. So $L_f\le57d$ at $s_-$ or at $s_+$. Choose the end point $s_*$ that works for a set $F'$ of at least half of $F_3$. Then
\[
  \card{F'}\ge\frac12\cdot\frac{\card F^3}{36^3n^4}\ge\frac{\card F^3}{10^5n^4} .
\]
At $s_*$ we have $\sum_{x\in f}(g_x+d_x)=L_f+2\sum_{x\in f}d_x\le57d+12d$ for $f\in F'$. Put $z=z(s_*)$ and $m_v=m_v(z)$. The last sum is at least the left side of the last inequality in the proposition. Moreover $\sum\abs{m_v}\le\frac12\cK(z)\le5G^2$, and $\varphi(z)\le7d$ gives
$\norm z_{1,D}=n\abs{\mathsf b(z)}\le7dGn$.
\end{proof}

\section{Closing the domain}\label{sec:closing}

We now run a procedure that removes cells, letters and centres until the domain $\Xi$ is
stable. At the end, few additional letters can be masked without creating new small phases or decreasing old
ones, and half of the centres fit.

\subsection{A norm modulo additive functions}\label{sec:section}
Consider a permitted state. For a real function $z$ on a set containing $\Xi$ put
\[
  \qn z\Xi=\min_{b\in\R^V}\sum_{e\in \Xi}\abs{z_e-b(e)} .
\]
This is a seminorm that vanishes exactly on the functions that are additive on $\Xi$. It does not increase if $\Xi$ is replaced by a subset.

We choose representatives modulo additive functions linearly. Let $b=\pot_Dz$, where $b$ vanishes outside $V\setminus(Z\cup X)$, and $y=z-b(\cdot)$ on $\Xi$. For $v\in Z'$ let
$a_v=\sum_{e\in S_v}\frac{p_e}{\bar p_v}y_e$, and $a_v=0$ for the other letters. Put
\[
      \cQ_\Xi z=y-a(\cdot)\qquad\text{on }\Xi .
\]

\begin{lemma}\label[lemma]{lem:section}
The map $\cQ_\Xi$ is linear, $z-\cQ_\Xi z$ is additive on $\Xi$, and $\cQ_\Xi z=0$ if and only if $\qn z\Xi=0$. On $D$ we have $\cQ_\Xi z=\pi_Dz$, and
$\sum_{S_v}p_e(\cQ_\Xi z)_e=0$ for $v\in Z'$. Moreover
\begin{equation}\label{eq:section}
   \norm{\cQ_\Xi z}_\infty\le C\norm z_\infty,\quad \norm a_\infty+\norm b_\infty\le C\norm z_\infty,\quad \norm{\cQ_\Xi z}_{1}\le n^{\upsilon}\qn z\Xi .
\end{equation}
If $z$ is a small lift on $\Xi$ of a phase $\theta$ and $\cQ_\Xi z\ne0$, then $\theta$ is not near $0$.
\end{lemma}

\begin{proof}
On $S_v$ we have $a(e)=a_v$. This gives the statement on the weighted sums. To see that additive functions are annihilated, let $z=c(\cdot)$ on $\Xi$. By \cref{lem:inverse} $c-b$ agrees on the active letters of $D$ with a real gauge. Subtract this gauge from $c-b$ and call the result $c'$. Then $y=c'(\cdot)$ on $\Xi$ and $c'$ vanishes at the active letters of $D$. So $y=c'_v$ on $S_v$, $a_v=c'_v$ for $v\in Z'$, and $\cQ_\Xi z=0$.

The bounds for the maximum follow from \eqref{eq:pot}. For the last bound in \eqref{eq:section} we may replace $z$ by an optimal representative, so that $\norm z_{1,\Xi}=\qn z\Xi$. By \eqref{eq:pot} $\norm y_{1,\Xi}\le\norm z_1+n\norm b_1\le C\norm z_1$. The sets $S_v$ are disjoint and
$p_e/\bar p_v\le3n^{-1+\upsilon/2}$. So $\sum_v\abs{a_v}\le3n^{-1+\upsilon/2}\norm y_1$, and each $a_v$ acts on at most $n$ cells. The last statement is (a) in \cref{sec:dense}.
\end{proof}

If $z$ is a lift on $\Xi$ of a phase $\theta$, we correct $\theta$ by the potentials $a+b$ and obtain a phase with lift $\cQ_\Xi z$. We always give corrected phases the value $0$ at the letters of $X$. No cell of $\Xi$ contains such letters.

\begin{lemma}\label[lemma]{lem:box}
Let $z_1,\dots,z_r$ be lifts on $\Xi$ of phases, with $r\le3$, such that $\cQ_\Xi z_1,\dots,\cQ_\Xi z_r$ are linearly independent, and let $q_1,\dots,q_r\ge1$ be integers with
$\sum_iq_i\norm{z_i}_{\infty}\le n^{-c}$, where $c>0$ is fixed. Then
$\card{\Gamma_\Xi}\,q_1\cdots q_r\le C\,n$.
Also, if $z$ is a lift on $\Xi$ of some phase and $\qn z\Xi\le n^{-2}$, then $\qn z\Xi=0$.
\end{lemma}

\begin{proof}
Let $z_i$ be a lift of $\theta_i$. The phases $\chi+\sum_ix_i\theta_i$ with $\chi\in\Gamma_\Xi$, $0\le x_i<q_i$ have lifts $\sum x_iz_i$. If two of them are near, \cref{lem:section} gives $\sum(x_i-x_i')\cQ_\Xi z_i=0$, so $x=x'$, and then the
elements of $\Gamma_\Xi$ agree. Their cost on $\Xi$ is at most $n^{2-c}$. By \cref{lem:sizes} the defect of $\Xi$ is at most $n^{-\sigma/2}$. Apply \cref{lem:walk}.

For the second statement we may replace $z$ by an optimal representative. It is a lift of another phase, and $\norm z_1\le n^{-2}$. If $\cQ_\Xi z\ne0$ we get a contradiction from the first statement with $r=1$ and $q_1=\lfloor n^{3/2}\rfloor$.
\end{proof}

\subsection{The list of phases}
During the procedure we maintain a list $\phi_1,\dots,\phi_\ell$ of phases with lifts $\delta_i$ on $\Xi$ such that
\begin{equation}\label{eq:list}
  \norm{\delta_i}_\infty\le n^{-s_0/5},\qquad
  \phi_i\text{ is not near any }\textstyle\sum_{j<i}c_j\phi_j,\ c_j\in\{0,\pm1\} .
\end{equation}
The second property does not depend on the domain. As in the proof of \cref{lem:collect}, the combinations with coefficients $0$ or $1$ are pairwise not near. Hence
$2^\ell\le Cn$ and $\ell<4\log n$.

For $x\in\R^\ell$ put $z_x=\sum x_i\delta_i$. If $x\in\Z^\ell$ this is a lift of $\sum x_i\phi_i$. Let
\[
   \nu=n^{-100(1+\lceil\log n\rceil)},\qquad \cN_\Xi(x)=\qn{z_x}\Xi+\nu\norm x_\infty .
\]
The seminorm $\qn{z_x}\Xi$ may vanish for $x\ne0$. The next lemma shows that we can always choose $x$ of reasonable size.

\begin{lemma}\label[lemma]{lem:antecedent}
For each $x\in\R^\ell$ there is $x'\in\R^\ell$ with $\qn{z_x-z_{x'}}\Xi=0$ and $\cN_\Xi(x')\le2\qn{z_x}\Xi$.
\end{lemma}

\begin{proof}
Let $K=\{y:\qn{z_y}\Xi=0\}$ and let $x'$ be the orthogonal projection of $x$ to $K^\perp$. It suffices to show $\qn{z_{x'}}\Xi\ge n^{-8\ell-5}\norm{x'}_\infty$, since $8\ell+5\le100(1+\lceil\log n\rceil)$. Suppose that this fails. Then $x'\ne0$, and we normalize $\norm{x'}_\infty=1$. By Dirichlet's theorem there are an integer $1\le k\le n^{8\ell}$ and
$a\in\Z^\ell$ with $\norm{kx'-a}_\infty\le n^{-8}$. Then
\[
  \ip a{x'}\ge k\abs{x'}^2-\ell n^{-8}\ge1-\ell n^{-8}>0 ,
\]
so $a\notin K$. But $\qn{z_a}\Xi\le k\qn{z_{x'}}\Xi+\ell n^{-8}n^2<n^{-5}+\ell n^{-6}<n^{-2}$. This contradicts \cref{lem:box}.
\end{proof}

\subsection{Testing the maximum}\label{sec:test}
Small phases should also have a small maximum. Let $s=s_i$ be the exponent of the current layer. A \emph{round} starts with the current domain
$\Xi_\circ$ and the current list. Choose vectors $x_1,\dots,x_\ell$ in the unit ball of $\cN_{\Xi_\circ}$ with maximal $\abs{\det(x_1,\dots,x_\ell)}$. By replacing one vector we see that every $x$ satisfies
\begin{equation}\label{eq:coordinates}
   x=\sum c_jx_j,\qquad\abs{c_j}\le\cN_{\Xi_\circ}(x) .
\end{equation}
Let $y_j$ be an optimal representative of $z_{x_j}$, so that $z_{x_j}-y_j$ is additive on $\Xi_\circ$ and $\norm{y_j}_{1,\Xi_\circ}\le1$. Add to $R$ the cells where $\sum_j\abs{y_j}>n^{-1-s}$. There are at most $\ell n^{1+s}$ of them.
While the list and the layer remain the same, $\Xi$ may become smaller. We start a new round as soon as
\begin{equation}\label{eq:restart}
    \cN_\Xi(x)<\frac{\cN_{\Xi_\circ}(x)}{2\ell}\quad\text{for some }x\in\R^\ell .
\end{equation}

\begin{lemma}\label[lemma]{lem:rounds}
For a fixed list and a fixed layer there are at most $C(\log n)^3$ rounds. As long as \eqref{eq:restart} does not hold, we have for every $x\in\R^\ell$
\begin{equation}\label{eq:sup}
  \norm{\cQ_\Xi z_x}_\infty\le C\ell\,n^{-1-s}\qn{z_x}\Xi .
\end{equation}
\end{lemma}

\begin{proof}
Suppose \eqref{eq:restart} holds for $x=\sum c_jx_j$. Since $\cN_{\Xi_\circ}(x)\le\sum\abs{c_j}$, some $\abs{c_j}>2\cN_\Xi(x)$. Replace $x_j$ by $x/\cN_\Xi(x)$. All vectors are now in the unit ball of $\cN_\Xi\le\cN_{\Xi_\circ}$, and the determinant has more than doubled. So the maximal determinant at least doubles from one round to the next. Since $\nu\norm x_\infty\le\cN_\Xi(x)\le n^3\norm x_\infty$, it always lies between $n^{-3\ell}$ and $\ell!\,\nu^{-\ell}$. This gives the bound on the number of rounds.

For \eqref{eq:sup} we may replace $x$ by the vector $x'$ from \cref{lem:antecedent}, because $\cQ_\Xi$ annihilates additive functions. Then \eqref{eq:coordinates} gives $x'=\sum c_jx_j$ with
$\abs{c_j}\le\cN_{\Xi_\circ}(x')\le2\ell\cN_\Xi(x')\le4\ell\qn{z_x}\Xi$. On $\Xi$ the function $z_{x'}$ differs from $\sum c_jy_j$ by an additive function, and
$\abs{\sum c_jy_j}\le4\ell\qn{z_x}\Xi\,n^{-1-s}$ since the cells with large values have been removed. Apply \eqref{eq:section}.
\end{proof}

Put
\[
  \cL_\Xi=\{\cQ_\Xi z_x:x\in\Z^\ell\},\qquad
  \cV_\Xi=\operatorname{span}_\R\{\zeta\in\cL_\Xi:\qn\zeta \Xi\le n^{1+\gamma}\} .
\]
We call the elements of $\cL_\Xi$ with $\qn\zeta \Xi\le n^{1+\gamma}$ \emph{generators}. Each of them is a lift on $\Xi$ of a phase, namely of an integer combination of the list corrected by potentials. By \cref{lem:box} a non-zero $\zeta\in\cL_\Xi$ has $\qn\zeta \Xi>n^{-2}$. In particular $\cL_\Xi\cap\cV_\Xi$ is a discrete subgroup of $\cV_\Xi$.

\begin{lemma}\label[lemma]{lem:plane}
Suppose that \eqref{eq:restart} does not hold.
\begin{enumerate}
\item[(i)] There is a function $k$ on $D$ such that each $\zeta\in\cV_\Xi$ is on $D$ a multiple of $k$. In case \textup{(M)} we can take $k=\wh h=\pi_D(h|_D)$. In the other cases $\zeta|_D=0$.
\item[(ii)] If $s=0.34$ then $\dim\cV_\Xi\le2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\zeta$ be a generator. By \eqref{eq:sup} $\norm\zeta_\infty\le C\ell n^{\gamma-s}$, so $\zeta$ is a small lift. If $z'$ is its optimal representative, then $\zeta|_D=\pi_Dz'$ has norm at most $Cn^{1+\gamma}$. Since $\gamma<\xi/4$, and $\gamma<\omega/400$ in the second and third sets, (i) follows from (M2) or (F1) and $\pi_D\zeta=\zeta$ on $D$. If there were three linearly independent generators at $s=0.34$, then \cref{lem:box} with $q_i=\lfloor n^{s-2\gamma}\rfloor$ would give $n^{1.02-6\gamma}\le Cn$.
\end{proof}

\subsection{The procedure}\label{sec:procedure}
Start in layer $0$ with $F=F_0$, $R=\emptyset$, and the empty list. Let $X=\emptyset$, except in case (F$'$), where $X=\{v_*\}$. First restore the conditions \eqref{eq:permitted}, in the way described below the list. This is necessary because $F_0$ may contain centres with letters of small degree in $F_0$. Then perform the first of the following operations that is possible, where $s=s_i$ in layer $i$, restore the conditions again, and continue in this way.

\begin{enumerate}
\item[(P1)] \emph{Extend the list.} Suppose that there are $A\subseteq V$ with $\card A\le n^{s-\beta/10}$ and a phase $\phi$ that is not near any combination of the list with coefficients in $\{0,\pm1\}$, with
\begin{equation}\label{eq:energy}
   \sum_{e\in \Xi\setminus E(A)}\tn{\phi(e)}^2\le n^{1+\gamma/5} .
\end{equation}
Add $\phi$ to the list, add $A$ to $X$, and add to $R$ the at most $n^{1+\gamma/5+2s_0/5}$ cells $e\in \Xi\setminus E(A)$ with $\tn{\phi(e)}>n^{-s_0/5}$.
\item[(P2)] \emph{New round.} If no round has been started for the current list and layer, or if \eqref{eq:restart} holds, start a new round.
\item[(P3)] \emph{Next layer.} If $\dim\cV_\Xi\ge3$, replace $i$ by $i+1$.
\item[(P4)] \emph{Reduce.} If $\dim\cV_\Xi\le2$ and fewer than half of the centres fit $\cV_\Xi$, replace $F$ by the set $F'$ of \cref{prop:plane}. We use $\cV=\cV_\Xi$ and the function $k$ of \cref{lem:plane}. Condition \eqref{eq:meanzero} holds by \cref{lem:section}.
\end{enumerate}
If none is possible, stop. \emph{Restoring} the conditions means the following three steps, in this order. Add to $X$ every letter $v\notin X$ whose degree in $R$ exceeds $n^{1-\Delta}$ in layer $0$, or $n^{1-\beta}$ in later layers. Remove from $F$ the centres that are in $R\cup E(X)$. Finally, as long as some letter $x$ has $0<\deg_F(x)<n^{1-\upsilon}$, remove all centres containing $x$. This takes care of all conditions in \eqref{eq:permitted} except the bounds for $\card F$, $\card X$ and $\card R$, which we prove below. By the \emph{states of the procedure} we mean the state after the first restoration and the states after the restoration that follows an operation. The operations are defined only if the state is permitted.

Let $R_i$ and $X_i$ be the sets of cells and letters added to $R$ and $X$ in layer $i$. The initial letter $v_*$ belongs to $X_0$.

\begin{lemma}\label[lemma]{lem:reduction}
There are fewer than $k_0=\lceil2/\kappa\rceil$ reductions \textup{(P4)} as long as the states are permitted.
\end{lemma}

\begin{proof}
\emph{The gain.} Let $\Xi$ be the domain before a reduction and $\widetilde \Xi$ the domain after it, when \eqref{eq:permitted} has been restored with the final set $\widetilde F\subseteq F'$. Let $z$ and $m_v$ be as in \cref{prop:plane}. Since $\cQ_\Xi z=z$, \eqref{eq:section} gives
$\qn z\Xi\ge n^{1-\upsilon}$. On $\widetilde \Xi$ subtract the additive function with values $m_v$ at $v\in Z'$. On $D$ this function is $0$ and $\norm z_{1,D}\le7nG^{-3}$. Each cell $e\in\widetilde \Xi\setminus D$ contains a letter of degree at least $n^{1-\upsilon}$ in $\widetilde F$, so
$\sum_{f\in\widetilde F}\card{e\cap f}\ge n^{1-\upsilon}$. Summing the last inequality of \cref{prop:plane} over $\widetilde F$ we get
\[
   \sum_{e\in\widetilde \Xi\cap S_0}\abs{z_e}+\sum_v\sum_{e\in\widetilde \Xi\cap S_v}\abs{z_e-m_v}\le n^{-1+\upsilon}\cdot n^2\cdot69G^{-4} .
\]
On $S_0$ the additive function costs at most $\sum_v\abs{m_v}\deg_{S_0}(v)\le5G^2n^{1-\sigma}$. Altogether $\qn z{\widetilde \Xi}\le n^{1-3\kappa+2\upsilon}$. Hence $\zeta=\frac{n^{1+\gamma}}{\qn z\Xi}z\in\cV_\Xi$ satisfies
\begin{equation}\label{eq:gain}
    \qn\zeta \Xi=n^{1+\gamma},\qquad \qn\zeta{\widetilde \Xi}\le n^{1+\gamma-\kappa} .
\end{equation}

\emph{Many phases.} Let $q=\lfloor n^\kappa/(20k_0)\rfloor$. We claim that after $j\le k_0$ reductions there are $q^j$ phases, no two of which are near, each with a lift $z$ on the current domain $\Xi$ such that $\norm z_\infty\le jn^{-s_0/2}$ and $\qn z\Xi\le3jn^{1+\gamma}$. For $j=0$ take the phase $0$. The claim remains true when $\Xi$ becomes smaller, because nearness does not refer to the domain. Suppose it holds for $j<k_0$ before the next reduction. Write
$\zeta=c_1\zeta_1+c_2\zeta_2$ with generators $\zeta_1,\zeta_2$, where a term may be absent. For $0\le a<q$ let
\[
   \zeta^{(a)}=\sum_i[10k_0a\,c_i]\,\zeta_i\in\cL_\Xi,
\]
where $[\cdot]$ is a nearest integer. Then $\qn{\zeta^{(a)}-10k_0a\zeta}\Xi\le n^{1+\gamma}$. By \eqref{eq:gain}
\[
  \qn{\zeta^{(a)}}\Xi\le n^{1+\gamma+\kappa},\quad
  \qn{\zeta^{(a)}-\zeta^{(a')}}\Xi\ge(10k_0-2)n^{1+\gamma}\ (a\ne a'),\quad
  \qn{\zeta^{(a)}}{\widetilde \Xi}\le2n^{1+\gamma} .
\]
By \eqref{eq:sup} $\norm{\zeta^{(a)}}_\infty\le C\ell n^{-s_0+\gamma+\kappa}\le n^{-s_0/2}$. Add to each old phase a phase with lift $\zeta^{(a)}$, in all $q^{j+1}$ ways. The bounds for the lifts on $\widetilde \Xi$ are as claimed. Consider two of the new phases. If they have the same $a$, they are not near, since the old phases are not. If $a\ne a'$, their difference has on $\Xi$ a small lift of norm
$\qn\cdot\Xi$ at least $(10k_0-2-6j)n^{1+\gamma}>0$. By \cref{lem:section} it is not near $0$. This proves the claim.

For $j=k_0$ there would be $q^{k_0}\ge n^{3/2}$ phases, whose cost on $\Xi$ is at most $C n^{2-s_0/2}$. This contradicts \cref{lem:walk}.
\end{proof}

\begin{proposition}\label[proposition]{prop:closing}
All states of the procedure are permitted, and it stops in some layer $I$, in a state where at least half of the centres fit $\cV_\Xi$, and \eqref{eq:sup} holds with $s=s_I$. For all $i\le I$ we have
\begin{equation}\label{eq:budget}
\begin{gathered}
 \card{R_i}\le n^{1+s_i+\beta/50},\quad \card{X_0}\le n^{s_0+\Delta+\beta/50}\le n^{2\Delta},\quad \card{X_i}\le n^{s_i+\beta+\beta/50}\ (i\ge1),\\
 \deg_{R_0}(v)\le n^{1-\Delta}\ (v\notin X_0),\qquad \deg_R(v)\le n^{1-\beta}\ (v\notin X).
\end{gathered}
\end{equation}
Moreover:
\begin{enumerate}
\item[(i)] For $i<I$ let $\Xi_i$ be the domain at the end of layer $i$. Then $\dim\cV_{\Xi_i}\ge3$, and \eqref{eq:sup} holds for $\Xi_i$ with $s=s_i$. The list at that time is an initial part of the final list, and $\Xi_0\supseteq \Xi_1\supseteq\dots\supseteq \Xi$.
\item[(ii)] If $\card A\le n^{s_I-\beta/10}$, then every phase with \eqref{eq:energy} for the final domain $\Xi$ is near a combination of the final list with coefficients in $\{0,\pm1\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
We show by induction on the number of operations that the states are permitted. The centres are counted below, for all states at once. Apart from this the first state is permitted, since there $R=\emptyset$ and $\card X\le1$, and in case (F$'$) no centre contains $v_*$. Suppose now that all states so far are permitted, and consider the next operation. There are at most $4\log n$ extensions of the list, a bounded number of layers, at most $C(\log n)^3$ rounds for each list and layer, and fewer than $k_0$ reductions. So there are at most $(\log n)^5$ operations, including the next one. In layer $i$ each operation adds at most $\ell n^{1+s_i}$ cells to $R$, since $\gamma/5+2s_0/5<s_0$. This gives the bound for $\card{R_i}$. The sets $A$ in (P1) contribute at most $(\log n)^5n^{s_i-\beta/10}$ letters to $X_i$. In addition, at most $3\card R/n^{1-\Delta}$ letters have large degree in layer $0$, and at most $3\card R/n^{1-\beta}$ in layer $i\ge1$, where $\card R\le Cn^{1+s_i}(\log n)^6$. This proves \eqref{eq:budget}, and in particular $\card X\le n^{0.35}$ and $\card R\le n^{1.35}$.

We turn to the centres. Except in reductions, the total number of centres lost in the whole procedure, including the first restoration, is at most $\card R+n\card X+3n\cdot n^{1-\upsilon}\le4n^{2-\upsilon}$. In the last step of the restoration each letter is used at most once, because its degree in $F$ is $0$ afterwards. We claim that $\card F\ge n^{2-4^{j+1}\iota}$ in every state after $j$ reductions. For $j=0$ we have $\card F\ge n^{2-\iota}-4n^{2-\upsilon}\ge n^{2-4\iota}$, in particular in the first state. By \cref{prop:plane} the next reduction leaves at least
\[
   \frac{n^{6-3\cdot4^{j+1}\iota}}{10^5n^4}-4n^{2-\upsilon}\ge n^{2-4^{j+2}\iota}
\]
centres, as long as $4^{j+2}\iota<\upsilon/2$. This holds for $j\le k_0$ by \eqref{eq:chain}, as $k_0+2\le\lceil5/\kappa\rceil$. So $\card F\ge n^{2-\upsilon/2}$ in the first state and in the new state, and these states are permitted.

Since there are at most $(\log n)^5$ operations, the procedure stops. In layer $i$ with $s_i=0.34$, (P3) is impossible by \cref{lem:plane}. At the end none of the operations is possible. This gives (ii), \eqref{eq:sup}, and the statement on the fitting centres. At the end of a layer $i<I$, (P1) and (P2) were impossible and $\dim\cV_\Xi\ge3$. This is (i).
\end{proof}

From now on $F,R,X,D,S,\Xi$ and the list refer to the final state, and $s=s_I$.

\subsection{Stability under a last mask}
\begin{lemma}\label[lemma]{lem:resist}
Let $A\subseteq V$ with $\card A\le n^{s-\beta/10}$ and $\Xi'=\Xi\setminus E(A)$. Then $\qn{z_x}\Xi\le2\qn{z_x}{\Xi'}$ for all $x\in\R^\ell$.
\end{lemma}

\begin{proof}
Let $z=\cQ_\Xi z_x$ and $q=\qn z\Xi$. Let $c\in\R^V$ be optimal on $\Xi'$, that is, $\sum_{\Xi'}\abs{z_e-c(e)}=\qn z{\Xi'}$. By \eqref{eq:section}
$\sum_{\Xi'}\abs{c(e)}\le2\norm z_1\le2n^\upsilon q$. The set $D'=D\cap \Xi'$ is again a masked domain. Since $c(\cdot)$ is additive, we can change $c$ by a real gauge so that on the active letters of $D'$ it equals $\pot_{D'}c(\cdot)$. So \eqref{eq:pot} gives $\sum\abs{c_y}\le Cn^{-1+\upsilon}q$ over these letters. For $v\in Z'\setminus A$
\[
   \card{S_v\cap \Xi'}\,\abs{c_v}\le\sum_{e\in S_v\cap \Xi'}\Big(\abs{c(e)}+\sum_{y\in e\setminus v}\abs{c_y}\Big) .
\]
Here $\card{S_v\cap \Xi'}\ge n^{1-\upsilon}-\card A\ge\frac12n^{1-\upsilon}$. Sum over $v$. Each $y$ occurs in at most $n$ cells. So $\sum_{v\in Z'\setminus A}\abs{c_v}\le n^{-1+3\upsilon}q$. Now let $c$ be $0$ at the other letters, that is, on $A\cup X$. Every remaining letter lies in at most $\card A$ cells of $E(A)$. Hence by \eqref{eq:sup}
\[
   \qn z\Xi\le\qn z{\Xi'}+\sum_{e\in \Xi\cap E(A)}(\abs{z_e}+\abs{c(e)})
   \le\qn z{\Xi'}+\card A\big(n\cdot C\ell n^{-1-s}+2n^{-1+3\upsilon}\big)q ,
\]
and the last term is at most $\frac q2$.
\end{proof}

\section{Signatures}\label{sec:signatures}

We encode all small phases of the final domain in one compact group, and count how many
small boxes of this group are occupied by removed cells.

\subsection{An integral basis}
\begin{lemma}\label[lemma]{lem:basis}
Let $d=\dim\cV_\Xi\le2$. The group $\cL_\Xi\cap\cV_\Xi$ has a $\Z$-basis $w_1,\dots,w_d$ such that the numbers $t_j=\qn{w_j}\Xi$ satisfy
$t_j\le2n^{1+\gamma}$ and
\begin{equation}\label{eq:basis}
   \abs{a_j}\,t_j\le3\,\Big\lVert\sum_ia_iw_i\Big\rVert_{/\Xi}\qquad(a\in\R^d).
\end{equation}
\end{lemma}

\begin{proof}
The seminorm is a norm on $\cV_\Xi$, and the group is discrete. Let $d\ge1$ and let $w_1$ be a non-zero element of smallest norm. Then $t_1\le n^{1+\gamma}$. By division with remainder $w_1$ generates the elements on the line $\R w_1$. This is enough for $d=1$.

Let $d=2$. Modulo $\R w_1$ every element of the group has a representative in the group whose norm exceeds the quotient norm by at most $t_1/2$. So the image of the group in the quotient is discrete, and cyclic. Let $r$ be the quotient norm of a generator, and let $w_2$ be a representative with $t_2\le r+\frac{t_1}2$. Then $w_1,w_2$ is a basis. Since
$t_1\le t_2$ we get $t_2\le2r$. Some generator of $\cV_\Xi$ is not in $\R w_1$, so $r\le n^{1+\gamma}$. Finally $\qn{a_1w_1+a_2w_2}\Xi\ge\abs{a_2}r\ge\frac12\abs{a_2}t_2$, and the triangle inequality gives the bound for $a_1$.
\end{proof}

By \eqref{eq:sup} $\norm{w_j}_\infty\le C\ell n^{-1-s}t_j\le n^{-s+2\gamma}$. Let $\theta_j$ be the phase with lift $w_j$. It is an integer combination of the list, corrected by potentials, and it is $0$ on $X$. Let $\Gamma_\Xi$ be as in (c) of \cref{sec:dense}. For
$v\notin X$ let $\ev_v$ be the element $\chi\mapsto\chi_v$ of the dual group $\wh\Gamma_\Xi$.

\begin{definition}\label[definition]{def:signature}
The \emph{signature} of a letter $v\notin X$ is
\[
   \sg(v)=\big(\ev_v,\theta_1(v),\dots,\theta_d(v)\big)\in\cG:=\wh\Gamma_\Xi\times\T^d,
\]
and $\sg(v)=0$ for $v\in X$. The signature of a cell $e$ is $\sg(e)=\sum_{v\in e}\sg(v)$. The \emph{load} of a letter is
\[
   c_v=\sum_j\frac1{t_j}\sum_{e\in \Xi,\,e\ni v}\abs{w_j(e)} .
\]
\end{definition}

For $r\ge0$ let $\cB(r)$ be the set of elements $(0,x_1,\dots,x_d)$ of $\cG$ with $\tn{x_j}\le rt_j$ for all $j$. So the finite part must vanish. Two elements are \emph{$r$-close} if their difference is in $\cB(r)$.

\begin{lemma}\label[lemma]{lem:loads}
We have $c_v=0$ for $v\in X$, $\sum_vc_v\le6n^{\upsilon}$, and
\begin{equation}\label{eq:volume}
   \card{\Gamma_\Xi}\prod_j\frac{n^{1+s-2\gamma}}{t_j}\le Cn .
\end{equation}
\end{lemma}

\begin{proof}
Since $w_j=\cQ_\Xi w_j$, \eqref{eq:section} gives $\norm{w_j}_1\le n^{\upsilon}t_j$. This proves the first bounds. For \eqref{eq:volume} use \cref{lem:box} with the integer parts of the factors. They are at least $1$, and the multiples have maximum at most $C\ell n^{-2\gamma}$.
\end{proof}

\subsection{Boxes}
For a layer $0\le i\le I$ put
\begin{equation}\label{eq:grid}
   r_i=n^{-1-s_i-100\beta},\qquad N_{ij}=\Big\lceil\frac1{r_it_j}\Big\rceil .
\end{equation}
Divide the $j$-th circle into $N_{ij}$ equal half-open arcs, beginning at $0$. A \emph{box of level $i$} is a product of one point of $\wh\Gamma_\Xi$ and one arc in each circle. Since $r_it_j\le2n^{\gamma-s_0}<1$, \eqref{eq:volume} shows that the number of boxes of level $i$ is
at most
\begin{equation}\label{eq:allboxes}
   \card{\Gamma_\Xi}\prod_j\frac2{r_it_j}\le Cn^{1+2(s_i-s)+200\beta+4\gamma}\le n^{1+201\beta} .
\end{equation}
If $d<2$, this bound is even better. Two elements of a box of level $i$ are $r_i$-close. Since the arcs of a circle are equal, a translate of a box meets at most $4$ boxes.

For $i\ge1$ we can do much better for the cells that were still present at the end of the previous layer, because at that time
there were three independent directions.

\begin{lemma}\label[lemma]{lem:boxes}
Let $1\le i\le I$. Each of the following families occupies at most $n^{1-3s_{i-1}+300\beta}$ boxes of level $i$.
\begin{enumerate}
\item[(a)] The signatures $\sg(e)$ of the cells $e\in \Xi_{i-1}$ without letters in $X$.
\item[(b)] For a fixed $v\in X$, the signatures $\sg(e)$ of the cells $e\in \Xi_{i-1}$ with $e\cap X=\{v\}$.
\item[(c)] The differences $\sg(e)-\sg(e')$, where $e,e'\in \Xi_{i-1}$ have a common letter $v$, which may vary with the pair, and $e\setminus v$, $e'\setminus v$ contain no letters of $X$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\Xi_-=\Xi_{i-1}$, $s_-=s_{i-1}$, and let $X_-$ be the set $X$ at the end of layer $i-1$. By \cref{prop:closing} $\cV_{\Xi_-}$ contains three linearly independent generators $y_1,y_2,y_3$. So $y_l=\cQ_{\Xi_-}z_{x_l}$ for integer vectors $x_l$, $\qn{y_l}{\Xi_-}\le n^{1+\gamma}$, and by \eqref{eq:sup}
\[
   \norm{y_l}_\infty\le\mu:=C\ell n^{\gamma-s_-} .
\]
Let $\psi_l$ be the phase with lift $y_l$ on $\Xi_-$. It is defined at the letters outside $X_-$.

\emph{Three characters.} Restrict $y_l$ to $\Xi$. Since $y_l$ differs from $z_{x_l}$ by an additive function, $\cQ_\Xi y_l=\cQ_\Xi z_{x_l}\in\cL_\Xi$, and $\qn{y_l}\Xi\le n^{1+\gamma}$. Therefore
\[
  \cQ_\Xi y_l=\sum_jh_{lj}w_j,\qquad h_{lj}\in\Z,\quad\abs{h_{lj}}t_j\le3n^{1+\gamma} .
\]
By \eqref{eq:section} the phase $\psi_l-\sum_jh_{lj}\theta_j$ becomes exact on $\Xi$ after a correction by potentials of size $O(\mu)$. So there are $\chi_l\in\Gamma_\Xi$ and a gauge $\gau_l$ such that
\begin{equation}\label{eq:reading}
   \psi_l(v)=\Psi_l(\sg(v))+\gau_l(v)+O(\mu)\quad(v\notin X),\qquad\Psi_l(f,x)=f(\chi_l)+\sum_jh_{lj}x_j .
\end{equation}
Here $\Psi_l\colon\cG\to\T$ is a homomorphism.

\emph{Independence.} Let $O=\wh\Gamma_\Xi\times\prod_j(\frac1{N_{ij}}\Z/\Z)$. This is the finite group of the lower corners of the boxes. Let $q=\lfloor n^{s_--2\gamma}\rfloor$. We claim that for $0\ne c\in\Z^3$ with $\abs{c_l}<q$ the homomorphism
$\sum_lc_l\Psi_l$ is not trivial on $O$. Suppose it is. On $\wh\Gamma_\Xi$ it is evaluation at $\sum c_l\chi_l$, so this element is trivial. On the $j$-th circle we find that $N_{ij}$ divides $\sum_lc_lh_{lj}$. But
\[
   \Big|\sum_lc_lh_{lj}\Big|\le\frac{9qn^{1+\gamma}}{t_j}<\frac1{r_it_j}\le N_{ij},
\]
because $9qn^{1+\gamma}r_i\le9n^{-\gamma-100\beta+s_--s_i}<1$. So this sum is $0$, and $\sum c_l\Psi_l=0$ on $\cG$. By \eqref{eq:reading} the phase $\sum c_l\psi_l$ is within $O(q\mu)\le n^{-\gamma/2}$ of a gauge at all letters outside $X$. As $\card X\le n^{0.35}$, it is near $0$. But on $\Xi_-$ it has the lift $\sum c_ly_l$, which is small and is a non-zero value of $\cQ_{\Xi_-}$. This contradicts \cref{lem:section} for $\Xi_-$.

\emph{Values on the families.} Let $e\in \Xi_-$, $v\in e$, and suppose that $e\setminus v$ contains no letter of $X$. Since $\sum_{x\in e}\psi_l(x)\equiv y_l(e)=O(\mu)$ and $\gau_l$ is a gauge, \eqref{eq:reading} gives
\begin{equation}\label{eq:angles}
  \sum_{x\in e\setminus v}\Psi_l(\sg(x))=\gau_l(v)-\psi_l(v)+O(\mu) .
\end{equation}
In (b) the signature of $v$ is $0$, so $\Psi_l(\sg(e))$ is within $O(\mu)$ of an angle $u_l$ that depends only on $v$. In (c) the signatures of $v$ cancel, and the difference of \eqref{eq:angles} for $e$ and $e'$ gives $u_l=0$. In (a) use \eqref{eq:angles} and \eqref{eq:reading} at $v$. Again $u_l=0$.

Replacing an element of $\cG$ by the lower corner of its box changes $\Psi_l$ by at most $\sum_j\abs{h_{lj}}r_it_j\le6n^{1+\gamma}r_i\le\mu$. So in each of the three cases, the corners $o$ of the occupied boxes satisfy $\tn{\Psi_l(o)-u_l}\le C\mu$ for $l=1,2,3$.

\emph{Counting.} For $o\in O$ let
\[
  \Sigma(o)=\sum_{k\in\{0,\dots,q-1\}^3}\ee\Big(\sum_lk_l(\Psi_l(o)-u_l)\Big) .
\]
By independence, different $k$ give different characters of $O$. Hence $\sum_{o\in O}\abs{\Sigma(o)}^2=q^3\card O$. At the corners of occupied boxes the phases in the sum are $O(q\mu)=O(n^{-\gamma/2})$, so $\abs{\Sigma(o)}^2\ge\frac14q^6$. The number of occupied boxes is therefore at most
$4q^{-3}\card O\le4q^{-3}n^{1+201\beta}\le n^{1-3s_-+300\beta}$, by \eqref{eq:allboxes}.
\end{proof}

\section{The patch}\label{sec:patch}

We recall the objects that we use. The final state of \cref{prop:closing} consists of the centres $F$, the removed cells $R=\bigcup R_i$ and the removed letters $X=\bigcup X_i$, divided according to the layer $i\le I$ of their removal, with the bounds \eqref{eq:budget}. The domain is $\Xi=D\cup S$, and $\Xi_{i-1}\supseteq\Xi$ is the domain at the end of layer $i-1$. The signature $\sg(v)\in\cG$ of a letter and its load $c_v$ were introduced in \cref{def:signature}. Signatures are divided into boxes of level $i$, and $\cB(r)$ is a small neighbourhood of $0$. By \cref{lem:boxes} the cells of $\Xi_{i-1}$ occupy few boxes of level $i$.

\subsection{Statement}
For a centre $f\in F$ let $\Fix_f$ be the set of cells outside $\Xi$ that contain a letter of $f$. Since $f\in \Xi$, such a cell $e$ has
$\card{e\cap f}=1$. So $\Phi_f=1$ on $\Fix_f$ and $\Phi_f=0$ at the other cells outside $\Xi$. Each cell of $\Fix_f$ is in $R$ or contains a
letter of $X$, by the definition of $\Xi$. Each letter of $X$ lies in exactly two cells of $\Fix_f$.

\begin{proposition}\label[proposition]{prop:patch}
For all but $n^{2-3\upsilon/4}$ centres $f\in F$ there is a set $T$ of cells outside $\Xi$, the \emph{patch}, such that
\begin{enumerate}
\item[(i)] $\card T\le n^{0.45}$, $\deg_T(v)\le2$ for all $v\in V$, and $\deg_T(v)=2$ for $v\in X$,
\item[(ii)] at most $n^{s-\beta/10}$ letters $v\notin X$ have $\deg_T(v)=2$,
\item[(iii)] $\sum c_v\le n^{-\beta/30}$, where the sum is over the letters $v\notin X$ with $\deg_T(v)>0$,
\item[(iv)] $\sum_{e\in T}\sg(e)-\sum_{e\in\Fix_f}\sg(e)\in\cB(n^{-1-\beta/30})$.
\end{enumerate}
\end{proposition}

By \eqref{eq:permitted} $\card F\ge n^{2-\upsilon/2}$, so most centres have a patch. The set $\Fix_f$ itself satisfies (iv) and covers $X$ twice, but a letter outside $X$ may lie in many of its cells. We have to replace its cells by others with nearly the same signatures. \Cref{tab:terms} lists the terms that will be defined on the way, and \cref{fig:exchange} shows the basic exchange.

\begin{table}[ht]
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.74\textwidth}@{}}
\toprule
Term & Meaning \\
\midrule
level of a removed cell & the first layer in which the cell or one of its letters was removed \\
candidate of level $i$ & a cell of level $i$ that was in the domain before layer $i$ (no condition if $i=0$) \\
mark & a letter of $X$, or an \emph{artificial} mark, which lies in many removed cells \\
token of $f$ & a cell through a letter of $f$ and a letter of $X_0$ \\
free cell of $f$ & a cell of $\Fix_f$ without marks \\
place at a mark $v$ & one of the two cells through $v$ and a letter of $f$; \emph{real} if it is not in $\Xi$, \emph{empty} otherwise \\
partner of a place & the other place at the same mark \\
exceptional, normal & few, respectively many, cells of the same mark and level have a signature in the same box \\
demand of $f$ & a free cell or an exceptional place; it has to be replaced \\
collection, value & the cells that may replace a demand, and the change of the signatures that they cause \\
support & the place that a cell of a collection replaces when it is used \\
pivot, scarce & a pivot of a cell lies in many cells of the same box; a scarce cell has no pivot, and its box does not contain many disjoint cells \\
\bottomrule
\end{tabular}
\smallskip
\caption{Terms used in \cref{sec:patch}. The numbers in the definitions are given in the text.}\label{tab:terms}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,every node/.style={font=\small},
   mk/.style={circle,fill=black,inner sep=1.6pt},lt/.style={circle,draw,inner sep=1.4pt}]
 \begin{scope}
  \node at (2.6,2.1) {Places of $f$};
  \node[mk,label=above:$v$] (v) at (1,1.4) {};
  \node[lt,label=below:$x$] (x) at (0.2,0) {};
  \node[lt,label=below:$y$] (y) at (1.8,0) {};
  \draw[dashed,thick] (v)--node[left]{$e$}(x);
  \draw[thick] (v)--node[right]{$g$}(y);
  \node[mk,label=above:$v'$] (w) at (4.2,1.4) {};
  \node[lt,label=below:$x$] (x2) at (3.4,0) {};
  \node[lt,label=below:$y$] (y2) at (5,0) {};
  \draw[thick] (w)--node[left]{$h'$}(x2);
  \draw[thick] (w)--node[right]{$g'$}(y2);
 \end{scope}
 \draw[->,thick] (6,0.7)--(7.2,0.7);
 \begin{scope}[xshift=8cm]
  \node at (2.6,2.1) {Cells of the patch};
  \node[mk,label=above:$v$] (v) at (1,1.4) {};
  \node[lt] (x) at (0.2,0) {};
  \node[lt] (y) at (1.8,0) {};
  \draw[thick] (v)--node[left]{$g_1$}(x);
  \draw[thick] (v)--node[right]{$g_2$}(y);
  \node[mk,label=above:$v'$] (w) at (4.2,1.4) {};
  \node[lt] (x2) at (3.4,0) {};
  \node[lt] (y2) at (5,0) {};
  \draw[thick] (w)--node[left]{$h_1$}(x2);
  \draw[dashed,thick] (w)--node[right]{$e'$}(y2);
 \end{scope}
\end{tikzpicture}
\caption{Left: two marks $v,v'$ of the same type and their places. Each line is a cell, whose third letter is not drawn. The place $e$ is exceptional, the others are normal.
Right: the demand $e$ is removed and its partner $g$ is used twice, by cells $g_1,g_2$ with signatures close to $\sg(g)$. At $v'$ the place $g'$ is replaced by a cell $e'$ with
$\sg(e')-\sg(g')$ close to $\sg(e)-\sg(g)$, and $h_1$ has a signature close to $\sg(h')$. Both marks still have degree $2$, and the sum of all signatures has hardly changed. Here $e'$ is a cell of the collection of $e$, and $g'$ is its support.}\label{fig:exchange}
\end{figure}

In this section we call a set of centres \emph{negligible} if it has at most $n^{2-4\upsilon/5}$
elements. The sets that we exclude below are negligible with room to spare, and there are only boundedly many of them.

\subsection{Marks, places and demands}
For a cell $e\in R\cup E(X)$ let the \emph{level} $\lev(e)$ be the least $i$ such that $e\in R_i$ or $e$ contains a letter of $X_i$. A \emph{candidate} of level $i$ is a cell with $\lev(e)=i$ which, if $i\ge1$, belongs to $\Xi_{i-1}$. Candidates are outside $\Xi$.

\begin{lemma}\label[lemma]{lem:candidates}
Every cell of $\Fix_f$, $f\in F$, is a candidate of its level.
\end{lemma}

\begin{proof}
Let $e\in\Fix_f$ have level $i\ge1$. At the end of layer $i-1$ the cell $e$ was not in $R$ and contained no letter of $X$. At that time $f$ was a centre. So $e$ was in $D$ or in $S$.
\end{proof}

The letters of
\[
  \cJ=X\cup\{v\notin X:\deg_{R_i}(v)\ge n^{0.50+s_i+2\beta}\text{ for some }i\le I\}
\]
are called \emph{marks}. The marks outside $X$ are called \emph{artificial}. By \eqref{eq:budget}
\begin{equation}\label{eq:marks}
  \card\cJ\le n^{0.35}+\sum_i\frac{3\card{R_i}}{n^{0.50+s_i+2\beta}}\le n^{0.50-1.8\beta} .
\end{equation}

We often count centres in the following way. At most $3n$ centres contain a letter of a given cell. If $e,e'$ are given cells, at most $9$ centres $f$ contain letters $x\in e$ and $x'\in e'$ with $x\ne x'$, because $x$ and $x'$ have different types and determine $f$. For two distinct cells of $\Fix_f$ with a common letter $u\notin f$, the letters in which they meet $f$ are different by the pair property.

\smallskip\noindent\textbf{(E1)} Exclude the centres that contain a mark, and those that share a letter with a cell containing two marks. There are at most $n\card\cJ+3n\card\cJ^2\le n^{2-3\beta}$ of them.

\smallskip
For the other centres every cell of $\Fix_f$ contains at most one mark. We divide $\Fix_f$ into three parts.
\begin{itemize}
\item The \emph{tokens} are the cells with a letter in $X_0$. They are treated in \cref{sec:initial}.
\item The \emph{free} cells are those without marks.
\item The others contain exactly one mark $v\in\cJ\setminus X_0$. For such a mark $v$ consider the two letters $x\in f$ whose type is not that of $v$, and the cells through $v$ and $x$. They are two different cells. We speak of the two \emph{places} at $v$. A place is \emph{real} if the cell is not in $\Xi$, and \emph{empty} otherwise. If $v\in X$ both places are real.
\end{itemize}
Real places and free cells belong to $R$ or contain a letter of $X\setminus X_0$. By a \emph{place} we also mean the cell, if it is real.

\smallskip\noindent\textbf{(E2)} Exclude the centres with more than $n^{s_i+2\beta}$ cells of $\Fix_f$ of some level $i$ that contain no letter of $X_0$. The number of such candidates is at most $\card{R_i}$ for $i=0$ and $\card{R_i}+n\card{X_i}$ for $i\ge1$. So the sum over $f$ of the number of these cells is at most $6n^{2+s_i+1.02\beta}$, and at most $n^{2-0.9\beta}$ centres are excluded.

\subsection{Exceptional places}
For a mark $v\in\cJ\setminus X_0$ and a level $i$ let $\cR(v,i)$ be the set of the candidates of level $i$ whose only mark is $v$. Put
\[
     N_i=n^{s_i+20\beta} .
\]
A cell of $\cR(v,i)$ is \emph{exceptional} if the box of level $i$ of its signature contains the signatures of fewer than $N_i$ cells of $\cR(v,i)$. Otherwise it is \emph{normal}. If $i\ge1$, then
\cref{lem:boxes}(a) for artificial $v$, and (b) for $v\in X$, show that
$\cR(v,i)$ has at most $n^{1-3s_{i-1}+300\beta}N_i$ exceptional cells.

\smallskip\noindent\textbf{(E3)} Exclude the centres that have, at some mark $v\in\cJ\setminus X_0$, two real places $e,e'$ with $e$ exceptional of level $i$ and $\lev(e')\le i$. Let $i\ge1$. There are at most $n^{1+s_i+1.1\beta}$ possible cells $e'$, as in (E2). The cell $e'$ determines $v$. Then there are at most $n^{1-3s_{i-1}+300\beta}N_i$ possible $e$, and $9$ centres for each pair. Since $2s_i-3s_{i-1}\le-s_0+2\beta$, we exclude at most $n^{2-s_0+330\beta}$ centres. For $i=0$ both cells are in $R_0$ and have the common letter $v\notin X_0$. So by \eqref{eq:budget} there are at most
$9\cdot3\card{R_0}n^{1-\Delta}\le n^{2+2s_0-\Delta}$ centres.

\smallskip
So for each remaining centre the following holds. If a real place $e$ at $v$ is exceptional of level $i$, then its \emph{partner}, the other place at $v$, is empty or normal, and if it is real its level is larger than $i$. Indeed, if the partner were also exceptional we could exchange the roles.

The idea is now to remove the exceptional place $e$ and to double its partner. This changes the sum of the signatures by the difference of the two signatures. We compensate this by similar differences at other marks. There a place is replaced by a cell $e'$ of the same mark. We now describe the cells that can be used. These collections must be fixed independently of the centre, so that we can exclude centres with few exceptions.

\begin{definition}\label[definition]{def:collections}
Let $0\le i\le I$. The \emph{free collection} $\cA(i)$ is the set of candidates of level $i$ without marks. The \emph{value} of such a cell is $\val(e)=\sg(e)$.

Let moreover $y\in V$, and let $\tau$ be a type different from that of $y$. The collection $\cA(y,\tau,i)$ is the set of all $e$ such that $e$ is an exceptional cell of $\cR(v,i)$ for some mark $v\in\cJ\setminus X_0$ of type $\tau$, $y\notin e$, and the cell $g$ through $v$ and $y$ has one of the following properties. Either $g\in \Xi$, and we say that the \emph{support} of $e$ is empty. Or $g$ is a normal cell of $\cR(v,i')$ for some $i'>i$, and then $g$ is the support of $e$. The value is $\val(e)=\sg(e)$ if the support is empty and $\val(e)=\sg(e)-\sg(g)$ otherwise.
\end{definition}

For a remaining centre $f$, a \emph{demand} is a free cell of $\Fix_f$ or an exceptional real place. By \cref{lem:candidates} a free cell of level $i$ belongs to $\cA(i)$. An exceptional place $e$ at $v$ of level $i$ belongs to $\cA(y,\tau,i)$, where $\tau$ is the type of $v$ and $y\in f$ is the letter that defines its partner. The support is then the partner. This is \emph{the collection of the demand}.

If $i\ge1$, the values of each collection lie in at most $2n^{1-3s_{i-1}+300\beta}$ boxes of level $i$. For $\cA(i)$ and for empty supports, this is \cref{lem:boxes}(a). In the second case note that the support can be empty only if $v$ is artificial, since otherwise $g\in E(X)$. If the support $g$ is not empty, then $g\in \Xi_{i'-1}\subseteq \Xi_{i-1}$, and we use \cref{lem:boxes}(c).

\subsection{Abundant boxes, pivots and scarce cells}\label{sec:scarce}
Fix a collection $\cA$ of level $i$ and a box of level $i$. We speak of the cells \emph{in} the box if their values are in it. The box is \emph{abundant} if it contains $N_i$ pairwise disjoint cells of $\cA$. Suppose it is not. Take a maximal family of pairwise disjoint cells in the box. Its at most $3N_i$ letters meet every cell in the box. We call this set of letters the \emph{cover}. A letter $u\in e$ is a \emph{pivot} of the cell $e$ if at least $10N_i$ cells in the box contain $u$. If a cell in the box has a pivot we choose one. Otherwise we call the cell \emph{scarce}.
\begin{itemize}
\item Pivots are in the cover. Otherwise each of the $10N_i$ cells at $u$ contains a letter of the cover different from $u$, and by the pair property there are at most $3N_i$ such cells. So a box has at most $3N_i$ pivots.
\item A box contains at most $3N_i\cdot10N_i=30N_i^2$ scarce cells.
\item \emph{The pivot of a cell $e\in\cA(y,\tau,i)$ is not a mark.} The only mark of $e$ is the letter $v$ of type $\tau$. If $v$ were the pivot, there would be $10N_i$ exceptional cells $e'$ of $\cR(v,i)$ with values in the box. They all have the same support, determined by $v$ and $y$. So their signatures lie in a translate of the box, hence in at most $4$ boxes. Each of these contains fewer than $N_i$ cells of $\cR(v,i)$, a contradiction.
\item \emph{For a remaining centre $f$, the pivot of a demand is not in $f$.} A demand $e$ has exactly one letter $x$ in $f$. If $x$ were the pivot, the $10N_i$ cells at $x$ in the box would all be in $\Fix_f$, without a letter of $X_0$, and of level $i$. This contradicts (E2).
\end{itemize}

\smallskip\noindent\textbf{(E4)} Exclude the centres with a scarce demand of level $i\ge1$. For $i\ge1$ a collection has at most
\[
   2n^{1-3s_{i-1}+300\beta}\cdot30N_i^2\le n^{1-s_0/2}
\]
scarce cells. For the free collection at most $3n\cdot n^{1-s_0/2}$ centres are excluded. For the collections $\cA(y,\tau,i)$ a centre is determined by $y$ and the letter $x\in e$, where $e$ is the scarce cell. So we exclude at most $3n\cdot2\cdot3n^{1-s_0/2}$ centres.

\smallskip
In layer $0$ we do not have \cref{lem:boxes}, and scarce cells cannot be excluded. We replace such a cell by several others. Put
\[
     K=n^{2s_0} .
\]
In a collection of level $0$ the cells are in $R_0$ and contain no letter of $X_0$. Therefore each letter lies in at most $n^{1-\Delta}$ of them. Call two elements of $\cG$ \emph{neighbours} if they have the same finite part and if for each $j$ their distance on the $j$-th circle is at most $1/N_{0j}$. Neighbours are $r_0$-close. The neighbours of a given element lie in at most $9$ boxes of level $0$. So at most $270N_0^2\le K^2$ scarce cells of the collection have a value that is a neighbour of a given element.

\begin{lemma}\label[lemma]{lem:sums}
Let $\cA$ be a collection of level $0$. Call a scarce cell $e$ of $\cA$ \emph{defective} if there is a set $U$ of at most $K^{27}$ letters such that $\val(e)$ is not a neighbour of any sum $\sum_{e'\in Y}\val(e')$, where $Y$ is a set of at most $K^{18}$ pairwise disjoint scarce cells of $\cA$ that contain no letter of $U$. Then $\cA$ has fewer than $\lceil n/K^2\rceil$ defective cells.
\end{lemma}

\begin{proof}
Suppose there is a set $\cD$ of $N=\lceil n/K^2\rceil$ defective cells. For each $e\in\cD$ fix a set $U_e$ as in the definition. Let $q=\lceil K^7\rceil$ and $r=3(q-1)$. Choose $e_1,\dots,e_r$ independently and uniformly from $\cD$, and put $\Sigma_t=\sum_{j\le3t}\val(e_j)$ for $0\le t<q$. Consider the $qN$ points $\Sigma_t+\val(e)$, $0\le t<q$, $e\in\cD$. The number $M_0$ of boxes of level $0$ is at most $nK$ by \eqref{eq:allboxes}. By Cauchy--Schwarz at least $(qN)^2/M_0$ ordered pairs of points lie in the same box. Two points in the same box are neighbours. So at most $qNK^2$ of these pairs have the same $t$.

Let $t<t'$ and choose $e,e'\in\cD$ uniformly and independently of the other choices. Suppose that $\Sigma_t+\val(e)$ and $\Sigma_{t'}+\val(e')$ are in the same box. Then $\val(e)$ is a neighbour of the sum of the values of $e'$ and of the $e_j$ with $3t<j\le3t'$. These are at most $r+1\le K^{18}$ cells. As $e$ is defective, one of them contains a letter of $U_e$, or two of them have a common letter. For a given cell and given $e$, the first event has probability at most $K^{27}n^{1-\Delta}/N$. For two given cells the second has probability at most $3n^{1-\Delta}/N$. Such an event involves at most two of the cells. There are at least three indices $j$ with $3t<j\le3t'$, so one $e_j$ with such an index is not involved. Given all the other choices, $\val(e_j)$ must be a neighbour of a determined element, which has probability at most $K^2/N$. So the probability that the two points are in the same box is at most
\[
   \frac{K^2n^{1-\Delta}}{N^2}\Big((r+1)K^{27}+3(r+1)^2\Big) .
\]
We multiply by the number $q^2N^2$ of ordered pairs with $t\ne t'$, take expectations, and divide by $(qN)^2/M_0$. This gives
\[
  1\le\frac{M_0K^2}{qN}+\frac{M_0K^2n^{1-\Delta}}{N^2}\cdot CK^{34}\le\frac1{K^2}+CK^{41}n^{-\Delta} .
\]
Since $K^{41}=n^{82s_0}$ and $s_0=\Delta/10^6$, this is a contradiction for large $n$.
\end{proof}

\noindent\textbf{(E5)} Exclude the centres that have a defective demand of level $0$. As in (E4) their number is at most $Cn\cdot n/K^2$.

\subsection{Further exclusions}
\noindent\textbf{(E6)} Exclude the centres for which two different cells $e,e'$ of $\Fix_f$, where $e$ contains a mark, have a common letter $u\notin\cJ\cup f$. There are at most $3(\card R+n\card X)$ choices for $(e',u)$, then at most $\card\cJ$ for $e$, and $9$ centres. So at most $n^{1.9}$ centres are excluded.

\smallskip\noindent\textbf{(E7)} Exclude the centres with more than $n^{s-\beta/2}$ artificial marks that have two real places. Such places contain only one mark and are in $R$. By \eqref{eq:budget} there are at most $3\card Rn^{1-\beta}$ pairs of cells of $R$ with a common letter outside $X$. So the sum over $f$ of the number of these marks is at most $n^{2+s-0.9\beta}$, and at most $n^{2-0.4\beta}$ centres are excluded.

\smallskip\noindent\textbf{(E8)} A letter is a \emph{double pivot} of $f$ if it is the pivot of two demands. \emph{Exclude the centres with more than $n^{s_0/2}$ double pivots.} A letter $u\notin f$ lies in at most two cells of $\Fix_f$. By (E6) a double pivot $u$ is the pivot of two free demands. Let $d_i(u)$ be the number of cells in $\cA(i)$ with pivot $u$. Since $u$ is not a mark and these cells are in $R_i$, $d_i(u)<n^{0.50+s_i+2\beta}$. For $i\ge1$ there are at most $n^{1-3s_{i-1}+300\beta}\cdot3N_i$ pivots. So
\[
  \sum_ud_i(u)^2\le3n^{1-3s_{i-1}+320\beta+s_i}\,n^{1+2s_i+4\beta}\le n^{2+330\beta} .
\]
For $i=0$ the sum is at most $3\card{R_0}n^{1-\Delta}\le n^{2-\Delta/2}$. By Cauchy--Schwarz over the bounded number of levels, $\sum_u(\sum_id_i(u))^2\le Cn^{2+330\beta}$. Hence at most $Cn^{2+330\beta-s_0/2}$ centres are excluded.

\smallskip\noindent\textbf{(E9)} Exclude the centres for which the sum of $c_v$, over all letters $v\notin X$ that lie in some cell of $\Fix_f$, exceeds $n^{-\beta/2}$. A letter $v\notin X$ lies in at most $\deg_R(v)+\card X$ cells of $R\cup E(X)$. So the sum of these quantities over $f$ is at most
\[
  3n\sum_vc_v(n^{1-\beta}+n^{0.35})\le n^{2-\beta+2\upsilon},
\]
and at most $n^{2-\beta/3}$ centres are excluded.

\subsection{Tokens}\label{sec:initial}
The tokens of $f$ are the cells through a letter $v\in X_0$ and a letter $x\in f$ of another type. They need a separate treatment, since $X_0$ was not bounded well enough to avoid two exceptions at one letter. On the other hand
\[
     \card{X_0}\le n^{2\Delta}
\]
is very small, and the other letters of these cells can mostly be assumed to be principal.

\begin{proposition}\label[proposition]{prop:tokens}
For all but a negligible set of centres $f$ there is a set $\cK_f$ of at most $3$ tokens, no two of which have a common letter outside $X_0$, with the following property. Let $U$ be a set of at most $n^{0.35}$ letters that contains no letter of $X_0$ and no letter of a cell of $\cK_f$. Then there is a set $T_0\supseteq\cK_f$ of cells outside $\Xi$ such that
\begin{enumerate}
\item[(i)] $\deg_{T_0}(v)=2$ for $v\in X_0$ and $\deg_{T_0}(v)\le1$ for $v\notin X_0$, and $\card{T_0}\le n^{0.44+3\Delta}$,
\item[(ii)] no letter of $U$ lies in a cell of $T_0\setminus\cK_f$,
\item[(iii)] every letter $v\notin X_0$ of a cell of $T_0$ is not a mark, and $c_v\le n^{-0.46}$,
\item[(iv)] $\sum_{T_0}\sg(e)-\sum_e\sg(e)\in\cB(n^{-1-2\Delta})$, where the last sum is over the tokens of $f$.
\end{enumerate}
\end{proposition}

We first define the cells that may replace tokens. Call a letter \emph{good} if it is principal, is not a mark, and satisfies $c_v\le n^{-0.46}$. By \eqref{eq:marks} and \cref{lem:loads} at most $n^{0.51}$ principal letters are not good. A \emph{role cell} at $v\in X_0$ is a cell through $v$ whose two other letters are good. So $v$ is its only letter in $X$, and it is not in $\Xi$.

Exclude the centres that contain a letter which is not good, and the centres with a token that is not a role cell. There are at most $n\cdot n^{0.51}$ of the first kind and at most $3n\card{X_0}\cdot2(\card Z+n^{0.51})\le n^{2+3\Delta-\sigma}$ of the second. Exclude also the centres for which tokens through two different letters of $f$ have a common letter outside $X_0$. There are at most $9\cdot2n\card{X_0}^2$ of them. All these sets are negligible, since $\Delta\le\sigma/10^5$. For the other centres, two tokens have a common letter outside $X_0$ only if they contain the same letter of $f$, and then this is the only one.

For a cell $e$ with principal letters in $e\setminus X_0$ define its \emph{charge} $\ch(e)\in\wh\Gamma_H$ by $\ch(e)(\chi)=\sum_{v\in e\setminus X_0}\chi_v$. The next lemma says that charges control signatures. In case (M) let $\wh\psi=\psi-\pot_D(th)$ for the final domain $D$. This phase has the lift $t\wh h$ on $D$.

\begin{lemma}\label[lemma]{lem:charges}
Let $\cP$ and $\cP'$ be finite sets of cells whose letters outside $X_0$ are principal and not in $X$. Suppose that each $v\in X_0$ has the same degree in both, and that $\sum_\cP\ch(e)=\sum_{\cP'}\ch(e)$. Then the finite parts of $\sum_\cP\sg(e)$ and $\sum_{\cP'}\sg(e)$ agree. In cases \textup{(F)} and \textup{(R)} the two sums agree. In case \textup{(M)} the difference of their $j$-th angles is
\[
    k_j\Big(\sum_{e\in\cP}\wh\psi(e\setminus X_0)-\sum_{e\in\cP'}\wh\psi(e\setminus X_0)\Big)
\]
with integers $k_j$ depending only on $j$, where $\abs{k_j}t\le Ct_j$.
\end{lemma}

\begin{proof}
Let $\chi$ be a phase on $V\setminus(Z\cup X)$ that is exact on $D$. By \eqref{eq:extend} there are $\chi'\in\Gamma_H$ and a gauge $\gau$ with $\chi=\chi'+\gau$ there. For each cell $e$ of $\cP\cup\cP'$, the sum of $\gau$ over $e\setminus X_0$ is $-\gau_v$ if $e\cap X_0=\{v\}$, and it is $0$ if $e\cap X_0=\emptyset$. If $e$ contains several letters of $X_0$ it is minus the sum over these. So these terms give the same sum for $\cP$ and $\cP'$, because the degrees at $X_0$ agree. The same is true of the $\chi'$-terms by the assumption on the charges. Hence $\sum_{\cP}\chi(e\setminus X_0)=\sum_{\cP'}\chi(e\setminus X_0)$.

Apply this to $\chi\in\Gamma_\Xi$, which is exact on $D\subseteq \Xi$. This is the claim on the finite parts. In cases (F) and (R) $w_j|_D=0$ by \cref{lem:plane}, so $\theta_j$ is exact on $D$. In case (M) let $z'$ be an optimal representative of $w_j$. Then $w_j|_D=\pi_Dz'$ has norm at most $Ct_j$. By (M2) $w_j|_D=k_jt\wh h$ with $k_j\in\Z$ and $\abs{k_j}t\le Ct_j$. So $\theta_j-k_j\wh\psi$ is exact on $D$.
\end{proof}

\begin{proof}[Proof of \cref{prop:tokens} in cases \textup{(M)} and \textup{(F$''$)}]
Here $\cK_f=\emptyset$, and we replace each token separately.

In case (M) divide $\T$ into $\lceil n^{1+4\Delta}/t\rceil$ equal arcs. Put two role cells at $v$ in the same class if they have the same charge and if the sums of $\wh\psi$ over their two good letters lie in the same arc. By (M3) and $t\le n^{1+\omega/100}$ the number of classes at $v$ is at most
\[
   Ct\,n^{-0.55-\xi}\Big(1+\frac{n^{1+4\Delta}}t\Big)\le C\big(n^{0.45+\omega/100-\xi}+n^{0.45+4\Delta-\xi}\big)\le n^{0.46} .
\]
So at most $n^{0.86}$ role cells at $v$ lie in classes with at most $n^{0.40}$ elements. Exclude the at most $3n\card{X_0}n^{0.86}$ centres that have such a token.

In case (F$''$) let the classes at $v$ be given by the charge. By the definition of this case, and since the third set is in force, at most $n^{1-\alpha_0}$ options at $v$ are rare. Consider a charge that occurs for more than $n^{0.40}$ options but for at most $\frac12n^{0.40}$ role cells at $v$. More than half of its options contain a principal letter that is not good. There are at most $2n^{0.51}$ options at $v$ with such letters, so all these charges together occur for at most $2n^{0.51}$ role cells. Exclude the centres with a token that is a rare option or has such a charge. Their number is at most $3n\card{X_0}\cdot2n^{1-\alpha_0}\le n^{2+3\Delta-\alpha_0}$, which is negligible because $\Delta=\alpha_0/1000$.

For the remaining centres, the class of every token has more than $\frac12n^{0.40}$ elements. Replace the tokens one after the other by role cells at the same letter of $X_0$ and in the same class. Avoid all letters of $U$ and all letters outside $X_0$ that have been used. These are at most $n^{0.35}+4\card{X_0}$ letters, and each excludes at most one role cell at $v$. Let $T_0$ be the set of the new cells. Then (i)--(iii) hold, with $\card{T_0}=2\card{X_0}$. By \cref{lem:charges} the sums of the signatures agree in case (F$''$). In case (M) the sums of $\wh\psi$ for a token and its replacement differ by at most $tn^{-1-4\Delta}$. So the $j$-th angles of the sums differ by at most $\abs{k_j}\cdot2\card{X_0}\,tn^{-1-4\Delta}\le Ct_jn^{-1-2.9\Delta}$, because $\card{X_0}\le n^{1.1\Delta}$ by \eqref{eq:budget}. This is (iv).
\end{proof}

\begin{proof}[Proof of \cref{prop:tokens} in case \textup{(R)}]
Again $\cK_f=\emptyset$. A token will be replaced by a role cell and a segment of a chain of cold cells. Recall the phase $\theta^\circ$ of \cref{thm:core}. On at least $\frac14n^{1.86}$ cells $e$ with three cold principal letters, $\theta^\circ(e)$ has a representative of the same fixed sign and of modulus in $(0,n^{-0.56}]$. Choose greedily $\lfloor n^{0.36}\rfloor$ \emph{chains}, each a sequence $e_1,\dots,e_k$ of $k=\lfloor n^{0.44}\rfloor$ such cells, where all cells of all chains are pairwise disjoint and all their letters are good. This is possible, since at each time at most $(n^{0.51}+3n^{0.80})n$ cells are forbidden. For a chain let $z_j=\ch(e_1)+\dots+\ch(e_j)\in\wh\Gamma_H$, $0\le j\le k$. These elements are pairwise different. Indeed $\theta^\circ$ is exact on $H$, and if we evaluate $z_j$ at the element of $\Gamma_H$ given by $\theta^\circ$ we get $\theta^\circ(e_1)+\dots+\theta^\circ(e_j)$, because gauges vanish on cells. This is strictly monotone in $j$, before reduction modulo $1$, and its variation is at most $kn^{-0.56}<1$.

From the role cells we remove those with a letter in one of the chains. Exclude the centres with a letter in a chain, and those with a token that is no longer a role cell. These are at most $Cn\card{X_0}n^{0.80}$ centres.

Fix $v\in X_0$ and a chain. Call a role cell $e$ at $v$ \emph{poor} for the chain if at most $n^{0.38}$ role cells $e'$ at $v$ satisfy $\ch(e)-\ch(e')=z_j-z_i$ for some $0\le i\le j\le k$. Let $a\in\wh\Gamma_H$. Among the role cells at $v$ with charges in $\{a+z_0,\dots,a+z_k\}$ consider the poor ones, and let $e$ be one with charge $a+z_j$ where $j$ is maximal. All the others have charges $a+z_i$ with $i\le j$. So there are at most $n^{0.38}$ of them. Sum over $a$. Each role cell is counted $k+1$ times. By (c) in \cref{sec:dense} there are at most $\card{\Gamma_H}n^{0.38}/(k+1)\le Cn^{0.94}$ poor cells. Hence at most $2Cn^{0.94}$ role cells at $v$ are poor for more than half of the chains. Exclude the at most $n\card{X_0}\cdot Cn^{0.94}$ centres with such a token.

Replace the tokens one after the other. For a token $e$ at $v$ choose a chain that has not been used, has no letter in $U$, and for which $e$ is not poor. This is possible, since $\frac12n^{0.36}-1>n^{0.35}+2\card{X_0}$. Then choose a role cell $e'$ at $v$ with $\ch(e)-\ch(e')=z_j-z_i$ that contains no letter of $U$ and no letter outside $X_0$ used before. Each such letter excludes at most one of the more than $n^{0.38}$ possible cells. Put $e'$ and the segment $e_{i+1},\dots,e_j$ of the chain into $T_0$. The charges have the same sum, so \cref{lem:charges} gives (iv) with difference $0$. The chains have no letter in common with each other or with role cells. The cells of the chains are not in $\Xi$. Indeed every cell of $H$ contains a hot letter, every cell of $S$ contains a letter of a centre, which is hot, and the chains contain only cold letters. Finally $\card{T_0}\le2\card{X_0}(1+n^{0.44})$.
\end{proof}

\begin{proof}[Proof of \cref{prop:tokens} in case \textup{(F$'$)}]
This case has many rare options at $v_*\in X_0$, and all centres were chosen to have two rare tokens. We will replace groups of tokens together. Put $\Theta=n^{0.40}$, rounded down. Call a role cell at $v$ \emph{rare} if at most $\Theta$ role cells at $v$ have its charge. Role cells are options, so a role cell that is a rare option is rare in this sense.

Let $\mathsf M$ be a finite multiset of letters in $X_0$ and $z\in\wh\Gamma_H$. We call $(\mathsf M,z)$ \emph{flexible} if for every set $U$ of letters with $U\cap X_0=\emptyset$ and $\card U+4\card{\mathsf M}\le\Theta$ one can choose a role cell at each $v\in\mathsf M$, with multiplicity, such that these cells contain no letter of $U$, no two of them have a common letter outside $X_0$, and the sum of their charges is $z$.
\begin{enumerate}
\item[(a)] If $(\mathsf M,z)$ and $(\mathsf M',z')$ are flexible, so is $(\mathsf M+\mathsf M',z+z')$. Choose the cells for $\mathsf M$ first, and add their letters outside $X_0$ to $U$.
\item[(b)] If $e$ is a role cell at $v$ that is not rare, then $(\{v\},\ch(e))$ is flexible, because each letter of $U$ excludes at most one of the more than $\Theta$ cells.
\item[(c)] If $(\mathsf M,z-\ch(e))$ is flexible for more than $\Theta$ role cells $e$ at $v$, then $(\mathsf M+v,z)$ is flexible. Choose such an $e$ without a letter in $U$, and then the cells for $\mathsf M$.
\item[(d)] Let $v,v'\in X_0$, possibly equal. Suppose there are more than $2\Theta^2$ pairs $(e,e')$ of rare role cells at $v$ and $v'$ without a common letter outside $X_0$ and with $\ch(e)+\ch(e')=z$. Then $(\{v,v'\},z)$ is flexible. Indeed for a letter $u\in U$ at most one $e$ contains $u$, and then the charge of $e'$ is determined, so there are at most $\Theta$ possible $e'$. Thus $u$ excludes at most $2\Theta$ pairs, and $\card U\le\Theta-8$.
\end{enumerate}

Consider centres $f$ that have not been excluded so far, with two letters $x\ne y$, letters $v_0,v'\in X_0$, and a sequence $v_1,\dots,v_q$ of distinct elements of $X_0\setminus\{v_0\}$. Suppose that $v_0,\dots,v_q$ have types different from that of $x$, and $v'$ has a type different from that of $y$. Let $e_a$ be the token through $v_a$ and $x$, and $e'$ the token through $v'$ and $y$. Suppose that $e_0$ and $e'$ are rare. They have no common letter outside $X_0$. Put $z_a=\ch(e')+\ch(e_0)+\dots+\ch(e_a)$ and $\mathsf M_a=\{v',v_0,\dots,v_a\}$. \emph{For given types of $x,y$ and given $v_0,v',v_1,\dots,v_q$, there are at most $(q+2)\card{\Gamma_H}\Theta^2$ centres of this kind such that some $(\mathsf M_a,z_a)$ is not flexible.} Let $a$ be the first such index. If $a=0$, then by (d) there are at most $2\Theta^2$ possible pairs $(e_0,e')$ for each value of $z_0$, and such a pair determines $x$, $y$ and $f$. If $a\ge1$, fix $z_a$. Since $(\mathsf M_{a-1},z_a-\ch(e_a))$ is flexible and $(\mathsf M_a,z_a)$ is not, (c) leaves at most $\Theta$ possibilities for $e_a$. The cell $e_a$ determines $x$ and therefore $e_0,\dots,e_q$. Then $\ch(e')$ is determined, and at most $\Theta$ cells $e'$ are possible, since $e'$ is rare. Again $f$ is determined.

Fix an order of $X_0$. Exclude the centres for which this happens for some choice of the types, of $v_0,v'$ and of a sequence $v_1,\dots,v_q$ that consists, in the fixed order, of all elements of $X_0\setminus\{v_0\}$ of type different from that of $x$, possibly with one omitted. By (c) in \cref{sec:dense} we exclude at most
\[
   6\card{X_0}^2(\card{X_0}+1)(\card{X_0}+2)\cdot Cn\,\Theta^2\le n^{1.8+9\Delta}
\]
centres. This is negligible.

Let $f$ be a remaining centre. Call a letter $x\in f$ \emph{active} if some token through $x$ is rare. By the choice of $F_0$ in \cref{sec:initialcentres}, the two tokens at $v_*$ are rare, and they contain different letters of $f$. So at least two letters of $f$ are active. Let $\pi$ be a cyclic permutation without fixed points of the two or three active letters. For each active $x$ choose a rare token $g_x$ through $x$. Assign $g_{\pi(x)}$ to $x$ instead of $g_x$. We treat the tokens through $x$ other than $g_x$, together with $g_{\pi(x)}$.
\begin{itemize}
\item If some token $e_0$ through $x$, other than $g_x$, is rare, apply the preceding result to $x$, $y=\pi(x)$, $e_0$ and $e'=g_{\pi(x)}$, where the sequence consists of the letters of the remaining tokens through $x$. So all these tokens together form a flexible pair, consisting of their letters in $X_0$ and the sum of their charges.
\item Otherwise put $g_{\pi(x)}$ into $\cK_f$. The other tokens through $x$ are not rare. By (b) and (a) they form a flexible pair.
\end{itemize}
The tokens through a letter of $f$ that is not active are not rare. By (a) all tokens of $f$ outside $\cK_f$ form a flexible pair $(\mathsf M,z)$. The at most three elements of $\cK_f$ contain different letters of $f$, so they have no common letter outside $X_0$.

Given $U$, add to it the letters outside $X_0$ of the cells in $\cK_f$. Since $n^{0.35}+6+8\card{X_0}\le\Theta$, the flexibility of $(\mathsf M,z)$ gives role cells that contain no letter of $U$. Let $T_0$ consist of these cells and $\cK_f$. Then (i)--(iii) hold with $\card{T_0}=2\card{X_0}$. By \cref{lem:charges} the sums of the signatures in (iv) agree.
\end{proof}

\subsection{Realization}
We now prove \cref{prop:patch}. Fix a centre $f$ that has not been excluded, neither in (E1)--(E9) nor in \cref{prop:tokens}.

\emph{Tasks.} There is one task for each demand, and there are two tasks for each normal real place at a mark $v\in\cJ\setminus X_0$, which we call the two \emph{copies} of the place. To each task we assign a number $\varsigma$ and at most one \emph{own} letter.
\begin{itemize}
\item For a demand $e$ of level $i$ that is not scarce, $\varsigma=s_i$. If the box of $\val(e)$ in its collection is abundant, there is no own letter. Otherwise $e$ has a pivot, and this is the own letter.
\item For a scarce demand, which must have level $0$, $\varsigma=50s_0$, and there is no own letter.
\item For a copy of a normal place of level $i$ at $v$, $\varsigma=s_i$ and $v$ is the own letter.
\end{itemize}
By (E2) there are at most $3n^{s_i+2\beta}$ tasks of level $i$.

We treat the tasks in the order of increasing $\varsigma$. For each task we choose a set of cells, as follows. Cells chosen for a demand belong to its collection.
\begin{itemize}
\item For a demand that is not scarce we choose one cell in the same box of its collection.
\item For a scarce demand we choose at most $K^{18}$ pairwise disjoint cells of its collection such that the sum of their values is a neighbour of the value of the demand.
\item For a copy of a normal place $g$ of level $i$ at $v$, we choose a cell of $\cR(v,i)$ whose signature lies in the same box as $\sg(g)$.
\end{itemize}
In a task with number $\varsigma$ the following letters are \emph{forbidden}, except for the own letter of the task:
\begin{enumerate}
\item[(f1)] the letters of the cells in $\cK_f$, and the double pivots,
\item[(f2)] the pivots of all demands of levels $i$ with $s_i\le\varsigma+5\beta$,
\item[(f3)] the artificial marks that have a real place of a level $i$ with $s_i\le\varsigma+5\beta$,
\item[(f4)] the letters with $c_v>n^{-\varsigma-6\beta}$,
\item[(f5)] the letters of the cells chosen in earlier tasks, except the own letters of those tasks.
\end{enumerate}

\emph{The choices are possible.} By (E2), (E8) and \cref{lem:loads} the letters in (f1)--(f4) are at most
$9+n^{s_0/2}+Cn^{\varsigma+7\beta}+6n^{\upsilon+\varsigma+6\beta}\le n^{\varsigma+8\beta}$ in number. The tasks with numbers at most $\varsigma$ choose at most
\begin{equation}\label{eq:cells}
     n^{\varsigma+3\beta}
\end{equation}
cells. This is clear if $\varsigma<50s_0$, and otherwise the scarce demands contribute at most $n^{s_0+2\beta}K^{18}=n^{37s_0+2\beta}$ cells. So at most $n^{\varsigma+9\beta}$ letters are forbidden. An abundant box contains $N_i=n^{s_i+20\beta}$ pairwise disjoint cells, and each forbidden letter excludes at most one. For a demand with pivot $u$ there are $10N_i$ cells containing $u$ in the box. By the pair property each forbidden letter other than $u$ excludes at most one. The same argument applies to the at least $N_i$ cells for a normal place at $v$. For a scarce demand at most $n^{50s_0+9\beta}\le K^{27}$ letters are forbidden, and the demand is not defective.

\emph{Separation.} Let $e$ and $e'$ be cells chosen in different tasks. In the later task the letters of the earlier cell are forbidden, except for the two own letters. Hence
\begin{equation}\label{eq:separate}
  \text{each letter of }e\cap e'\text{ is the own letter of at least one of the two tasks.}
\end{equation}
In particular $e\cap e'$ has at most two elements, so $e\ne e'$.

\emph{Arrivals.} Let $e'$ be a cell chosen for a demand that is a place. It belongs to some $\cA(y,\tau,i)$ with $y\in f$, and it contains a mark $v'$ of type $\tau$. Its support is the place at $v'$ defined by $y$. This is an empty place of $f$, or a normal real place $g$ of $f$. We say that $e'$ \emph{arrives} at $v'$, at this place. Own letters of demands are not marks. So by \eqref{eq:separate} at most one cell arrives at each mark.

Let $g$ be a normal real place at $v$. Put $\arr(g)=1$ if a cell arrives at this place, and $0$ otherwise. Keep $m(g)$ of the cells chosen for the two copies of $g$, where
\[
   m(g)=\begin{cases}2-\arr(g)&\text{if the partner of }g\text{ is an exceptional real place},\\1-\arr(g)&\text{otherwise.}\end{cases}
\]
Let $T_1$ be the set of all cells chosen for demands and of the cells kept for normal places.

\emph{Signatures.} The chosen cells for a task of level $i$ give the prescribed value up to an element of $\cB(r_i)$. For a scarce demand this is the error of the whole sum. The signature of a cell in a collection is its value plus the signature of its support, if this is not empty. Modulo errors we obtain
\[
  \sum_{e\in T_1}\sg(e)=\sum_{\text{demands }e}\val(e)+\sum_g(\arr(g)+m(g))\,\sg(g) ,
\]
where $g$ ranges over the normal real places. Consider a mark $v\in\cJ\setminus X_0$. If one of its places is an exceptional real place $e$ and the other is a normal real place $g$, then $v$ contributes $\val(e)+2\sg(g)=\sg(e)+\sg(g)$. If the other place is empty, it contributes $\val(e)=\sg(e)$. If $v$ has no exceptional place, it contributes the sum of the signatures of its real places. Free demands contribute their signatures. So the sum is the sum of $\sg(e)$ over the cells of $\Fix_f$ that are not tokens. The total error is in $\cB(r)$ with
\begin{equation}\label{eq:sigerror}
   r=\sum_i3n^{s_i+2\beta}r_i\le n^{-1-90\beta} .
\end{equation}

\emph{The tokens.} Let $U$ be the set of all letters in cells of $T_1$. No cell of $T_1$ contains a letter of $X_0$. By \eqref{eq:cells} $\card U\le3(n^{s+3\beta}+n^{38s_0})\le n^{0.35}$. The letters of the cells in $\cK_f$ were forbidden. They cannot be own letters. Indeed, let $u\notin X_0$ be a letter of a token. It is not a mark by \cref{prop:tokens}(iii). If $u$ were the pivot of a demand, then $u\notin f$ by \cref{sec:scarce}, and $u$ would lie in two cells of $\Fix_f$ of which one contains a mark, contrary to (E6). So \cref{prop:tokens} applies to $U$. Let $T_0$ be the resulting set and put $T=T_0\cup T_1$. The cells of $T_0$ and $T_1$ have no common letters.

\emph{Verification.} All cells of $T$ are outside $\Xi$. The size of $T$ is at most $n^{s+3\beta}+n^{38s_0}+n^{0.44+3\Delta}\le n^{0.45}$. Property (iv) follows from \eqref{eq:sigerror} and \cref{prop:tokens}(iv).

Consider the degrees. For letters of cells in $T_0$ use \cref{prop:tokens}(i). Let $v$ be a letter of a cell of $T_1$ that is not a mark. By \eqref{eq:separate} it lies in at most one cell in whose task it is not the own letter. It is the own letter of at most two tasks, which are demands with pivot $v$. If there are two, $v$ is a double pivot, and it is always forbidden otherwise. So $\deg_T(v)\le2$. If $v$ is not a double pivot and $\deg_T(v)=2$, then $v$ is the pivot of a demand of some level $i$ and was chosen in another task, with a number $\varsigma$ such that $s_i>\varsigma+5\beta$ by (f2). Thus $\varsigma<s-5\beta$.

Let $v\in\cJ\setminus X_0$. The cells of $T_1$ containing $v$ are those arriving at $v$ and those kept for the normal places at $v$. If both places at $v$ are real, then either both are normal, or one is exceptional and the other is normal. In both cases the definition of $m$ gives exactly two cells. So $\deg_T(v)=2$ for $v\in X\setminus X_0$. If $v$ is artificial and has at most one real place, then it has at most one kept cell and at most one arriving cell. So $\deg_T(v)\le2$. If the degree is $2$ then a cell arrives at the empty place of $v$ and the other place is real, of some level $i$. By (f3) the number of the task of the arriving cell satisfies $s_i>\varsigma+5\beta$. Again $\varsigma<s-5\beta$.

By \eqref{eq:cells} the tasks with $\varsigma<s-5\beta$ choose at most $n^{s-2\beta}$ cells. Together with (E7) and (E8) the number of letters $v\notin X$ of degree $2$ is at most
$n^{s_0/2}+6n^{s-2\beta}+n^{s-\beta/2}\le n^{s-\beta/10}$. This proves (i) and (ii).

For (iii) consider first the own letters. They are pivots of demands or marks with a real place, so they lie in cells of $\Fix_f$. By (E9) their total load is at most $n^{-\beta/2}$. By (f4) a letter that is not the own letter in a task with number $\varsigma$ has load at most $n^{-\varsigma-6\beta}$. By \eqref{eq:cells} these letters contribute at most $Cn^{-3\beta}$, where for the scarce demands we use $37s_0+2\beta<50s_0$. The cells of $T_0$ contribute at most $3n^{0.44+3\Delta-0.46}$. This proves (iii) and \cref{prop:patch}.\qed

\section{A weight that agrees with all small phases}\label{sec:weights}

We recall what has been constructed. The domain $\Xi=D\cup S$ consists of the masked core $D$ and of the cells $S$ outside the core that contain a letter of a centre. In particular $S$ contains cells at the letters of $Z'$. On it there is a list of phases $\phi_1,\dots,\phi_\ell$ with small lifts $\delta_i$, which represents all small phases by \cref{prop:closing}(ii), even after the removal of a few more letters. The map $\cQ_\Xi$ chooses representatives modulo additive functions. The functions in $\cV_\Xi$ come from phases of total size at most $n^{1+\gamma}$, and $w_1,\dots,w_d$ is the basis of \cref{lem:basis}. The patch $T$ lies outside $\Xi$. We now construct a real weight $q$ on $\Xi$ which together with $T$ replaces the integer weight $\Phi_f$ of \eqref{eq:centre}.

\subsection{Statement}\label{sec:setupweights}
By \cref{prop:closing,prop:patch} we can fix a centre $f\in F$ that fits $\cV_\Xi$ and has a patch $T$. In case (M) we require in addition
\begin{equation}\label{eq:goodh}
    n^2\abs{\wh h_f-h_f}\le n^{-0.05} ,
\end{equation}
where $\wh h=\pi_D(h|_D)$ for the final $D$. By (M1) this fails for at most $n^{2+0.05-0.18}$ centres. Put
\[
   \mathsf r_v=2-\deg_T(v),\quad A=\{v\notin X:\mathsf r_v=0\},\quad A_1=\{v\notin X:\mathsf r_v\le1\},\quad \Xi'=\Xi\setminus E(A).
\]
Let $D'=D\cap \Xi'$ and $S'=S\cap \Xi'$. We have $\mathsf r_v=0$ for $v\in X$, and
\[
   \card A\le n^{s-\beta/10},\qquad\card{A_1}\le3n^{0.45},\qquad\sum_{v\in V_i}\mathsf r_v=2n-\card T\quad(i=1,2,3).
\]
For $1\le i\le\ell$ let $\zeta_i=\cQ_\Xi\delta_i$, and let $\phi'_i$ be the phase $\phi_i$ corrected by the corresponding potentials, so that $\zeta_i$ is a lift of $\phi'_i$ on $\Xi$. We have $\phi_i'=0$ on $X$. By
\eqref{eq:section} and \eqref{eq:list}
\begin{equation}\label{eq:corrected}
   \norm{\zeta_i}_\infty\le Cn^{-s_0/5},\qquad\tn{\phi'_i(v)-\phi_i(v)}\le Cn^{-s_0/5}\quad(v\notin X) .
\end{equation}

\begin{proposition}\label[proposition]{prop:weights}
There are an admissible density $\rho$ and a function $q\colon E\to[0,\infty)$ that vanishes outside $\Xi'$, such that
\begin{enumerate}
\item[(i)] $\sum_{e\ni v}q_e=\mathsf r_v$ for every $v\in V$,
\item[(ii)] $n^{-1-9\kappa}\le q_e\le n^{-1+22\kappa}$ for $e\in \Xi'$,
\item[(iii)] $\displaystyle\Big|q_e-\frac{2\rho_e}n\prod_{v\in e}\frac{\mathsf r_v}2\Big|\le n^{-1-\gamma/2}$ for $e\in D'$,
\item[(iv)] $\displaystyle\Big\lVert\sum_{e\in \Xi'}q_e\zeta_i(e)-\sum_v\mathsf r_v\phi'_i(v)\Big\rVert\le n^{-20}$ for $1\le i\le\ell$, where $\lVert\cdot\rVert$ is the distance to $0$ in $\T$.
\end{enumerate}
\end{proposition}

\subsection{Correct star sums}
We first construct weights $p^0$ on $\Xi$ that agree with $\Phi_f$ on $\cV_\Xi$. On $S$ let $p^0=w$ be the weight of \cref{def:fits}, with the number $\vartheta$. Let $\rho$ be the following admissible density. In case (M) take the density given by (M4) for
$c=\frac12\vartheta\norm{\wh h}_1$. This is allowed because $\abs\vartheta\norm{\wh h}_1\le2n^{-\kappa}\le n^{-3\omega}$ for the first set. In the other cases take the density of (F2). Put $p^0=2\rho/n$ on $D$.

\begin{lemma}\label[lemma]{lem:firstmoment}
For $z\in\cV_\Xi$ we have
$\displaystyle\Big|\sum_{e\in \Xi}(p^0_e-\Phi_f(e))z_e\Big|\le n^{-0.04}\,\frac{\norm z_{1,\Xi}}n$.
\end{lemma}

\begin{proof}
On $S$ we have $\Phi_f(e)=\card{e\cap f}$. By \eqref{eq:fits} the sum over $S$ is $-\vartheta\,\mathsf b(z)$. In cases (F) and (R) $z=0$ on $D$ and $\mathsf b(z)=0$. In case (M) $z=c\wh h$ on $D$ with $c\in\R$, and $\mathsf b(z)=c\norm{\wh h}_1/n$. The star sums of $\wh h$ on $D$ vanish, so
$\sum_D\Phi_fz=-nz_f=-nc\wh h_f$. By the choice of $\rho$ and (M1)
\[
  \sum_Dp^0z=\frac{2c}n\sum_D\rho\wh h=\frac{2c}n\Big(\sum_H\rho h+O(n^{-0.18})\Big)=\frac cn\big(-n^2h_f+\vartheta\norm{\wh h}_1+O(n^{-0.18})\big) .
\]
In the sum over $\Xi$ the terms with $\vartheta$ cancel. What remains is $\frac cn(n^2(\wh h_f-h_f)+O(n^{-0.18}))$. Use \eqref{eq:goodh} and $\abs c\le2\norm z_{1,D}$, which follows from $\norm{\wh h}_1\ge\frac12$.
\end{proof}

By \cref{def:fits} and \cref{lem:sizes}
\begin{equation}\label{eq:wsize}
     n^{-1-8\kappa}\le w_e\le n^{-1+21\kappa}\qquad(e\in S) .
\end{equation}

\begin{lemma}\label[lemma]{lem:degrees}
There is a function $p^1$ on $\Xi'$ with star sums $\mathsf r_v$ at all letters $v$ and with
\begin{equation}\label{eq:pone}
  n^{-1-8\kappa}\tfrac14\le p^1\le n^{-1+22\kappa}\ \text{on }\Xi',\qquad p^1_e=\frac{2\rho_e}n\prod_{v\in e}\frac{\mathsf r_v}2+O(n^{-1-\beta+\upsilon})\ \text{on }D' .
\end{equation}
Extend $p^1$ by $0$. For $z\in\cV_\Xi$
\begin{equation}\label{eq:test}
    \Big|\sum_{e\in \Xi}(p^1_e-\Phi_f(e))z_e\Big|\le n^{-1-\beta/40}\,\qn z\Xi .
\end{equation}
\end{lemma}

\begin{proof}
On $S_0\cap \Xi'$ put $p^1=w$. Let $v\in Z'\setminus A$. By \cref{lem:sizes} the weight of $S_0\cap \Xi'$ at $v$ is at most $n^{-\sigma+21\kappa}$. The weight of $S_v\cap \Xi'$ under $w$ is at least $2-\card An^{-1+21\kappa}\ge2-n^{-0.6}$. Multiply $w$ on $S_v\cap \Xi'$ by the factor for which the star sum at $v$ becomes $\mathsf r_v\in\{1,2\}$. This factor is $\frac12\mathsf r_v+O(n^{-\sigma+21\kappa}+n^{-0.6})$. The cells of $S_v$ contain no other letter of $Z'$. So the corrections for different $v$ do not interfere.

On $D'$ put $\bar p_e=\frac{2\rho_e}n\prod_{v\in e}\frac{\mathsf r_v}2$. Let $x$ be a principal letter not in $X\cup A$. The cells of $S'$ at $x$ have weight at most $2n^{1-\sigma}n^{-1+21\kappa}$. In $\sum_{e\ni x}\rho_e=n$ the cells that are in $R$, or contain a letter of $X$, or contain a letter of $A_1$ different from $x$, contribute at most $7(n^{1-\beta}+n^{0.35}+3n^{0.45})$. So the star sum at $x$ is $\mathsf r_x+O(n^{-\beta})$ so far. Let $y_x$ be the difference to $\mathsf r_x$. At the letters of $Z'\setminus A$, $A$ and $X$ there is no difference. Since $\sum_{v\in V_i}\mathsf r_v$ does not depend on $i$, the sums of $y$ over the types agree. The set $D'$ is a masked domain, with the letters of $X\cup A$ removed. By \cref{lem:inverse} with $w=1$ we can correct the star sums on $D'$ by a change of $O(n^{-1-\beta})$ at each cell. This gives $p^1$. The lower bound on $D'$ holds because $\rho\ge n^{-3\omega}$ in case (M), where $3\omega<\kappa$ and $3\omega<\beta/2$, and $\rho\ge t_0/8$ in the other cases.

Consider \eqref{eq:test}. By \cref{lem:firstmoment} and \eqref{eq:section} replacing $\Phi_f$ by $p^0$ changes the sum by at most $n^{-1-0.04+\upsilon}\qn z\Xi$. At the cells of $\Xi$ without a letter in $A_1$ we have $\abs{p^1-p^0}\le n^{-1-\beta+\upsilon}$, since $\sigma>43\kappa+\beta$. This contributes at most $n^{-1-\beta+2\upsilon}\qn z\Xi$. At the cells with a letter in $A_1$ we have $\abs{p^1-p^0}\le2n^{-1+22\kappa}$. Write $z=\sum a_jw_j$ with the basis of \cref{lem:basis}. By \eqref{eq:basis}
\[
  \sum_{e\in \Xi\cap E(A_1)}\abs{z_e}\le\sum_{v\in A_1}\sum_j\abs{a_j}\sum_{e\in \Xi,e\ni v}\abs{w_j(e)}\le3\qn z\Xi\sum_{v\in A_1}c_v\le3n^{-\beta/30}\qn z\Xi .
\]
The last step is \cref{prop:patch}(iii). Since $22\kappa<\beta/200$, \eqref{eq:test} follows.
\end{proof}

\subsection{A test for the congruences}
Put
\[
    \tau_i=\sum_v\mathsf r_v\phi'_i(v)-\sum_{e\in \Xi'}p^1_e\zeta_i(e)\in\T\qquad(1\le i\le\ell) .
\]
We want to change $p^1$ slightly so that all $\tau_i$ become nearly $0$. This is possible only if $\sum x_i\tau_i$ is small whenever the function $\sum x_i\zeta_i$ with $x\in\Z^\ell$ is nearly additive. This is where the patch and the integer weight $\Phi_f$ are used.

\begin{lemma}\label[lemma]{lem:test}
Let $x\in\Z^\ell$ with $\qn{\sum_ix_i\zeta_i}{\Xi'}<\frac14n^{1+\gamma}$. Then $\tn{\sum_ix_i\tau_i}\le\frac18$.
\end{lemma}

\begin{proof}
Let $z=\sum x_i\zeta_i=\cQ_\Xi z_x$. By \cref{lem:resist} $\qn z\Xi<\frac12n^{1+\gamma}$, so $z\in\cL_\Xi\cap\cV_\Xi$ and $z=\sum_jd_jw_j$ with $d_j\in\Z$. The phase $\varphi=\sum x_i\phi'_i$ has the lift $z$ on $\Xi$ and vanishes on $X$. Since $\mathsf r_v=2-\deg_T(v)$ and $\Phi_f$ has all star sums $2$,
\[
  \sum_v\mathsf r_v\varphi_v=\sum_{e\in E}\Phi_f(e)\varphi(e)-\sum_{e\in T}\varphi(e) .
\]
This is the only place where we use that the values of $\Phi_f$ are integers. We have $\Phi_f=\bOne_{\Fix_f}$ outside $\Xi$. Therefore
\[
  -\sum_ix_i\tau_i\equiv\sum_{e\in \Xi}(p^1_e-\Phi_f(e))z_e+\sum_{e\in T}\varphi(e)-\sum_{e\in\Fix_f}\varphi(e) .
\]
By \eqref{eq:test} the first sum is at most $n^{\gamma-\beta/40}$ in modulus. The phase $\varphi-\sum_jd_j\theta_j$ has the lift $0$ on $\Xi$. So it is exact, and at the letters outside $X$ it equals $\chi+\gau$ with $\chi\in\Gamma_\Xi$ and a gauge $\gau$. It is $0$ on $X$. For a finite set $\cP$ of cells we obtain
\[
   \sum_{e\in\cP}\varphi(e)=\Psi\Big(\sum_{e\in\cP}\sg(e)\Big)+\sum_{v\notin X}\deg_\cP(v)\gau_v,\qquad\Psi(g,y)=g(\chi)+\sum_jd_jy_j .
\]
Since gauges vanish on cells, the last sum equals $-\sum_{v\in X}\deg_\cP(v)\gau_v$. It is the same for $T$ and $\Fix_f$, because both have degree $2$ at each letter of $X$. So by \cref{prop:patch}(iv) and \eqref{eq:basis}
\[
  \Big\lVert\sum_{e\in T}\varphi(e)-\sum_{e\in\Fix_f}\varphi(e)\Big\rVert\le\sum_j\abs{d_j}t_jn^{-1-\beta/30}\le3n^{1+\gamma}n^{-1-\beta/30} .
\]
Both bounds tend to $0$ since $\gamma=\beta/10^5$.
\end{proof}

\subsection{Transfer to real weights}
\begin{lemma}\label[lemma]{lem:sumset}
Let $\mathsf G$ be a finite abelian group with $\card{\mathsf G}<2^k$, let $Y=-Y\ni0$ be a subset, and let $v\in\mathsf G$. Suppose that for each character $\chi$ with $\Real\chi(v)<0$ there is $y\in Y$ with $\Real\chi(y)\le0$. Then $v$ is a sum of at most $8k^2$ elements of $Y$.
\end{lemma}

\begin{proof}
Let $Y_i$ be the set of sums of $i$ elements of $Y$. Since $(\frac54)^4>2$, there is $i<4k$ with $\card{Y_{i+1}}\le\frac54\card{Y_i}$. Put $P=Y_i$. For $y\in Y$ the sets $P$ and $P+y$ are both in $Y_{i+1}$, so their symmetric difference has at most $\frac12\card P$ elements. If $\Real\chi(y)\le0$ then $\abs{1-\chi(y)}\ge1$, and
\[
   \Big|\sum_{p\in P}\chi(p)\Big|\le\Big|(1-\chi(y))\sum_{p\in P}\chi(p)\Big|\le\tfrac12\card P .
\]
Consider $\sum_\chi\abs{\sum_{p\in P}\chi(p)}^{2k}\Real\chi(v)$. The trivial character contributes $\card P^{2k}$. The negative terms contribute in total more than $-2^k(\frac12\card P)^{2k}\ge-\card P^{2k}$. So the sum is positive. By orthogonality $v$ or $-v$, and by symmetry $v$, is a sum of $k$ elements of $P$ minus a sum of $k$ elements of $P$. These are at most $2ki\le8k^2$ elements of $Y$.
\end{proof}

\begin{proof}[Proof of \cref{prop:weights}]
If $\ell=0$ take $q=p^1$. Otherwise let $U=n^{21}$, $M=n^{22}$ and $\mathsf G=(\Z/M\Z)^\ell$. Let $Y$ be the set of all $y\in\mathsf G$ such that there is $g\colon \Xi'\to\R$ with star sums $0$, $\norm g_\infty\le2n^{-1-\gamma}$ and
\[
   \Big\lVert\frac{y_i}M-\sum_{e\in \Xi'}g_e\zeta_i(e)\Big\rVert\le\frac1U\qquad(1\le i\le\ell) .
\]
Then $Y=-Y\ni0$. Let $v\in\mathsf G$ be such that $v_i/M$ is nearest to $\tau_i$. We check the assumption of \cref{lem:sumset}. A character of $\mathsf G$ has the form $\chi(y)=\ee(\frac1M\sum x_iy_i)$ with integers $\abs{x_i}\le M/2$.
\begin{itemize}
\item Suppose $\abs{x_i}\ge U$ for some $i$. Let $y_i$ be an integer nearest to $M/(2x_i)$, and let the other coordinates of $y$ be $0$. Then $\abs{y_i/M}\le\frac1{2U}+\frac1{2M}\le\frac1U$, so $y\in Y$ with $g=0$. Moreover $\abs{\frac{x_iy_i}M-\frac12}\le\frac{\abs{x_i}}{2M}\le\frac14$, so $\Real\chi(y)\le0$.
\item Suppose all $\abs{x_i}<U$ and $r:=\qn{\sum x_i\zeta_i}{\Xi'}\ge\frac14n^{1+\gamma}$. By duality of norms, $r$ is the maximum of $\sum_eg_e\sum_ix_i\zeta_i(e)$ over the functions $g$ on $\Xi'$ with star sums $0$ and $\norm g_\infty\le1$. So there is such a $g$ with $\norm g_\infty\le\frac1{2r}\le2n^{-1-\gamma}$ for which this sum is $\frac12$. Let $y_i$ be an integer nearest to $M\sum_eg_e\zeta_i(e)$. Then $y\in Y$, and the phase of $\chi(y)$ differs from $\frac12$ by at most $\frac{\ell U}{2M}\le\frac14$. So $\Real\chi(y)\le0$.
\item In the remaining case \cref{lem:test} gives $\tn{\sum x_i\tau_i}\le\frac18$. So $\tn{\frac1M\sum x_iv_i}\le\frac18+\frac{\ell U}{2M}\le\frac14$ and $\Real\chi(v)\ge0$.
\end{itemize}
Therefore $v$ is a sum of at most $8k^2$ elements of $Y$, where $k\le2+\ell\log_2M\le C(\log n)^2$. Let $q$ be $p^1$ plus the sum of the corresponding functions $g$. The star sums have not changed. The total change at a cell is at most $16k^2n^{-1-\gamma}\le n^{-1-\gamma+\upsilon}$. Together with \eqref{eq:pone} this gives (i)--(iii), because $9\kappa<\gamma/2$. The sums in (iv) differ from $0$ by at most $\frac{8k^2}U+\frac1{2M}\le n^{-20}$.
\end{proof}

\section{Perfect matchings of copies, and the end of the proof}\label{sec:copies}

\subsection{The analytic theorem}\label{sec:analytic}
This subsection does not refer to Latin squares. Let $\Omega_1,\Omega_2,\Omega_3$ be disjoint sets of size $m$ and $\Omega=\Omega_1\cup\Omega_2\cup\Omega_3$. A \emph{triple} contains one element of each $\Omega_i$. Let $\mu$ be a probability on the triples with uniform marginals, so that $\mu\{e:x\in e\}=\frac1m$ for each $x\in\Omega$. For $x\in\Omega_i$, $y\in\Omega_j$, $i\ne j$, let
\[
   d(x,y)=m^2\mu\{e:x,y\in e\},\qquad d_*=\max d .
\]
Let $B_0$ be the symmetric matrix on $\Omega$ with entries $\frac1m(d(x,y)-1)$ if $x,y$ are in different parts and $0$ otherwise. For functions $u,w\colon\Omega\to\C$ put
\[
  \ip{u}{w}_i=\frac1m\sum_{x\in\Omega_i}u_x\ov{w_x},\qquad\norm u_i^2=\ip uu_i .
\]
We say that $u$ is \emph{unit} if $\norm u_i=1$ for $i=1,2,3$. For a triple $e$ we write $u[e]=\prod_{x\in e}u_x$, and we put
$\Lambda(u)=\E_\mu u[e]$.
The distance of two unit functions, modulo unimodular constants on the parts, is
\[
    \varrho(u,w)=\Big(\sum_{i=1}^3\big(1-\abs{\ip uw_i}^2\big)\Big)^{1/2} .
\]
It satisfies the triangle inequality, since $(1-\abs{\ip uw_i}^2)^{1/2}$ is the operator norm of the difference of the orthogonal projections to the lines spanned by $u|_{\Omega_i}$ and $w|_{\Omega_i}$. The \emph{deficit} of a unit function $u$ is
$\mathsf T(u)=\varrho(\abs u,1)$. It measures how far the modulus of $u$ is from the constant $1$.

A unit function $u$ is a \emph{stationary point} of value $\lambda>0$ if
\begin{equation}\label{eq:stationary}
   \E_\mu\Big[\prod_{y\in e\setminus x}u_y\,\Big|\,x\in e\Big]=\lambda\,\ov{u_x}\qquad(x\in\Omega) .
\end{equation}
Then $\Lambda(u)=\lambda$. Two stationary points are \emph{equivalent} if they differ by unimodular constants on the three parts, with product $1$. Let $0<g\le1$. A stationary point is \emph{central} if $\mathsf T(u)\le g/100$ and $m(1-\lambda)\le30\log m$. The function $1$ is a central stationary point of value $1$.

A \emph{perfect matching} is a set of $m$ pairwise disjoint triples. Let $\cP(\mu)$ be the sum of $\prod_{e\in N}\mu(e)$ over all perfect matchings $N$. Finally put
\[
   \eta=10^{-7},\qquad\zeta=m^{-1/400},\qquad \sigma_\mu=m^2\sum_e\mu(e)^2 .
\]

\begin{theorem}\label[theorem]{thm:matchings}
For each $g\in(0,1]$ there is $c_g>0$ with the following property. Let $m\to\infty$ and let $\mu$ run through a sequence of probabilities as above such that
\begin{enumerate}
\item[\textup{(H1)}] $d_*\le m^{\eta}$, $\frac1{m^2}\sum_{x\in\Omega_i,y\in\Omega_j}(d(x,y)-1)^2\le0.51^2$ for $i\ne j$, $\norm{B_0}_\op\le1-g$, and $\abs{\Lambda(u)}\le\frac52$ for all unit functions $u$,
\item[\textup{(H2)}] every set of unimodular functions $\phi$ with $\E_\mu\abs{1-\phi[e]}^2\le\zeta^{1/2}$ whose mutual distances $\varrho$ are at least $c_g$ has at most $m^3$ elements,
\item[\textup{(H3)}] uniformly over the central stationary points $u$,
\[
   \prod_{x\in\Omega}\ov{u_x}=1+o(1),\qquad\max_x\big|\abs{u_x}-1\big|=o(1),\qquad\max_{\mu(e)>0}\abs{u[e]-1}=o(1).
\]
\end{enumerate}
Then
\begin{equation}\label{eq:matchings}
   \cP(\mu)=(1+o(1))\,\frac{(m!)^2}{m^{3m}}\,e^{-\sigma_\mu/2}\,\cD(B_0)\sum_u\lambda(u)^m ,
\end{equation}
where $u$ runs over the classes of central stationary points, and
\[
  \cD(B_0)=\exp\Big(\sum_{q\ge2}\frac{(-1)^q}{2q}\tr(B_0^q)\Big)
\]
lies between two positive constants depending only on $g$. The $o(1)$ depends only on $g$, on $m$ and on the error terms in \textup{(H3)}.
\end{theorem}

The bound for $\cD(B_0)$ follows from $\abs{\tr(B_0^q)}\le\norm{B_0}_\HS^2(1-g)^{q-2}$ and $\norm{B_0}_\HS^2\le6\cdot0.51^2$. We also note that
\begin{equation}\label{eq:sigma}
  \sigma_\mu\le\frac1{m^2}\sum_{x\in\Omega_1,y\in\Omega_2}d(x,y)^2\le1+0.51^2=1.2601 .
\end{equation}

\Cref{thm:matchings} is proved in \cref{sec:stationary,sec:words} and \appref{}. Only the following simple facts about stationary points are needed before. They are contained in \cref{lem:near,lem:drops}. Let $u$ be a central stationary point, $a=\abs u$ and $\phi=u/\abs u$, with $\phi_x=1$ if $u_x=0$. Under (H1), for large $m$ and with $C$ depending on $g$,
\begin{equation}\label{eq:simplefacts}
\begin{gathered}
  0\le1-\lambda,\qquad \sum_{x}(a_x-1)^2\le Cm(1-\lambda),\qquad \E_\mu\abs{1-\phi[e]}^2\le C(1-\lambda),\\
   \sum_x\abs{a_x^2-1}\le Cd_*\,m(1-\lambda) .
\end{gathered}
\end{equation}

\subsection{The law on copies}
We return to the Latin square and to $q$, $\rho$, $T$, $\mathsf r$ from \cref{prop:weights}. For each letter $v$ take $\mathsf r_v\in\{0,1,2\}$ \emph{copies}. Let $\Omega_i$ be the set of copies of the letters of type $i$. Then $\card{\Omega_i}=m:=2n-\card T$. A triple of copies lies over a set of three letters. If this is a cell $e\in \Xi'$ put
\[
   \mu(\widetilde e)=\frac{q_e}{m\prod_{v\in e}\mathsf r_v}
\]
for each of the $\prod_{v\in e}\mathsf r_v$ triples $\widetilde e$ over $e$. All other triples get $\mu=0$. By \cref{prop:weights}(i) $\mu$ is a probability with uniform marginals. Every function $\Psi$ on the cells satisfies
$\E_\mu\Psi=\frac1m\sum_eq_e\Psi(e)$. We verify the hypotheses of \cref{thm:matchings} with $g=g_0/4$.

\begin{lemma}\label[lemma]{lem:hone}
\textup{(H1)} holds, and $d_*\le2n^{22\kappa}$.
\end{lemma}

\begin{proof}
Let $x,x'$ be copies of letters $v,v'$ of different types, and let $e$ be the cell through $v$ and $v'$. Then $d(x,x')=mq_e/(\mathsf r_v\mathsf r_{v'})$, where $q_e=0$ for $e\notin \Xi'$. So $d\le2n\cdot n^{-1+22\kappa}$. This is at most $m^\eta$. If $e\in D'$ and $y$ is the third letter of $e$, \cref{prop:weights}(iii) gives
\begin{equation}\label{eq:maindensity}
   d(x,x')=\frac{m\,\mathsf r_y}{4n}\rho_e+O(n^{-\gamma/2})\le6.06+o(1) .
\end{equation}

Let $b_v=1$ for principal letters and $b_v=0$ for $v\in Z$, and put
\[
   \epsilon(x,x')=d(x,x')-1-\frac m{2n}b_vb_{v'}(\rho_e-1) .
\]
Call $e$ \emph{ordinary} if $e\notin S\cup R$ and $e$ contains no letter of $X\cup A_1\cup Z$. Then $\mathsf r=2$ on $e$. Either $e\in D'$ and $d=\frac m{2n}\rho_e+O(n^{-\gamma/2})$, or $e\notin H$ and $d=\rho_e=0$. In both cases $\abs{\epsilon}\le\abs{\frac m{2n}-1}+O(n^{-\gamma/2})=O(n^{-\gamma/2})$. Every cell of $S$ contains a letter of a centre, which is principal. So \cref{lem:sizes}(iii) gives $\card S\le3n^{2-\sigma}$. Thus at most
\[
   3n^{2-\sigma}+n^{1.35}+n(n^{0.35}+3n^{0.45}+n^{1-\sigma})\le n^{2-\sigma/2}
\]
cells are not ordinary. For these $\abs\epsilon\le Cn^{22\kappa}$. Hence $\frac1{m^2}\sum\epsilon(x,x')^2=O(n^{-\gamma}+n^{-\sigma/2+44\kappa})=o(1)$ for each pair of parts. Each cell corresponds to at most $4$ pairs $(x,x')$ of given types. So by \eqref{eq:density}
\[
  \Big(\frac1{m^2}\sum(d-1)^2\Big)^{1/2}\le\Big(\frac{4}{m^2}\cdot\frac{m^2}{4n^2}\sum_E(\rho_e-1)^2\Big)^{1/2}+o(1)\le0.505+o(1) .
\]

Let $y\in\R^\Omega$ and put $Y_v=b_v\sum y_x$, where the sum is over the copies $x$ of $v$. Then $\abs Y^2\le2\abs y^2$, and by \eqref{eq:density}
\[
  \abs{y^tB_0y}\le\frac1m\cdot\frac m{2n}\Big|\sum_E(\rho_e-1)\cross_Y(e)\Big|+o(1)\abs y^2
  \le\Big(1-\frac{g_0}3+o(1)\Big)\abs y^2 .
\]
For the error term use Cauchy--Schwarz as in \eqref{eq:hs}. So $\norm{B_0}_\op\le1-g$.

Finally let $u$ be unit, and consider first the triples over $D'$. Group $u_1u_2$ and use Cauchy--Schwarz. By \eqref{eq:maindensity} their contribution to $\Lambda(u)$ is at most $(6.06+o(1))^{1/2}$. Divide the triples over $S'$ into three sets, according to the type $i$ of some principal letter that we choose in each cell. Given a copy $x$ of a principal letter, the conditional probability of the $i$-th set is at most $2n^{1-\sigma}n^{-1+22\kappa}$. So Cauchy--Schwarz for $u_ju_k$ and $u_i$ gives at most
$(2n^{22\kappa}\cdot2n^{-\sigma+22\kappa})^{1/2}=o(1)$ for its contribution. As $\sqrt{6.06}<2.47$, we get $\abs{\Lambda(u)}\le\frac52$.
\end{proof}

\begin{lemma}\label[lemma]{lem:htwo}
Every set of unimodular functions $\phi$ on $\Omega$ with $\E_\mu\abs{1-\phi[e]}^2\le2\zeta^{1/2}$ and mutual distances at least $c_g$ has at most $Cn$ elements. In particular \textup{(H2)} holds.
\end{lemma}

\begin{proof}
Choose one copy $x(v)$ of each letter $v$ with $\mathsf r_v\ge1$. For $\phi$ as above let $\ee(\theta_v)=\phi_{x(v)}$, and $\theta_v=0$ if $\mathsf r_v=0$. Let $\varepsilon=\E_\mu\abs{1-\phi[e]}^2$. Over each cell of $\Xi'$ there are at most $8$ triples of equal weight, and one of them consists of chosen copies. So $\frac1m\sum_eq_e\abs{1-\ee(\theta(e))}^2\le8\varepsilon$. By \cref{prop:weights}(ii)
\[
   \sum_{e\in \Xi'}\tn{\theta(e)}^2\le n^{1+9\kappa}m\varepsilon\le n^{2-1/900} ,
\]
since $\zeta^{1/2}=m^{-1/800}$. So $\cost_{D'}(\theta)\le n^{2-1/1800}$. Let $x,x'$ be the two copies of one letter. The conditional law of the other two elements of a triple is the same for both. Exchanging $x$ and $x'$ we get $\abs{\phi_x-\phi_{x'}}\le\abs{1-\phi[e]}+\abs{1-\phi[e']}$, where $e'$ is $e$ with $x$ replaced by $x'$. Hence
$\frac1m\sum_x\abs{\phi_x-\ee(\theta_{v(x)})}^2\le C\varepsilon$, where $v(x)$ is the letter of $x$.

Let $\phi^1,\phi^2$ be in the set, with phases $\theta^1,\theta^2$. Suppose that $\theta^1,\theta^2$ are near. The domain $D'$ is a masked domain and has defect at most $n^{-c}$. By \cref{lem:dichotomy} there is a gauge $\gau$ with
$\sum_v\tn{\theta^1_v-\theta^2_v-\gau_v}^2\le n^{1-c'}$ for some constant $c'>0$. So on each part $\phi^1$ differs from a constant times $\phi^2$ by $o(1)$ in quadratic mean, and $\varrho(\phi^1,\phi^2)=o(1)<c_g$. Therefore the phases of different elements are not near, and \cref{lem:walk} applies.
\end{proof}

\begin{lemma}\label[lemma]{lem:hthree}
\textup{(H3)} holds.
\end{lemma}

\begin{proof}
Let $u$ be a central stationary point of value $\lambda$, $a=\abs u$. By \eqref{eq:stationary} $u$ has the same value at two copies of a letter. So $u_x=a_x\ee(\theta_v)$ for the copies $x$ of $v$, with a phase $\theta$. Put $\theta_v=0$ if $\mathsf r_v=0$ or if $a_x=0$.

\emph{The phase is near a listed one.} By \eqref{eq:simplefacts} $\sum_{\Xi'}q_e\tn{\theta(e)}^2\le Cm(1-\lambda)\le C\log n$. So
\[
   \sum_{e\in \Xi'}\tn{\theta(e)}^2\le Cn^{1+9\kappa}\log n\le n^{1+\gamma/5} .
\]
Here $\Xi'=\Xi\setminus E(A)$ and $\card A\le n^{s-\beta/10}$. By \cref{prop:closing}(ii) $\theta$ is near a combination $\sum c_i\phi_i$ with $c_i\in\{0,\pm1\}$. Put $\theta'=\theta-\sum_ic_i\phi'_i$. By \eqref{eq:corrected} and Cauchy--Schwarz
\[
   \cost_{D'}(\theta')\le(n^2n^{1+\gamma/5})^{1/2}+n^2\ell\,Cn^{-s_0/5}\le n^{2-s_0/6} .
\]
By \eqref{eq:corrected}, and since $\card X\le n^{0.35}$, $\theta'$ is at a distance less than $\frac1{50}$ from a gauge, in quadratic mean. So its means $m_i$ in \cref{lem:dichotomy} are not small, and the lemma gives a gauge $\gau$ with
\[
  \sum_v\xi_v^2\le Cn^{1-s_0/6},\qquad\xi_v\in(-\tfrac12,\tfrac12],\quad\xi_v\equiv\theta'_v-\gau_v .
\]

\emph{Uniform bounds.} Consider \eqref{eq:stationary} at a copy $x$ of $v$, and multiply it by $\ee(\gau_v+\sum_ic_i\phi'_i(v))$. The gauge vanishes on cells, and $\phi_i'(e)\equiv\zeta_i(e)$ for $e\in \Xi'$. So
\[
   \lambda a_x\ee(-\xi_v)=\E_\mu\Big[\ee\Big(\sum_ic_i\zeta_i(e)\Big)\prod_{y\in e\setminus x}b_y\,\Big|\,x\in e\Big],\qquad b_y=a_y\ee(\xi_{v(y)}) .
\]
By \eqref{eq:simplefacts} $\frac1m\sum_y\abs{b_y-1}^2\le C(1-\lambda)+Cn^{-s_0/6}$. The conditional law of each of the other two elements has density at most $d_*$ with respect to the uniform law. So conditionally on $x$ the quadratic mean of $b_y-1$ is at most $(d_*\cdot Cn^{-s_0/6})^{1/2}\le n^{-s_0/13}$. Expand the product of $b_y=1+(b_y-1)$ and use Cauchy--Schwarz for the product of the two differences. With $\norm{\zeta_i}_\infty\le Cn^{-s_0/5}$ we get
\begin{equation}\label{eq:uniform}
    \abs{1-\lambda a_x\ee(-\xi_v)}\le n^{-s_0/14}
\end{equation}
for every $x$. So $a_x\ne0$, and $\abs{a_x-1}$ and $\abs{\xi_v}$ are at most $2n^{-s_0/14}$ if $\mathsf r_v\ge1$. For $e\in \Xi'$ put $t_e=\sum_ic_i\zeta_i(e)+\xi(e)$. Then $\abs{t_e}\le Cn^{-s_0/14}$ and $t_e\equiv\theta(e)$.

\emph{The sum of the phases.} Since $\sum_{v\in V_i}\mathsf r_v=m$ for each $i$, we have $\sum_v\mathsf r_v\gau_v=0$. By \cref{prop:weights}(i) $\sum_v\mathsf r_v\xi_v=\sum_eq_e\xi(e)$. So \cref{prop:weights}(iv) gives
\begin{equation}\label{eq:phasesum}
   \Big\lVert\sum_v\mathsf r_v\theta_v-\sum_{e\in \Xi'}q_et_e\Big\rVert\le\ell n^{-20} .
\end{equation}
Let $w_x=a_x-1$. Since $d_*\le2n^{22\kappa}$, the last bound in \eqref{eq:simplefacts} gives
\begin{equation}\label{eq:wsquares}
  \sum_xw_x^2\le\max\abs{w_x}\sum_x\abs{w_x}\le Cn^{-s_0/14+22\kappa}\log n=o\Big(\frac1{\log m}\Big) .
\end{equation}
Since $\Lambda(u)$ is real, $\sum_eq_e\,a[e]\sin(2\pi t_e)=0$, where $a[e]$ is the product for any triple over $e$. Moreover $\sum_eq_et_e^2=\sum_eq_e\tn{\theta(e)}^2\le C\log m$. If we replace $a[e]$ by $1$ in this sum, the error is at most
\[
   C\Big(\sum_eq_e(a[e]-1)^2\Big)^{1/2}\Big(\sum_eq_et_e^2\Big)^{1/2}\le C\Big(\sum_xw_x^2\Big)^{1/2}(\log m)^{1/2}=o(1) .
\]
If we then replace $\sin(2\pi t_e)$ by $2\pi t_e$, the error is at most $C\max\abs{t_e}\sum q_et_e^2=o(1)$. Hence $\sum_eq_et_e=o(1)$, and by \eqref{eq:phasesum} $\tn{\sum_v\mathsf r_v\theta_v}=o(1)$.

Finally $\sum_xa_x^2=3m$ gives $\sum_xw_x=-\frac12\sum_xw_x^2$. So $\sum_x\log a_x=O(\sum w_x^2)=o(1)$, and
$\prod_x\ov{u_x}=\prod_xa_x\cdot\ee(-\sum_v\mathsf r_v\theta_v)=1+o(1)$. The other two statements of (H3) follow from \eqref{eq:uniform} and $u[\widetilde e]=a[e]\ee(t_e)$. All bounds are uniform.
\end{proof}

\subsection{No repeated cells}\label{sec:signs}
Let $E_2$ be the set of all $e\in \Xi'$ whose three letters have two copies. Give the two copies of such a letter the signs $+1$ and $-1$, and write $\epsilon_x$ for the sign of $x$. For $\mathbf t\in\{-1,1\}^{E_2}$ let $\mu_{\mathbf t}$ be the following law. Above a cell $e\in E_2$ put
\[
   \mu_{\mathbf t}(\widetilde e)=\mu(\widetilde e)\Big(1+\frac14\,\mathbf t_e\prod_{x\in\widetilde e}\epsilon_x\Big) ,
\]
and elsewhere $\mu_{\mathbf t}=\mu$. Summing over the two copies of one letter, we see that $\mu_{\mathbf t}$ and $\mu$ have the same two-letter marginals $d(x,y)$.

\begin{lemma}\label[lemma]{lem:signed}
Uniformly in $\mathbf t$, the laws $\mu_{\mathbf t}$ satisfy \textup{(H1)}--\textup{(H3)} with $g=g_0/4$. They have the same central stationary points as $\mu$, with the same values.
\end{lemma}

\begin{proof}
For a function $u$ on $\Omega$ let $u^+_x$ be the average of $u$ over the copies of the letter of $x$. If this letter has two copies, let $u^-_x$ be half of the difference of the value at the copy with sign $+1$ and the value at the other one. If it has only one copy, let $u^-_x=0$. So $u=u^++\epsilon u^-$, and $\norm u_i^2=\norm{u^+}_i^2+\norm{u^-}_i^2$. Above a cell the signs $\epsilon_x$ behave like independent signs under $\mu$. So
\begin{equation}\label{eq:parity}
  \E_{\mu_{\mathbf t}}u[e]=\E_\mu u^+[e]+\tfrac14\E_\mu\bOne_{\{e\in E_2\}}\mathbf t_e\,u^-[e] .
\end{equation}
Let $a_i=\norm{u^+}_i$ and $b_i=\norm{u^-}_i$. For a unit function $a_i^2+b_i^2=1$. Use (H1) for $\mu$, in the second term with the moduli of $u^-$. Then $\abs{\E_{\mu_{\mathbf t}}u[e]}\le\frac52(a_1a_2a_3+\frac14b_1b_2b_3)\le\frac52(a_1a_2+b_1b_2)\le\frac52$. The other conditions of (H1) concern $d$ only.

Since $\mu\le\frac43\mu_{\mathbf t}$, (H2) for $\mu_{\mathbf t}$ follows from \cref{lem:htwo}.

Let $u$ be a stationary point of $\mu_{\mathbf t}$ of value $\lambda>\frac58$. Multiply \eqref{eq:stationary} by $\epsilon_xu^-_x$ and average over $x\in\Omega_i$. On the left we get, as in \eqref{eq:parity}, $\frac14\E_\mu\bOne_{\{e\in E_2\}}\mathbf t_eu^-[e]$, and on the right $\lambda b_i^2$. So $\lambda b_i^2\le\frac58b_1b_2b_3$ for each $i$. If $b_i$ is the largest of the three and is not $0$, we get $\lambda b_i\le\frac58b_jb_k\le\frac58b_i$, a contradiction. So $u^-=0$, and $u$ is constant on the copies of each letter. For such functions the equations \eqref{eq:stationary} for $\mu$ and $\mu_{\mathbf t}$ agree. Stationary points of $\mu$ are constant on copies anyway. Since both laws have the same support, (H3) for $\mu_{\mathbf t}$ follows from \cref{lem:hthree}.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Suppose the theorem is false. Then there are Latin squares of arbitrarily large order without a duplex. We apply all constructions to them. \Cref{thm:matchings} gives asymptotic formulas for $\cP(\mu)$ and, for an arbitrary choice of $\mathbf t$ for each square, for $\cP(\mu_{\mathbf t})$. The right sides of \eqref{eq:matchings} differ only in $\sigma$. The sum over $u$ is at least $1$, because of $u=1$. So $\cP(\mu)>0$ for large $n$. Above a cell of $E_2$ there are $8$ triples. Hence
\[
  \sigma_{\mu_{\mathbf t}}-\sigma_\mu=\frac1{16}\,m^2\sum_{\widetilde e\text{ over }E_2}\mu(\widetilde e)^2\le\frac{\sigma_\mu}{16}\le\frac{1.2601}{16} .
\]
Choosing $\mathbf t$ such that $\cP(\mu_{\mathbf t})$ is minimal, we get uniformly in $\mathbf t$
\begin{equation}\label{eq:lower}
   \frac{\cP(\mu_{\mathbf t})}{\cP(\mu)}\ge(1+o(1))\exp\Big(-\frac{1.2601}{32}\Big)\ge0.96 .
\end{equation}

Call a perfect matching with $\mu(\widetilde e)>0$ for all its triples \emph{simple} if its triples lie over different cells. Suppose there is a simple one. Let $T'$ be the set of the $m$ cells below its triples. They belong to $\Xi'$, and each letter $v$ lies in exactly $\mathsf r_v=2-\deg_T(v)$ of them. The patch $T$ is disjoint from $\Xi\supseteq \Xi'$. So $T\cup T'$ is a duplex, contrary to our assumption.

So no such matching $N$ is simple. Choose the signs $\mathbf t_e$ independently and uniformly, and consider the expectation of $\prod_{\widetilde e\in N}\mu_{\mathbf t}(\widetilde e)/\mu(\widetilde e)$. It is a product over the cells. A cell of $E_2$ below exactly one triple of $N$ contributes $1$. At least one cell $e$ lies below two triples of $N$. They are disjoint, so the letters of $e$ have two copies each, and the two triples consist of complementary copies. The products of their three signs are opposite. So this cell contributes
$(1+\frac14)(1-\frac14)=1-\frac1{16}$, for both values of $\mathbf t_e$. No cell lies below three triples. Therefore
\[
  \E_{\mathbf t}\,\cP(\mu_{\mathbf t})\le\Big(1-\frac1{16}\Big)\cP(\mu)=0.9375\,\cP(\mu) .
\]
This contradicts \eqref{eq:lower}.
\end{proof}

\section{Stationary points and localization}\label{sec:stationary}

In this section and the next, and in \appref{}, we prove \cref{thm:matchings}. We use the notation of \cref{sec:analytic} and assume (H1). The number $g$ is fixed, $m$ is large, and $C,c>0$ denote
constants depending only on $g$. All estimates are uniform in $\mu$. For a unit function $u$ put $a=\abs u$, $b_i=\ip a1_i$, which is the mean of $a$ on $\Omega_i$, and $t_i=(1-b_i^2)^{1/2}$. So
$\mathsf T(u)^2=t_1^2+t_2^2+t_3^2$. We write $\phi=u/\abs u$ with the convention $\phi_x=1$ where $u_x=0$.

\subsection{Two bounds for the trilinear form}

\begin{lemma}\label[lemma]{lem:forms}
Let $u$ be unit and $\mathsf T=\mathsf T(u)$.
\begin{enumerate}
\item[(i)] $\abs{\Lambda(u)}\,b_1b_2b_3\le1-\frac1{12}\mathsf T^2$.
\item[(ii)] If $\mathsf T\le g/50$ then $\abs{\Lambda(u)}\le\Lambda(a)\le1-\frac g4\mathsf T^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $a=b_i+a'$ on $\Omega_i$. Then $a'$ has mean $0$ and norm $t_i$ on $\Omega_i$. Expand $\Lambda(a)$. Terms with one factor $a'$ vanish. For $i\ne j$
\[
   \E_\mu a'_ia'_j=\frac1{m^2}\sum_{x\in\Omega_i,y\in\Omega_j}(d(x,y)-1)a'_xa'_y,
\]
where $a'_i$ denotes the value of $a'$ at the element of $e$ in $\Omega_i$. By (H1) this is at most $0.51t_it_j$ in modulus, and $\abs{\E_\mu a'_1a'_2a'_3}\le\frac52t_1t_2t_3$.

(i) If some $b_i=0$ the claim holds since $\mathsf T^2\le3$. Otherwise let $\sigma_i=t_i/b_i$, so that $b_i^2=(1+\sigma_i^2)^{-1}$. Then
\[
   \Lambda(a)\,b_1b_2b_3\le\frac{1+0.51\sum_{i<j}\sigma_i\sigma_j+2.5\,\sigma_1\sigma_2\sigma_3}{\prod_i(1+\sigma_i^2)} .
\]
Let $p_1=\sum\sigma_i^2$, $p_2=\sum_{i<j}\sigma_i^2\sigma_j^2$, $p_3=\sigma_1^2\sigma_2^2\sigma_3^2$. The denominator minus the numerator is at least $0.49p_1+p_2+p_3-2.5\sqrt{p_3}$. Since $p_1\ge3p_3^{1/3}$ and $p_2\ge3p_3^{2/3}$, we have
$0.25p_1+0.75p_2\ge2\sqrt{0.75\cdot2.25}\sqrt{p_3}\ge2.59\sqrt{p_3}$. So the difference is at least
$0.24p_1+0.25p_2+p_3\ge\frac1{12}(p_1+2p_2+3p_3)$, and this is $\frac1{12}\mathsf T^2\prod_i(1+\sigma_i^2)$.

(ii) We have $b_1b_2b_3\le e^{-\mathsf T^2/2}\le1-\frac12\mathsf T^2+\frac18\mathsf T^4$. The sum of the three terms $\E_\mu a'_ia'_j$ is $\frac1{2m}(a')^tB_0a'\le\frac12(1-g)\mathsf T^2$. Each is multiplied by some $b_k\in[1-t_k^2,1]$. This changes the sum by at most $\mathsf T^4$. The last term is at most $2.5t_1t_2t_3\le\frac12\mathsf T^3$. So $\Lambda(a)\le1-\frac g2\mathsf T^2+\frac12\mathsf T^3+2\mathsf T^4$.
\end{proof}

\begin{lemma}\label[lemma]{lem:near}
Let $u$ be unit with $\mathsf T(u)\le g/50$ and $\Lambda(u)=\lambda\in\R$, $\lambda\ge1-\zeta$. Then $\tau:=1-\lambda\ge0$,
\[
   \mathsf T(u)^2\le\frac4g\tau,\qquad\frac1m\sum_x(a_x-1)^2\le\frac8g\tau,\qquad\E_\mu\abs{1-\phi[e]}^2\le C\tau .
\]
\end{lemma}

\begin{proof}
The first two claims follow from \cref{lem:forms}(ii) and $\sum_i\frac1m\sum_{\Omega_i}(a_x-1)^2=2\sum(1-b_i)\le2\mathsf T^2$. Moreover
$\E_\mu a[e](1-\Real\phi[e])=\Lambda(a)-\lambda\le\tau$. On the triples with $a_x\ge\frac12$ for all $x\in e$ we have $a[e]\ge\frac18$. The other triples have probability at most
$\frac4m\sum_x(a_x-1)^2$. So $\E_\mu(1-\Real\phi[e])\le C\tau$.
\end{proof}

\subsection{Rigidity}
Let $u$ be as in \cref{lem:near}, and let $w$ be another unit function. On each part we write
\[
   w=z_i(c_iu+v_i),\qquad\abs{z_i}=1,\ c_i\ge0,\ \ip{v_i}u_i=0 .
\]
Then $c_i=\abs{\ip wu_i}$, $c_i^2+\norm{v_i}^2=1$ and $\varrho(u,w)^2=\sum_i\norm{v_i}^2$, where $\norm{v_i}$ is the norm on $\Omega_i$. Let $\mathsf l(u)\ge0$ be the supremum of $\abs{\Lambda(u_i\to v)}$, where $i\in\{1,2,3\}$, $v$ is a function on $\Omega_i$ with $\norm v=1$, $\ip vu_i=0$, and $u_i\to v$ means that the restriction of $u$ to $\Omega_i$ is replaced by $v$.

\begin{lemma}\label[lemma]{lem:rigid}
There is $r_g>0$ such that in this situation, for large $m$ and $\varrho=\varrho(u,w)\le r_g$,
\[
   \abs{\Lambda(w)}\le\lambda-\frac g4\varrho^2+2\,\mathsf l(u)\varrho .
\]
Moreover $\mathsf l(u)\le4\sqrt\zeta$ if $\mathsf T(u)\le g/100$, and $\mathsf l(u)=0$ if $u$ is stationary.
\end{lemma}

\begin{proof}
We may assume $z_i=1$. Expand $\Lambda(w)$ in $c_iu+v_i$. The term without $v$ is $\lambda c_1c_2c_3\le\lambda(1-\frac12\varrho^2+\frac18\varrho^4)$. The terms with one $v_i$ are at most $\mathsf l(u)\sum\norm{v_i}\le2\,\mathsf l(u)\varrho$. The term with all $v_i$ is at most $\frac52\norm{v_1}\norm{v_2}\norm{v_3}\le\frac12\varrho^3$.

Consider a term with $v_i,v_j$ and $c_ku$. Put $y=\ov\phi v$ on $\Omega_i\cup\Omega_j$, that is $v=\phi y$. Since $u=a\phi$ on $\Omega_k$,
\[
  \E_\mu v_iv_ju_k=\E_\mu y_iy_j+\E_\mu(\phi[e]a_k-1)y_iy_j .
\]
By Cauchy--Schwarz and \cref{lem:near} the second term is at most
\[
  \big(\E_\mu\abs{\phi[e]a_k-1}^2\big)^{1/2}d_*^{1/2}\norm{v_i}\norm{v_j}\le C(m^\eta\zeta)^{1/2}\varrho^2 .
\] The first term is
$\frac1{m^2}\sum(d-1)y_xy_{x'}$ plus the product of the means of $y$ on the two parts. The mean of $y$ on $\Omega_i$ is $\ip{v_i}{\phi}_i=\ip{v_i}{(1-a)\phi}_i$, which is at most $C\sqrt\zeta\norm{v_i}$. Finally replace $c_k$ by $1$ at the cost of $C\varrho^4$. The sum of the three main terms is then $\frac1{2m}y^tB_0y$, of modulus at most $\frac12(1-g)\varrho^2$. Here it is essential to take the modulus after the summation. Altogether
\[
   \abs{\Lambda(w)}\le\lambda-\frac\lambda2\varrho^2+\frac{1-g}2\varrho^2+2\,\mathsf l(u)\varrho+\frac12\varrho^3+C\varrho^4+o(1)\varrho^2 .
\]
As $\lambda\ge1-\zeta$, the first claim follows for small $r_g$.

Let $\mathsf T(u)\le g/100$ and $v$ as in the definition of $\mathsf l(u)$. For small real $s>0$ let $w$ be $u$ with the restriction to $\Omega_i$ replaced by $(\cos s)u+(\sin s)\omega v$, where $\abs\omega=1$. For $s=\sqrt\zeta$ we have $\mathsf T(w)\le\mathsf T(u)+s\le g/50$, since $\ip{\abs u}{\abs w}_i\ge\abs{\ip uw_i}=\cos s$. So \cref{lem:forms} gives $\abs{\Lambda(w)}\le1$, and a suitable $\omega$ yields
$\lambda\cos s+\abs{\Lambda(u_i\to v)}\sin s\le1$. Hence $\abs{\Lambda(u_i\to v)}\le(\tau+\frac{s^2}2)/\sin s\le4\sqrt\zeta$.

If $u$ is stationary, then $\Lambda(u_i\to v)=\frac1m\sum_{x\in\Omega_i}v_x\lambda\ov{u_x}=0$ by \eqref{eq:stationary}.
\end{proof}

Let $\cS$ be a set of representatives of the classes of stationary points $u$ with $\mathsf T(u)\le g/100$ and $\lambda(u)\ge1-\zeta$. The constant function $1$ belongs to $\cS$. The central points in $\cS$ are those with $m(1-\lambda)\le30\log m$.

\begin{lemma}\label[lemma]{lem:classes}
Let $c_g=r_g/2$ in \textup{(H2)}. For large $m$ the following holds.
\begin{enumerate}
\item[(i)] If $u$ is unit, $\mathsf T(u)\le g/100$ and $\abs{\Lambda(u)}\ge1-\zeta$, then there is $u_*\in\cS$ with $\varrho(u,u_*)^2\le\frac4g\zeta$.
\item[(ii)] Different elements of $\cS$ have distance larger than $r_g$.
\item[(iii)] Under \textup{(H2)}, $\card\cS\le m^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) After multiplication by a constant on $\Omega_1$ we have $\Lambda(u)=\lambda\ge1-\zeta$. Let $w$ maximize $\abs\Lambda$ on the compact set of unit functions with $\varrho(u,w)\le r_g$. We may take $r_g\le g/200$. By \cref{lem:rigid} and $\abs{\Lambda(w)}\ge\lambda$ we get $\varrho(u,w)\le\frac8g\mathsf l(u)\le\frac{32}g\sqrt\zeta<r_g$. So $w$ is a local maximum of $\abs\Lambda$ among unit functions. Multiply $w$ by a constant on $\Omega_1$ so that $\lambda_*=\Lambda(w)>0$. For $v$ on $\Omega_i$ with $\norm v=1$ and $\ip vw_i=0$, replace $w$ on $\Omega_i$ by $(\cos s)w+(\sin s)\omega v$. As $s\to0$, the local maximality implies $\Lambda(w_i\to v)=0$. So the function $x\mapsto\E_\mu[\prod_{y\in e\setminus x}w_y\mid x\in e]$ on $\Omega_i$ is a multiple of $\ov w$, and the factor is $\lambda_*$. Thus $w$ is stationary.

Since $\mathsf T(w)\le\mathsf T(u)+\varrho(u,w)\le g/50$ and $\lambda_*\ge1-\zeta$, \cref{lem:near} gives $\mathsf T(w)^2\le\frac4g\zeta$. So $w$ is equivalent to an element of $\cS$. Now apply \cref{lem:rigid} with $w$ in the role of $u$. As $\mathsf l(w)=0$ and $\lambda_*\le1$, we get $1-\zeta\le\abs{\Lambda(u)}\le1-\frac g4\varrho(u,w)^2$.

(ii) Let $u,w\in\cS$ with $\varrho=\varrho(u,w)\le r_g$. Apply \cref{lem:rigid} in both directions. We get $\lambda(w)\le\lambda(u)-\frac g4\varrho^2$ and the same with $u,w$ exchanged. So $\varrho=0$, and $w=z_iu$ on $\Omega_i$. Then $\lambda(w)=z_1z_2z_3\lambda(u)$. Both values are positive, so $z_1z_2z_3=1$ and $u=w$.

(iii) Let $u\in\cS$ and $\phi=u/\abs u$. Then $\varrho(u,\phi)=\mathsf T(u)\le C\sqrt\zeta$, and $\E_\mu\abs{1-\phi[e]}^2\le C\zeta\le\zeta^{1/2}$ by \cref{lem:near}. For different $u$ these functions have distance at least $r_g-C\sqrt\zeta\ge c_g$. Apply (H2).
\end{proof}

\subsection{Bounds at a stationary point}
Let $u\in\cS$, $\tau=1-\lambda$, and let $B$ be the complex symmetric matrix on $\Omega$ with $B_{xy}=0$ for $x,y$ in the same part and
\begin{equation}\label{eq:bmatrix}
   B_{xy}=\frac1m\Big(d(x,y)\,\E_\mu\big[\phi[e]\,a_{k}\,\big|\,x,y\in e\big]-\lambda a_xa_y\Big)\qquad(x\in\Omega_i,\ y\in\Omega_j,\ i\ne j),
\end{equation}
where $a_k$ is the value of $a$ at the third element of $e$. The first term is $0$ if $d(x,y)=0$.

\begin{lemma}\label[lemma]{lem:drops}
For large $m$
\begin{enumerate}
\item[(i)] $a_x\le2$ for all $x$, and $\sum_x\abs{a_x^2-1}\le Cd_*m\tau$,
\item[(ii)] $\sum_{y\in\Omega_j}B_{xy}a_y=0$ for every $x\in\Omega$ and every $j$,
\item[(iii)] $\norm{B-B_0}_\HS\le C(d_*\tau)^{1/2}$, $\norm B_\op\le1-\frac g2$, $\norm B_\HS\le C$,
\item[(iv)] $\abs{B_{xy}}\le Cm^{-1+\eta}$ and $\sum_y\abs{B_{xy}}^2\le Cm^{-1+2\eta}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Put $w=a-1$. Let $x\in\Omega_i$, and let $w_j,w_k$ be the values of $w$ at the other two elements of a triple containing $x$. The conditional law of each of these elements has density at most $d_*$. So by \cref{lem:near} the conditional second moments of $w_j,w_k$ are at most $Cd_*\tau\le Cm^\eta\zeta$. By \eqref{eq:stationary}
\begin{equation}\label{eq:kx}
    \varpi_x:=\E_\mu[(1+w_j)(1+w_k)\mid x\in e]-\lambda a_x\ge0 .
\end{equation}
So $\lambda a_x\le1+o(1)$ and $a_x\le2$. Rewrite \eqref{eq:kx} as $w_x=(B_0w)_x+h_x$ with
\[
   h_x=\ip w1_j+\ip w1_k+\tau a_x+\E_\mu[w_jw_k\mid x\in e]-\varpi_x .
\]
We claim $\frac1m\sum_x\abs{h_x}\le C\tau$. From $\norm a_i=1$ we get $\ip w1_i=-\frac12\norm w_i^2$, which is $O(\tau)$. The mean of $\abs{w_jw_k}$ is $O(\tau)$. Since $\varpi_x\ge0$, its mean is $\E_\mu(1+w_j)(1+w_k)-\lambda b_i\le1+C\tau-(1-\tau)(1-C\tau)=O(\tau)$.

Now $w-h=B_0(w-h)+B_0h$. Each value of $B_0h$ is at most $\frac{2d_*}m\sum_x\abs{h_x}\le Cd_*\tau$. Since $\norm{(I-B_0)^{-1}}_\op\le\frac1g$, the quadratic mean of $w-h$ is at most $Cd_*\tau$. So $\frac1m\sum_x\abs{w_x}\le Cd_*\tau$. Finally $\abs{a_x^2-1}\le3\abs{w_x}$.

(ii) We have
\[
   \frac1m\sum_{y\in\Omega_j}d(x,y)\,\E_\mu[\phi[e]a_k\mid x,y]\,a_y=\E_\mu[\phi[e]a_ja_k\mid x]=\phi_x\E_\mu\Big[\prod_{y\in e\setminus x}u_y\,\Big|\,x\Big]=\phi_x\lambda\ov{u_x}=\lambda a_x .
\] On the other hand $\frac1m\sum_{y\in\Omega_j}\lambda a_xa_y^2=\lambda a_x$.

(iii) The entries of $m(B-B_0)$ are $d(x,y)\E_\mu[\phi[e]a_k-1\mid x,y]-(\lambda a_xa_y-1)$. By Jensen's inequality the quadratic mean of the first term over $\Omega_i\times\Omega_j$ is at most $(d_*\E_\mu\abs{\phi[e]a_k-1}^2)^{1/2}$. Both parts are $O((d_*\tau)^{1/2})$ by \cref{lem:near}. This is $o(1)$. Use (H1).

(iv) By (i) $\abs{B_{xy}}\le\frac1m(2d_*+4)$.
\end{proof}

With \cref{lem:near} this also proves \eqref{eq:simplefacts}.

\subsection{The coefficient as an integral pairing}\label{sec:pairing}
For $z\in\C^\Omega$ let $\norm z$ be the Euclidean norm, and $\norm{z_i}$ the Euclidean norm of the restriction to $\Omega_i$. If $u$ is a unit function, $z=u/\sqrt m$ has $\norm{z_i}=1$. Put
\[
   \cF(z)=m^{3/2}\Lambda(z)=m^{3/2}\sum_e\mu(e)z[e],\qquad \cH(z)=\prod_{x\in\Omega}(\sqrt m\,z_x) .
\]
So $\cF(u/\sqrt m)=\Lambda(u)$. For polynomials $G,P$ on $\C^\Omega$ that are homogeneous of degree $m$ in the variables of each part, define
\begin{equation}\label{eq:pairing}
   [G,P]=\frac1{(m!)^3}\sum_\alpha\alpha!\,G_\alpha\ov{P_\alpha}=\frac1{\pi^{3m}(m!)^3}\int_{\C^\Omega}G(z)\ov{P(z)}e^{-\norm z^2}dz .
\end{equation}
Here $G_\alpha$ are the coefficients of the monomials. The equality follows by integration in each complex variable. The pairing is invariant under unitary maps of each $\C^{\Omega_i}$. In $\cF^m$ the coefficient of $\prod_xz_x$ is $m^{3m/2}m!\,\cP(\mu)$, since each perfect matching arises in $m!$ orders. Hence
\begin{equation}\label{eq:coefficient}
   [\cF^m,\cH]=\frac{m^{3m}}{(m!)^2}\,\cP(\mu) .
\end{equation}
We have to show that $[\cF^m,\cH]=(1+o(1))e^{-\sigma_\mu/2}\cD(B_0)\sum\lambda(u)^m$.

Let $u\in\cS$. For $z\in\C^\Omega$ let $z_\parallel$ be the function that on each $\Omega_i$ is the orthogonal projection of $z$ to the line spanned by $u$, and $z_\perp=z-z_\parallel$. Put
\[
   \alpha=\zeta^{1/2}=m^{-1/800},\qquad n_*=\lfloor\alpha m\rfloor .
\]
For a polynomial $P$ let $\Pi_uP$ be the part of $P$ of degree at most $n_*$ in $z_\perp$, for all three parts together. That is, expand $P(z_\parallel+sz_\perp)$ in powers of $s$, keep the powers up to $n_*$, and put $s=1$. Parts of different degree in $z_\perp$ are orthogonal for the pairing, because of the unitary maps $z_\parallel+z_\perp\mapsto z_\parallel+e^{\ii t}z_\perp$. So $[\Pi_uG,P]=[G,\Pi_uP]$.

\begin{lemma}\label[lemma]{lem:localization}
Under \textup{(H1)} and \textup{(H2)},
$\displaystyle[\cF^m,\cH]=\sum_{u\in\cS}[\Pi_u\cF^m,\cH]+O(e^{-\sqrt m})$.
\end{lemma}

\begin{proof}
Put $P=\cH-\sum_{u\in\cS}\Pi_u\cH$. We have to bound $[\cF^m,P]$. By the inequality between arithmetic and geometric means
\begin{equation}\label{eq:amgm}
  \abs{\cH(z)}\le\prod_i\Big(\frac1m\sum_{x\in\Omega_i}\sqrt m\,\abs{z_x}\Big)^m\le\prod_i\norm{z_i}^m .
\end{equation}
Let $q_l^u(z)$ be the coefficient of $s^l$ in $\cH(z_\parallel+sz_\perp)$. By Cauchy's formula $\abs{q_l^u(z)}\le r^{-l}\max_{\abs s=r}\abs{\cH(z_\parallel+sz_\perp)}$ for every $r>0$. We use this three times.

\emph{Claim.} For each $z$ with $\norm{z_i}=1$ for $i=1,2,3$ there is $\theta\in[0,1]$ such that
\begin{equation}\label{eq:claim}
   \theta\abs{\cF(z)}\le1-\zeta,\qquad\abs{P(z)}\le m^5\theta^m .
\end{equation}
With $r=1$ we get $\abs{q^u_l(z)}\le1$, and so always $\abs{P(z)}\le1+m^3(n_*+1)\le m^5$. Let $v=\sqrt m\,z$, a unit function.

If $\mathsf T(v)\le g/100$ and $\abs{\cF(z)}<1-\zeta$ take $\theta=1$.

Let $\mathsf T(v)\le g/100$ and $\abs{\cF(z)}\ge1-\zeta$. Let $u_*\in\cS$ be the point given by \cref{lem:classes}(i) for $v$. For $u=u_*$ we have $\norm{z_\perp}^2=\varrho(v,u_*)^2\le\frac4g\zeta$. For $\abs s=2$, \eqref{eq:amgm} gives $\abs{\cH(z_\parallel+sz_\perp)}\le\prod(1+3\norm{z_{\perp,i}}^2)^{m/2}\le e^{6m\zeta/g}$. So
\[
  \abs{\cH(z)-\Pi_{u_*}\cH(z)}\le\sum_{l>n_*}2^{-l}e^{6m\zeta/g}\le e^{-\alpha m/2},
\]
since $\zeta=\alpha^2$. For $u\in\cS$, $u\ne u_*$, \cref{lem:classes}(ii) gives $\norm{z_\perp}=\varrho(v,u)\ge\frac12r_g$. For $\abs s=\frac12$ we have $\abs{\cH(z_\parallel+sz_\perp)}\le\prod(1-\frac34\norm{z_{\perp,i}}^2)^{m/2}\le e^{-cm}$. So $\abs{\Pi_u\cH(z)}\le(n_*+1)2^{n_*}e^{-cm}\le e^{-cm/2}$. The sum over $u$ gives $\abs{P(z)}\le2e^{-\alpha m/2}\le(1-\zeta)^m$. Since $\abs{\cF(z)}\le1$ by \cref{lem:forms}, we can take $\theta=1-\zeta$.

Finally let $\mathsf T(v)>g/100$. Let $r\in(0,1)$ be a constant depending on $g$, to be chosen. For $u\in\cS$ the mean of $\sqrt m\abs{z_\parallel}$ over $\Omega_i$ is at most $\abs{\ip vu_i}\le\ip{\abs v}{\abs u}_i\le b_i(v)+C\sqrt\zeta$. So for $\abs s=r$ the first inequality in \eqref{eq:amgm} gives $\abs{\cH(z_\parallel+sz_\perp)}\le\prod_i(b_i(v)+2r)^m$, and
\[
  \abs{P(z)}\le m^5r^{-n_*}\prod_i(b_i(v)+2r)^m\le m^5\Big((1+r)\prod_i(b_i(v)+2r)\Big)^m ,
\]
because $r^{-n_*/m}\to1$. Take for $\theta$ the minimum of $1$ and $(1+r)\prod_i(b_i(v)+2r)$. This is at most $b_1b_2b_3+Cr$ with an absolute constant. By \cref{lem:forms}(i) and $\abs{\cF(z)}\le\frac52$
\[
   \theta\abs{\cF(z)}\le1-\frac{g^2}{12\cdot10^4}+\frac52Cr .
\]
For small $r$ this is less than $1-\zeta$. The claim is proved.

We pass to arbitrary $z\in\C^\Omega$ by homogeneity. If all $z_i\ne0$, apply the claim to the normalized vectors. Since $\norm{z_1}\norm{z_2}\norm{z_3}\le(\norm z/\sqrt3)^3$, the polynomials
\[
   \widetilde\cF=3\sqrt3\,\cF,\qquad\widetilde P=(3\sqrt3)^mP
\]
have the following property. For each $z$ there is $b\in[0,1]$, namely $b=\theta^{1/3}$, or $b=0$ if some $z_i=0$, with
\begin{equation}\label{eq:sphere}
   \abs{\widetilde P(z)}\le m^5(b\norm z)^{3m},\qquad b^3\abs{\widetilde\cF(z)}\le\Big(\Big(1-\frac\zeta3\Big)\norm z\Big)^3 .
\end{equation}
\Cref{lem:contour} in \appref{} shows that \eqref{eq:sphere} implies
\begin{equation}\label{eq:contourbound}
  \frac1{\pi^{3m}(3m)!}\Big|\int_{\C^\Omega}\widetilde\cF(z)^m\,\ov{\widetilde P(z)}\,e^{-\norm z^2}dz\Big|\le m^5\Big(1-\frac\zeta{12}\Big)^{3m} .
\end{equation}
The left side is $(3\sqrt3)^{2m}\frac{(m!)^3}{(3m)!}\abs{[\cF^m,P]}$, and $(3m)!\le27^m(m!)^3$. So $\abs{[\cF^m,P]}\le m^5e^{-\zeta m/4}\le e^{-\sqrt m}$.
\end{proof}

\section{Expansion at a stationary point}\label{sec:words}

It remains to evaluate the terms of \cref{lem:localization}. Let $\tau=1-\lambda(u)$.

\begin{proposition}\label[proposition]{prop:sector}
Assume \textup{(H1)}. For $u\in\cS$ and large $m$
\begin{equation}\label{eq:sectorbound}
   \abs{[\Pi_u\cF^m,\cH]}\le C\lambda(u)^m\exp\big(m^{-1/4000}m\tau\big) .
\end{equation}
Under \textup{(H3)}, uniformly over the central $u\in\cS$,
\begin{equation}\label{eq:sectorvalue}
   [\Pi_u\cF^m,\cH]=\lambda(u)^m\big(e^{-\sigma_\mu/2}\cD(B_0)+o(1)\big) .
\end{equation}
\end{proposition}

\begin{proof}[Proof of \cref{thm:matchings} from \cref{prop:sector}]
If $u\in\cS$ is not central, then $m\tau>30\log m$. The bound \eqref{eq:sectorbound} is at most $Ce^{-m\tau/2}\le Cm^{-15}$. By \cref{lem:classes} these $u$ contribute $o(1)$ in total. Hence
\[
  [\cF^m,\cH]=\big(e^{-\sigma_\mu/2}\cD(B_0)+o(1)\big)\sum_{u\text{ central}}\lambda(u)^m+o(1) .
\]
The sum is at least $1$ because of $u=1$. By \eqref{eq:sigma} and the bounds for $\cD(B_0)$ the first factor is bounded below by a positive constant. So both errors can be absorbed into a factor $1+o(1)$. With \eqref{eq:coefficient} this is \eqref{eq:matchings}.
\end{proof}

The rest of this section proves \cref{prop:sector}. We fix $u\in\cS$ and use $a,\phi,B$ from \cref{lem:drops}.

\subsection{Words}\label{sec:wordsum}
Substitute $z_x\mapsto\phi_xz_x$ in both arguments of the pairing. The axis $u/\sqrt m$ becomes $a/\sqrt m$, the triple $e$ gets the factor $\phi[e]$, and $\cH$ is multiplied by $\prod\phi_x$. Let
\[
  Z_x=\sqrt m\,z_x,\qquad L_i=\frac1m\sum_{x\in\Omega_i}a_xZ_x,\qquad Z_x^\perp=Z_x-a_xL_i\quad(x\in\Omega_i) .
\]
The forms $L_i$ are the coordinates along the axis, and $\sum_{x\in\Omega_i}a_xZ_x^\perp=0$ because $\sum_{x\in\Omega_i}a_x^2=m$. We expand $\cF=\sum_e\mu(e)\phi[e]\prod_{x\in e}(a_xL_i+Z_x^\perp)$. The term without $Z^\perp$ is $\lambda L_1L_2L_3$. In the terms with one factor $Z_x^\perp$ the coefficient of $Z_x^\perp$ is $\frac1m\E_\mu[\phi[e]a_ja_k\mid x]=\frac1m\lambda a_x$ times $L_jL_k$, and the sum over $x\in\Omega_i$ vanishes. In the terms with two factors we may subtract $\frac1{m^2}\lambda a_xa_y$ from the coefficient, for the same reason. Hence
\begin{equation}\label{eq:lines}
  \cF=\lambda L_1L_2L_3+\frac1{2m}\sum_{x,y\in\Omega}B_{xy}Z_x^\perp Z_y^\perp L_{k(x,y)}+\sum_e\mu(e)\phi[e]\prod_{x\in e}Z_x^\perp ,
\end{equation}
where $k(x,y)$ is the part that contains neither $x$ nor $y$.

In $\cF^m$ choose $j$ factors of the last kind and $h$ of the second. The operator $\Pi_u$ keeps exactly the terms with $3j+2h\le n_*$. We need the pairing of a product with $\cH$. Let $\cM$ be the linear form on the polynomials in $V_1,V_2,V_3$, of degree at most $m$ in each variable, with
\[
   \cM(V_1^{q_1}V_2^{q_2}V_3^{q_3})=\prod_i\frac{m^{q_i}}{m(m-1)\cdots(m-q_i+1)} .
\]
For $x\in\Omega_i$ and $k\ge0$ put
\[
   P_0=a_x,\qquad P_k=a_x^{k-1}(a_x^2-kV_i)\quad(k\ge1) .
\]

\begin{lemma}\label[lemma]{lem:word}
Let $k_x\ge0$ be integers and $l_i=\sum_{x\in\Omega_i}k_x\le m$. Then
\[
   \Big[\prod_xZ_x^{\perp\,k_x}\prod_iL_i^{m-l_i},\ \cH\Big]=(-1)^{l_1+l_2+l_3}\cM\Big(\prod_xP_{k_x}\Big) .
\]
\end{lemma}

\begin{proof}
It suffices to consider one part $\Omega_i$, with the pairing normalized by $\frac1{m!}$. The pairing of a product of $m$ forms $Z_{x_1}\cdots Z_{x_m}$ with $\prod_xZ_x$ is $m^m/m!$ if the $x_j$ are distinct, and $0$ otherwise. Expand each $Z_x^\perp=Z_x-a_xL_i$. Suppose that we keep $q$ of the forms $Z_x$. We get $0$ unless they belong to distinct $x$. Then the other $m-q$ factors $L_i$ must supply the missing elements, in $(m-q)!$ orders. This gives
\[
   \frac{m^m}{m!}\cdot\frac{(m-q)!}{m^{m-q}}\prod_{x\text{ not kept}}a_x=\frac{m^q}{m(m-1)\cdots(m-q+1)}\prod_{x\text{ not kept}}a_x .
\]
For a given $x$ with $k_x\ge1$ either no occurrence is kept, which gives $(-a_x)^{k_x}a_x$, or one of the $k_x$ occurrences, which gives $k_x(-a_x)^{k_x-1}$ and one power of $V_i$. The sum is $(-1)^{k_x}P_{k_x}$.
\end{proof}

Let $\Phi=\prod_x\ov{\phi_x}$, and $(m)_r=m(m-1)\cdots(m-r+1)$. For a sequence $\mathbf f=(f_1,\dots,f_j)$ of triples let $k_x=k_x(\mathbf f)$ be the number of indices $i$ with $x\in f_i$. We obtain
\begin{equation}\label{eq:expansion}
  [\Pi_u\cF^m,\cH]=\Phi\sum_{3j+2h\le n_*}\frac{(-1)^j(m)_{j+h}}{j!\,m^h}\lambda^{m-j-h}\sum_{\mathbf f}\Big(\prod_{i=1}^j\mu(f_i)\phi[f_i]\Big)\cM(\cW_h(\mathbf f)),
\end{equation}
with
\[
   \cW_h(\mathbf f)=\frac1{h!}\sum_{(x_1,y_1),\dots,(x_h,y_h)}\prod_{r=1}^h\tfrac12B_{x_ry_r}\prod_xP_{k_x+k'_x} ,
\]
where $k'_x$ is the number of occurrences of $x$ among the $x_r,y_r$.

\subsection{Resummation of the pairs}
The number of pairs $h$ may be a small power of $m$ below $m$, and absolute values do not suffice. We sum over the pairs algebraically. Let $X_x$, $x\in\Omega$, be formal variables, and for a formal series $\cR$ in them let
\[
   \cL_h(\cR)=\frac1{h!}\Big(\frac12\sum_{x,y}B_{xy}\partial_x\partial_y\Big)^h\cR\,\Big|_{X=0},\qquad\cL(\cR)=\sum_{h\ge0}t^h\cL_h(\cR) .
\]
Only the terms of degree $2h$ of $\cR$ contribute to $\cL_h$. By definition
\begin{equation}\label{eq:wasl}
  \cW_h(\mathbf f)=\cL_h\Big(\prod_x\sum_{l\ge0}P_{k_x+l}\frac{X_x^l}{l!}\Big)=\cL_h\Big(\prod_xe^{a_xX_x}\big(P_{k_x}-V_{i(x)}a_x^{k_x}X_x\big)\Big),
\end{equation}
where $i(x)$ is the part of $x$. The second equality is a direct computation with power series.

\begin{lemma}\label[lemma]{lem:gauss}
\begin{enumerate}
\item[(i)] If $b\in\C^\Omega$ satisfies $Bb=0$, then $\cL(e^{\sum b_xX_x}\cR)=\cL(\cR)$. The entries of $b$ may also be multiplied by a scalar in any commutative ring of coefficients.
\item[(ii)] Let $H=\sum_{q\ge1}(-1)^{q-1}t^qB^q$ and
\[
   \cD_t=\exp\Big(\sum_{q\ge2}\frac{(-1)^q}{2q}t^q\tr(B^q)\Big) .
\]
Then $\cL(e^{-\frac12\sum X_x^2}\cR)=\cD_t\cdot\cL^H(\cR)$, where $\cL^H(\cR)=\exp(\frac12\sum H_{xy}\partial_x\partial_y)\cR|_{X=0}$.
\end{enumerate}
\end{lemma}

\begin{proof}
At each degree in $t$ only finitely many terms occur, so we may assume that $\cR$ is a polynomial. The commutator of $\frac12\sum B_{yz}\partial_y\partial_z$ with $X_x$ is $\sum_yB_{xy}\partial_y$. This gives the rule
\begin{equation}\label{eq:wick}
  \cL(X_x\cR)=t\sum_yB_{xy}\cL(\partial_y\cR) .
\end{equation}
So $\cL(\sum_xb_xX_x\cR)=0$ if $Bb=0$, which proves (i).

For (ii) put $\cK(\cR)=\cL(e^{-\frac12\sum X^2}\cR)$. By \eqref{eq:wick} $\cK(X_x\cR)=t\sum_yB_{xy}(\cK(\partial_y\cR)-\cK(X_y\cR))$. Solving for the vector $(\cK(X_x\cR))_x$ we get $\cK(X_x\cR)=\sum_yH_{xy}\cK(\partial_y\cR)$, since $H=tB(1+tB)^{-1}$. The form $\cL^H$ satisfies the same rule. By induction on the degree $\cK(\cR)=\cK(1)\cL^H(\cR)$. It remains to compute $\cK(1)$. Since $\partial_t\cL(\cR)=\frac12\cL(\sum B_{xy}\partial_x\partial_y\cR)$,
\[
   \partial_t\cK(1)=\tfrac12\sum_{x,y}B_{xy}\cK(X_xX_y)-\tfrac12\tr(B)\cK(1)=\tfrac12\tr(BH)\cK(1),
\]
because $\tr B=0$. As $\tr(BH)=\sum_{q\ge2}(-1)^{q}t^{q-1}\tr(B^q)$ and $\cK(1)=1$ at $t=0$, we get $\cK(1)=\cD_t$.
\end{proof}

By \cref{lem:drops}(ii) the restriction of $a$ to each part, extended by $0$, is in the kernel of $B$. So in \eqref{eq:wasl} we may multiply by $\prod_xe^{(V_{i(x)}-1)a_xX_x}$. Also $\prod_xe^{(1-a_x^2)/2}=1$, since $\sum_xa_x^2=3m$. With \cref{lem:gauss}(ii) we obtain
\begin{equation}\label{eq:resummed}
  \cW_h(\mathbf f)=[t^h]\ \cD_t\,\cL^H\Big(\prod_xS_x\Big),\quad
  S_x=e^{(1-a_x^2)/2}\,e^{V_{i(x)}a_xX_x+\frac12X_x^2}\big(P_{k_x}-V_{i(x)}a_x^{k_x}X_x\big) .
\end{equation}

The factor $e^{\frac12X^2}$ changes the quadratic term of $S_x$ in an essential way. For $k_x=0$ and $V=1$, $a=1$ we have $e^{X+\frac12X^2}(1-X)=1+O(X^3)$. There is neither a linear nor a quadratic term. This makes the sum over the absent elements $x$ harmless.

We need to know the degrees in $V$. In $S_x$ the coefficient of $X_x^l$ has degree at most $l$ in $V_{i(x)}$ if $k_x=0$, and at most $l+1$ otherwise. In $\cL^H$ each pair uses at least one power of $t$. So each term on the right side of \eqref{eq:resummed} has total degree at most $3j+2h\le n_*$ in $V_1,V_2,V_3$, and we can apply $\cM$ term by term.

\subsection{Weighted norms}
We use the following constants:
\[
   r=1+\frac g8,\qquad J=1+j,\qquad\epsilon_J=\Big(\frac Jm\Big)^{1/2},\qquad\delta_V=\zeta^{1/8} .
\]
So $J\le2n_*$ for $n_*\ge1$, $\epsilon_J\le2\zeta^{1/4}$ and $D_x:=\abs{a_x^2-1}$ satisfies $D_x\le3$ and $\sum_xD_x\le Cm^{\eta}m\tau$ by \cref{lem:drops}.

\begin{lemma}\label[lemma]{lem:moments}
Write $V_i=1+y_i$ and $M_l=\cM(y_i^l)$. Then $0\le M_l\le(4\sqrt{l/m})^l$ for $1\le l\le n_*$. If $b\le j$ and $l+b\le n_*$, then
$M_{l+b}\le\delta_V^l(4\epsilon_J)^b$.
\end{lemma}

\begin{proof}
For a polynomial $P$ of degree less than $m$ in $V=V_i$ we have $m\cM((V-1)P)=\cM(V^2P')$, as one checks on powers of $V$. With $P=(V-1)^{l-1}$ this gives $M_0=1$, $M_1=0$ and
\[
   M_l=\frac{l-1}{m-l+1}(M_{l-2}+2M_{l-1})\qquad(2\le l\le m) .
\]
Fix $l$ and put $\epsilon=4\sqrt{l/m}\le1$. By induction $0\le M_{l'}\le\epsilon^{l'}$ for $l'\le l$, because $\frac{l'-1}{m-l'+1}\le\frac{2l}m=\frac{\epsilon^2}8$ and $\frac18(1+2\epsilon)\le1$.

For the second statement, $(4\sqrt{(l+b)/m})^{l}\le(4\sqrt\alpha)^l$, and for $b\ge1$ we have $(l+b)^{b/2}\le b^{b/2}e^{l/2}$. So $M_{l+b}\le(4e^{1/2}\sqrt\alpha)^l(4\sqrt{b/m})^b$. Use $\sqrt\alpha=\zeta^{1/4}$.
\end{proof}

In $S_x$ with $k_x=1$ the constant term is $e^{(1-a_x^2)/2}(a_x^2-1-y_i)$. We mark the variable $y_i$ in this place only, and call it $y'_i$. In each part there are at most $j$ such $x$, so the degree in $y'_i$ is at most $j$. Give $y_i$ the weight $\delta_V$ and $y'_i$ the weight $4\epsilon_J$. For a polynomial in these variables let $\abs{\cdot}_w$ be the sum of the moduli of its coefficients multiplied by the weights. This norm is submultiplicative. By \cref{lem:moments} $\abs{\cM(P)}\le\abs P_w$ for all terms under consideration.

For $0\le\xi\le\frac1{10}$ let $A_x(\xi)=\sum_{l\ge0}\abs{[X_x^l]S_x}_w\,\xi^l$.

\begin{lemma}\label[lemma]{lem:letters}
There is an absolute constant $C_2$ such that
\begin{align*}
   A_x(\xi)&\le1+C_2(D_x\xi+\delta_V\xi^2+\xi^3) &&\text{if }k_x=0,\\
   A_x(\xi)&\le C_2(D_x+\epsilon_J+\xi) &&\text{if }k_x=1,\\
   A_x(\xi)&\le C_2^{k_x} &&\text{if }k_x\ge2 .
\end{align*}
If $k_x\ge1$ then $A_x(\xi)-A_x(0)\le C_2^{k_x}\xi$.
\end{lemma}

\begin{proof}
Since $a_x\le2$, the exponential series have bounded norms for $\xi\le1$. Write $a=a_x$, $V=V_{i(x)}$. For $k_x=0$ the constant term $ae^{(1-a^2)/2}$ is at most $1$. Up to the factor $e^{(1-a^2)/2}$ the coefficients of $X_x$ and $X_x^2$ are
\[
   V(a^2-1),\qquad\tfrac a2\big(V^2(a^2-1)+1-V^2\big) .
\]
Their norms are at most $C D_x$ and $C(D_x+\delta_V)$. The linear coefficient has no error $\delta_V$ without the factor $D_x$. This is important below. For $k_x=1$ consider the constant term. For $k_x\ge2$ use $\abs{P_{k}}_w\le2^{k-1}(4+2k)$.
\end{proof}

\begin{lemma}\label[lemma]{lem:wordbound}
For $3j+2h\le n_*$ and every $\mathbf f$
\[
   \abs{\cM(\cW_h(\mathbf f))}\le C\,r^{-h}\,e^{CJ+m^{-1/2000}m\tau}\prod_{x:\,k_x=1}(D_x+m^{\eta}\epsilon_J) .
\]
\end{lemma}

\begin{proof}
For $q\ge2$ \cref{lem:drops} gives
\[
  \abs{(B^q)_{xy}}\le Cm^{-1+2\eta}\Big(1-\frac g2\Big)^{q-2},\qquad\abs{\tr(B^q)}\le C\Big(1-\frac g2\Big)^{q-2},
\]
by using the norm of a row, of a column, and the operator norm for the other factors. Also $\abs{B_{xy}}\le Cm^{-1+\eta}$. Since $r(1-\frac g2)<1$, the sum of the moduli of the coefficients of $H_{xy}$, with weight $r$ for $t$, is at most $C_3m^{-1+2\eta}$, and the same sum for $\cD_t$ is at most $C$.

Apply $\cL^H$ to a monomial in $X$ of degree $2p$. The result is the sum over the perfect matchings of its $2p$ factors of the products of the entries of $H$. There are at most $(2p)^p$ matchings. So the weighted norm of the result is at most
\[
   \big(2pC_3m^{-1+2\eta}\big)^p=4^{-p}\xi_p^{2p},\qquad\xi_p=m^{\eta}\Big(\frac{8C_3p}m\Big)^{1/2} .
\]
Sum over the monomials of degree $2p$ in $\prod S_x$. The part of degree $2p$ contributes at most $4^{-p}\prod_xA_x(\xi_p)$. Here $p\le h\le n_*$, so $\xi_p\le Cm^\eta\sqrt\alpha\le\frac1{10}$. It follows that
\begin{equation}\label{eq:psum}
   \abs{\cM(\cW_h(\mathbf f))}\le C\,r^{-h}\sum_{p=0}^h4^{-p}\prod_xA_x(\xi_p) .
\end{equation}
By \cref{lem:letters} the product over the $x$ with $k_x=0$ is at most the exponential of
\[
   C_2\big(\xi_p\sum_xD_x+3m\delta_V\xi_p^2+3m\xi_p^3\big)\le C\big(m^{2\eta}\sqrt\alpha\,m\tau+m^{2\eta}\delta_Vp+m^{3\eta}\sqrt\alpha\,p\big)\le m^{-1/2000}m\tau+\frac p8,
\]
since $\sqrt\alpha=m^{-1/1600}$ and $\delta_V=m^{-1/3200}$. For the $x$ with $k_x=1$, at most $3j$ in number, replacing $D_x+\epsilon_J+\xi_p$ by $D_x+m^\eta\epsilon_J$ costs a factor at most
$(1+C\sqrt{p/J})^{3j}\le e^{C\sqrt{pJ}}\le e^{p/8+CJ}$. The remaining $x$ give at most $C_2^{3j}$. The sum over $p$ converges.
\end{proof}

\subsection{Summation over the triples}
Two equal triples $f_i=f_{i'}$ in $\mathbf f$ form an \emph{isolated pair} if no other triple of $\mathbf f$ contains an element of $f_i$. The elements of an isolated pair have $k_x=2$. They do not give small factors in \cref{lem:wordbound}. All other triples give a gain.

\begin{lemma}\label[lemma]{lem:free}
Let $R_0=m^{1/4000}$ and $1\le b\le J\le2n_*$. Then
\[
   \sum_{\mathbf f}\prod_{i=1}^b\mu(f_i)\prod_{x:k_x=1}(D_x+m^\eta\epsilon_J)\le\big(Cm^{4\eta}R_0^{-1/6}\big)^b\,\epsilon_J^{2b}\,\exp\big(3m^{\eta}R_0\epsilon_Jm\tau\big),
\]
where the sum is over the sequences $\mathbf f=(f_1,\dots,f_b)$ without isolated pairs.
\end{lemma}

\begin{proof}
Write $\epsilon=\epsilon_J$. We have $R_0\epsilon\le2m^{1/4000-1/1600}\le1$. We first replace $D_x+m^\eta\epsilon$ by $m^\eta(D_x+\epsilon)$. This accounts for a factor $m^{3\eta b}$. Put
\[
   D'_x=\frac{D_x}{1+m^\eta R_0\tau/\epsilon},\qquad W_x=\epsilon+D'_x,\qquad U_x=\epsilon+R_0D'_x .
\]
Replacing $D_x+\epsilon$ by $W_x$ costs at most $(1+m^\eta R_0\tau/\epsilon)^{3b}\le\exp(3m^\eta R_0\epsilon m\tau)$, as $b\le J=m\epsilon^2$. By the bound for $\sum D_x$ we have $\sum_xD'_x\le Cm\epsilon/R_0$, so $\sum_xU_x\le Cm\epsilon$.

Consider the triples in some order. At the $i$-th step let $\cB$ be the set of elements that occur in the previous triples, so $\card{\cB}\le3J$. Put
\[
  p_x=\frac{U_x}\epsilon+\frac{\bOne_{\{x\in\cB\}}}{\epsilon^2},\qquad Q_i=1+\sum_{x\in f_i}p_x+\sum_{x\ne y\in f_i}p_xp_y .
\]
Since $\sum_xp_x\le Cm$, the bounds for the marginals of $\mu$ give $\sum_{f_i}\mu(f_i)Q_i\le Cm^\eta$ for all previous triples. Summing over the last triple first, we get
\begin{equation}\label{eq:qsum}
    \sum_{\mathbf f}\prod_i\mu(f_i)Q_i\le(Cm^\eta)^b .
\end{equation}

Fix $\mathbf f$ and an order. For a triple $f_i$ let $\mathsf u$ be the number of its elements in $\cB$ and $\mathsf v$ the number of its elements with $k_x=1$. Put
\[
  \mathsf p_i=2\min(\mathsf u,2)+\min(\mathsf v,2-\min(\mathsf u,2)),\qquad\mathsf b_i=\bOne_{\{\mathsf v=3\}} .
\]
Then
\begin{equation}\label{eq:pay}
   \epsilon^{-\mathsf p_i}R_0^{\mathsf b_i}\prod_{x\in f_i,\,k_x=1}W_x\le CQ_i .
\end{equation}
Indeed $\epsilon^{-2}\le p_x$ for $x\in\cB$, and $\epsilon^{-1}W_x\le p_x$. At most two elements are used in this way. Each other element with $k_x=1$ has $W_x\le C$. If $\mathsf v=3$ use in addition
\[
   R_0W_xW_y=R_0\epsilon^2+R_0\epsilon(D'_x+D'_y)+R_0D'_xD'_y\le C(U_x+U_y),
\]
which holds because $R_0\epsilon\le1$ and $D'_x\le3$, and $W_z\le U_z$ for the third element.

Now take a uniformly random order of the $b$ triples. We claim
\begin{equation}\label{eq:orders}
   \E\,\mathsf p_i\ge2,\qquad\E(\mathsf p_i+\mathsf b_i)\ge2+\tfrac16 .
\end{equation}
An element with $k_x\ge2$ is in $\cB$ with probability $1-\frac1{k_x}\ge\frac12$.
\begin{itemize}
\item If $\mathsf v=3$, then $\mathsf p_i=2$ and $\mathsf b_i=1$.
\item If $\mathsf v=2$, then $\mathsf p_i=2+\mathsf u$ and $\E\mathsf u\ge\frac12$.
\item If $\mathsf v=1$, then $\mathsf p_i\ge1+\frac32\mathsf u$ and $\E\mathsf u\ge1$.
\item Let $\mathsf v=0$. Then $\mathsf p_i=2\min(\mathsf u,2)\ge\frac43\mathsf u$. If some element has $k_x\ge3$ then $\E\mathsf u\ge\frac23+1=\frac53$, and $\E\mathsf p_i\ge\frac{20}9$. If all three elements have $k_x=2$, each of them occurs in exactly one other triple. These are not all the same triple, since there is no isolated pair. So there are at least two other triples involved, and $\mathsf u=3$ has probability at most $\frac13$. As $\E\mathsf u=\frac32$, we get $\E\mathsf p_i=2\E\mathsf u-2\Prob(\mathsf u=3)\ge3-\frac23$.
\end{itemize}
Since $R_0\epsilon\le1$, Jensen's inequality and \eqref{eq:orders} give
\[
  \E\Big[\epsilon^{-\sum\mathsf p_i}R_0^{\sum\mathsf b_i}\Big]\ge(\epsilon R_0)^{-\E\sum\mathsf p_i}R_0^{\E\sum(\mathsf p_i+\mathsf b_i)}\ge(\epsilon R_0)^{-2b}R_0^{2b+b/6}=\epsilon^{-2b}R_0^{b/6} .
\]
The product of the $W_x$ over the $x$ with $k_x=1$ does not depend on the order. Multiply \eqref{eq:pay} over $i$, take the expectation over the order, and sum over $\mathbf f$ with \eqref{eq:qsum}. We get
$\sum_{\mathbf f}\prod\mu(f_i)\prod_{k_x=1}W_x\le\epsilon^{2b}R_0^{-b/6}(Cm^\eta)^b$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:sectorbound}]
Let $\mathbf f$ have $j=2l+b$ triples, among them $l$ isolated pairs. The positions of the pairs can be chosen in $\frac{j!}{2^ll!\,b!}$ ways. The sum of $\mu(f)^2$ over all $f$ is $\sigma_\mu/m^2$. The remaining $b$ triples have no isolated pair, and their elements have $k_x=1$ in $\mathbf f$ if and only if this is so among these $b$ triples. We drop the condition that the pairs are disjoint from everything else, which only increases the sum of non-negative terms. We use \cref{lem:wordbound,lem:free}, $(m)_{j+h}\le m^{j+h}$ and
\[
   \frac1{j!}\cdot\frac{j!}{2^ll!\,b!}\,m^j\Big(\frac{\sigma_\mu}{m^2}\Big)^l\epsilon_J^{2b}=\frac{\sigma_\mu^l}{2^ll!}\cdot\frac{J^b}{b!},\qquad\frac{J^b}{b!}\le e^J .
\]
Also $\lambda^{-j-h}\le(1-\zeta)^{-j-h}\le e^jr^{h/2}$. So the terms in \eqref{eq:expansion} with given $l,b,h$ have a sum of moduli at most
\begin{equation}\label{eq:terms}
   C\lambda^m\exp\big(m^{-1/4000}m\tau\big)\,\frac{C^l}{l!}\,\big(Cm^{4\eta}R_0^{-1/6}\big)^b\,r^{-h/2} .
\end{equation}
Here we used $m^{-1/2000}+3m^\eta R_0\epsilon_J\le m^{-1/4000}$, which follows from $R_0\epsilon_J\le2m^{1/4000-1/1600}$. Since $m^{4\eta}R_0^{-1/6}=m^{4\eta-1/24000}\to0$, the sum over $l,b,h$ converges, and \eqref{eq:sectorbound} follows.
\end{proof}

\subsection{The main term}
\begin{proof}[Proof of \eqref{eq:sectorvalue}]
Let $u$ be central, so $m\tau\le30\log m$. The exponential in \eqref{eq:terms} is $1+o(1)$. After division by $\lambda^m$ the terms with $b\ge1$ contribute $o(1)$, and the terms with large $l$ or $h$ are uniformly small. So we fix $l$ and $h$, and consider the words $\mathbf f$ that consist of $l$ isolated pairs. Then $j=2l$ and $k_x\in\{0,2\}$.

\emph{The value of a word.} Consider the contribution of the parts of degree $2p$ with $1\le p\le h$ in the proof of \cref{lem:wordbound}. Only terms with a positive power of some $X_x$ occur. So we can replace $\prod A_x(\xi_p)$ by $\prod A_x(\xi_p)-\prod A_x(0)$. By \cref{lem:letters} the elements with $k_x=0$ have $A_x(0)\le1$, and their product changes by at most
$\exp(C(m^{2\eta}\sqrt\alpha\,m\tau+m^{2\eta}\delta_Vh+m^{3\eta}\sqrt\alpha\,h))-1=o(1)$. The $3l$ elements with $k_x=2$ change by $O(\xi_p)$. So these contributions are $o(1)$. What remains is $p=0$. Since the product of all $e^{(1-a_x^2)/2}$ is $1$,
\[
   \cM(\cW_h(\mathbf f))=[t^h]\cD_t\cdot\cM\Big(\prod_{k_x=0}a_x\prod_{k_x=2}a_x(a_x^2-2V_{i(x)})\Big)+o(1) .
\]
By (H3) we have $a_x=1+o(1)$ for all $x$ and $\prod_xa_x=1+o(1)$. The form $\cM$ acts on a polynomial of degree at most $3l$, and $M_q=o(1)$ for every fixed $q\ge1$. So we may put $V_i=1$, and the second factor is $(-1)^{3l}\prod_xa_x+o(1)$.

Each coefficient $[t^h]\cD_t$ is a polynomial in the traces $\tr(B^q)$, $2\le q\le h$. By \cref{lem:drops}(iii)
\[
   \abs{\tr(B^q)-\tr(B_0^q)}\le q\norm{B-B_0}_\HS\max(\norm B_\HS,\norm{B_0}_\HS)=o(1) .
\]
So we can replace $B$ by $B_0$ in $\cD_t$, for fixed $h$.

\emph{The sum over the words.} By (H3) $u[e]=1+o(1)$ on the support of $\mu$ and $a_x=1+o(1)$. So $\phi[e]=1+o(1)$, and $\Phi\prod_xa_x=\prod_x\ov{u_x}=1+o(1)$. We have $(m)_{j+h}/m^{j+h}\to1$ and $\lambda^{-j-h}\to1$. We need the sum of $\prod\mu(f_i)$ over the words. The pairs can be arranged in $\frac{(2l)!}{2^ll!}$ ways, and without the condition of disjointness the sum of the products of $\mu(f)^2$ is $(\sigma_\mu/m^2)^l$. For given $x\in\Omega_i$ and $j\ne i$
\[
   \sum_{f\ni x}\mu(f)^2\le\sum_{y\in\Omega_j}\Big(\frac{d(x,y)}{m^2}\Big)^2\le m^{-3+2\eta} .
\]
So the words in which two of the pairs have a common element contribute at most $C_lm^{-2(l-1)}\cdot m^{-3+2\eta}=o(m^{-2l})$. Together with the factors $m^{j}/j!$ and $(-1)^j=1$ in \eqref{eq:expansion}, the terms with given $l$ and $h$ have the sum
\[
   \lambda^m\Big(\frac{m^{2l}}{(2l)!}\cdot\frac{(2l)!}{2^ll!}\Big(\frac{\sigma_\mu}{m^2}\Big)^l(-1)^{3l}[t^h]\cD_t(B_0)+o(1)\Big)=\lambda^m\Big(\frac{(-\sigma_\mu/2)^l}{l!}[t^h]\cD_t(B_0)+o(1)\Big) .
\]
Sum over $l$ and $h$. The tails are uniformly small, also for the series on the right side. Since $\sum_h[t^h]\cD_t(B_0)=\cD(B_0)$, we obtain \eqref{eq:sectorvalue}. This completes the proof of \cref{prop:sector} and of \cref{thm:matchings}.
\end{proof}

\leansection
\section*{Use of artificial intelligence}

The author directed the project. Astra 6.3, used through Codex,
developed the proof and its shorter version, on which this article is based. Claude Opus 5.6 (Anthropic)
reviewed the proof, found some simplifications, and wrote the manuscript
and the Lean formalization. No human expert has reviewed the proofs.

\appendix
\section{Deformation of the Gaussian integral}\label{sec:contour}

We prove the estimate \eqref{eq:contourbound}. If one puts absolute values in the integral, one loses an exponential factor, because $\widetilde\cF$ and $\widetilde P$ are large at different places.
We therefore move the conjugate variables. The polynomial $\widetilde P$ is then evaluated at a point $w$ near which $\widetilde\cF$ has almost the same value as at $z$. The argument is from~\cite{Vine}. Here the gain $\zeta$ depends on $m$, and we have to follow the dependence of all parameters.

\begin{lemma}\label[lemma]{lem:contour}
Let $\mu$ satisfy \textup{(H1)}, let $m$ be large, and let $\widetilde P$ be a polynomial, homogeneous of degree $3m$, such that for each $z\in\C^\Omega$ there is $b\in[0,1]$ with \eqref{eq:sphere}. Then \eqref{eq:contourbound} holds.
\end{lemma}

\begin{proof}
Let $N=3m=\card\Omega$. Put $\delta=\zeta/3$.

\emph{A matrix for the cubic form.} For $y\in\C^\Omega$ consider the matrix $M(y)$ on $\C^\Omega$ with the three blocks
\[
  \Omega_2\times\Omega_3,\qquad\Omega_3\times\Omega_1,\qquad\Omega_1\times\Omega_2,
\]
where the entry at $(x_2,x_3)$ of the first block is $d_*^{-1/2}m^{3/2}\sum_{x_1\in\Omega_1}\mu(x_1,x_2,x_3)y_{x_1}$, and the other blocks are defined cyclically. Let $M_x=M(e_x)$ for the coordinate vectors $e_x$. We claim
\begin{equation}\label{eq:slices}
   \sum_xM_xM_x^*\le I,\qquad\sum_xM_x^*M_x\le I,\qquad\norm{M(y)}_\HS\le\norm y .
\end{equation}
Each of these is the same estimate for the three ways to split the indices of $\mu$. For example, for $f$ on $\Omega_2$ Cauchy--Schwarz gives
\[
 m^3\sum_{x_1,x_3}\Big|\sum_{x_2}\mu(x_1,x_2,x_3)f_{x_2}\Big|^2\le m^3\sum_{x_1,x_3}\frac{d(x_1,x_3)}{m^2}\sum_{x_2}\mu(x_1,x_2,x_3)\abs{f_{x_2}}^2\le d_*\norm f^2 .
\]
If $\norm y,\norm{y'}\le r$ then, changing one factor at a time,
\begin{equation}\label{eq:lipschitz}
   \abs{\widetilde\cF(y)-\widetilde\cF(y')}\le D_0\norm{M(y-y')}_\op r^2,\qquad D_0=9\sqrt3\,d_*^{1/2}\le m^\eta .
\end{equation}

\emph{The deformation.} Let $a>0$ and $0<s<1$ be parameters to be chosen below. For $z\in\C^\Omega$ put
\[
  \varphi(y)=\tfrac14\tr\big((M(y)^*M(y))^2\big),\quad x=\arg\min_y\Big(\tfrac12\norm{z-y}^2+a\varphi(y)\Big),\quad p=z-x,\quad w=p+s^2z .
\]
We regard $\C^\Omega$ as a real space with the scalar product $\Real\ip\cdot\cdot$. With $K=M(y)$ and $K'=M(y')$ the second derivative of $\varphi$ at $y$ in the direction $y'$ is
\[
  \tfrac12\norm{K^*K'+K'^*K}_\HS^2+\norm{K'K^*}_\HS^2\le2\norm{K^*K'}_\HS^2+\norm{K'K^*}_\HS^2 .
\]
It is not negative. So the minimum is unique. Sum over the directions $e_x$ and $\ii e_x$. By \eqref{eq:slices} $\sum_x\norm{K^*M_x}_\HS^2=\tr(KK^*\sum_xM_xM_x^*)\le\norm K_\HS^2$, and similarly for the other term. So the real Hessian of $\varphi$ has trace at most $6\norm y^2$. The equation $x+a\nabla\varphi(x)=z$ shows that $x$ depends smoothly on $z$. With $H=a\nabla^2\varphi(x)\ge0$ the real derivative of $p$ is
\[
   Dp=I-(I+H)^{-1},\qquad0\le Dp\le I,\qquad Dp\le H .
\]
By Euler's identity $\Real\ip xp=a\Real\ip x{\nabla\varphi(x)}=4a\varphi(x)\ge0$. Therefore
\begin{equation}\label{eq:prox}
  \norm x,\norm p\le\norm z,\qquad a\norm{M(x)}_\op^4\le4a\varphi(x)\le\norm z^2,\qquad\Real\ip wz\ge\norm p^2+s^2\norm z^2 .
\end{equation}

\emph{Change of contour.} We claim
\begin{equation}\label{eq:newcontour}
  \int\widetilde\cF(z)^m\,\ov{\widetilde P(z)}\,e^{-\norm z^2}dz=\int\widetilde\cF(z)^m\,\ov{\widetilde P(w)}\,e^{-\sum_xz_x\ov{w_x}}\det(\partial_{\bar z}\ov w)\,dz .
\end{equation}
For $0\le t\le1$ let $W=(1-t)\bar z+t\ov w$, $\mathsf A=\partial_{\bar z}W$, and let $\mathsf J_x$ be the determinant of $\mathsf A$ with the column $x$ replaced by $\partial_tW$. For an entire function $\mathsf U(z,W)$,
\[
   \partial_t\big(\mathsf U(z,W)\det\mathsf A\big)=\sum_x\partial_{\bar z_x}\big(\mathsf U(z,W)\mathsf J_x\big) .
\]
Indeed the terms with derivatives of $\mathsf U$ agree by Cramer's rule, $\mathsf A\mathsf J=(\det\mathsf A)\partial_tW$. When the determinants are differentiated, the terms with second derivatives of $W$ and derivatives in two different columns cancel in pairs. Apply this to
$\mathsf U(z,W)=\widetilde\cF(z)^m\,\ov{\widetilde P(\ov W)}\,\exp(-\sum_xz_xW_x)$. By \eqref{eq:prox} and $\norm z^2\ge s^2\norm z^2$ the exponential is at most $e^{-s^2\norm z^2}$ in modulus. For fixed $m$ the other factors and their derivatives have at most polynomial growth. For the second derivatives of $x$ note that $(I+H)^{-1}$ has norm at most $1$ and that the third derivatives of $\varphi$ are linear. So the integral of the right side is $0$, which proves \eqref{eq:newcontour}.

The complex linear part of $Dp$ is the average of $Dp$ and its conjugate by multiplication by $\ii$. It is a positive semidefinite Hermitian map $\mathsf C$, with complex trace at most half of the real trace of $Dp$, that is, at most $3a\norm x^2$. As $\partial_{\bar z}\ov w=s^2I+\ov{\mathsf C}$, the inequality $1+t\le e^t$ for the eigenvalues gives
\begin{equation}\label{eq:jacobian}
   \abs{\det(\partial_{\bar z}\ov w)}\le s^{2N}\exp\Big(\frac{3a}{s^2}\norm z^2\Big) .
\end{equation}

\emph{Parameters.} Put
\[
   \rho=\frac\delta{100},\qquad h=\frac{\delta^2}{20000},\qquad s=\frac{h^3}{2D_0},\qquad a=\frac{\rho s^6}3,\qquad R=\sqrt N+\norm p+s\norm z .
\]
Then $\norm w\le R$ and $\norm{w-p}=s^2\norm z\le sR$. We claim $\norm{M(x)}_\op\le s^4R$. By \eqref{eq:prox}
\[
   \norm{M(x)}_\op^4\le\frac{\norm z^2}a\le\frac{R^2}{as^2},
\]
so it is enough that $as^{18}N\ge1$, that is $N\ge3\rho^{-1}s^{-24}$. Here $s^{-1}\le C\delta^{-6}m^{\eta}$. So the right side is at most $C\delta^{-145}m^{24\eta}\le Cm^{145/400+24\eta}\le m^{0.37}$, and the claim holds for large $m$.

Apply \eqref{eq:lipschitz} first to $z$ and $p$, whose norms are at most $R/s$, then to $p$ and $w$. Since $z-p=x$,
\begin{equation}\label{eq:transport}
   \abs{\widetilde\cF(z)-\widetilde\cF(w)}\le D_0\big(s^4R\cdot s^{-2}R^2+sR\cdot R^2\big)\le2D_0sR^3=(hR)^3 .
\end{equation}

\emph{The estimate.} Let $b$ be the number in \eqref{eq:sphere} for the point $w$. Then
\[
  \abs{\widetilde\cF(z)}^m\abs{\widetilde P(w)}\le m^5\big(b^3\abs{\widetilde\cF(z)}\big)^m\norm w^{N}
  \le m^5\big(((1-\delta)\norm w)^3+(hR)^3\big)^m\norm w^N .
\]
This is at most $m^5\big(((1-\delta)\norm w+hR)\norm w\big)^N$. Since $\norm w^2-\norm p^2\le2R\cdot sR\le2hR^2$, we obtain the bound
\[
   m^5\big((1-\delta)\norm p^2+3hR^2\big)^N .
\]
By \eqref{eq:prox}, \eqref{eq:jacobian} and $3a/s^2=\rho s^4\le\rho s^2$, the exponential times the determinant is at most
\[
   s^{2N}e^{-\norm p^2-\rho s^2\norm z^2}\,e^{-(1-2\rho)s^2\norm z^2} .
\]
Let $\norm p=\sqrt N\,\mathsf a$ and $s\norm z=\sqrt N\,\mathsf b$. We have $\mathsf a^2e^{1-\mathsf a^2}\le1$ and
\[
  (1+\mathsf a+\mathsf b)^2e^{1-\mathsf a^2-\rho\mathsf b^2}\le3e(1+\mathsf a^2+\mathsf b^2)e^{-\mathsf a^2-\rho\mathsf b^2}\le3e\Big(1+\frac1{e\rho}\Big)\le\frac{9e}\rho .
\]
So
\[
  \big((1-\delta)\mathsf a^2+3h(1+\mathsf a+\mathsf b)^2\big)e^{1-\mathsf a^2-\rho\mathsf b^2}\le1-\delta+\frac{27eh}\rho\le1-\frac\delta2 ,
\]
because $27eh/\rho=2700e\,\delta/20000<\delta/2$. Hence the absolute value of the integral in \eqref{eq:newcontour} is at most
\[
   m^5\Big(\frac Ne\Big)^N\Big(1-\frac\delta2\Big)^N\int s^{2N}e^{-(1-2\rho)s^2\norm z^2}dz=m^5\Big(\frac Ne\Big)^N\Big(1-\frac\delta2\Big)^N\frac{\pi^N}{(1-2\rho)^N} .
\]
Since $(N/e)^N\le N!$ and $(1-\frac\delta2)\le(1-\frac\delta4)(1-2\rho)$, this proves \eqref{eq:contourbound}.
\end{proof}


\begin{thebibliography}{99}
\raggedright

\bibitem{AHMV}
N. Alon, P. Haxell, A. Milojevi\'c and J. Verstra\"ete,
\emph{Spanning subhypergraphs with degree constraints},
\arxiv{2609.13002v2}, 2026.

\bibitem{BM}
C. Bowtell and R. Montgomery, \emph{Almost every Latin square has a
decomposition into transversals}, \arxiv{2501.05438v1}, 2025.

\bibitem{CW}
N. J. Cavenagh and I. M. Wanless, \emph{Partitions of Latin squares into
symmetric $2$-plexes}, \arxiv{2612.50637v1}, 2026.

\bibitem{EWpart}
J. Egan and I. M. Wanless, \emph{Indivisible partitions of latin
squares}, J. Statist. Plann. Inference \textbf{141} (2011), 402--417.
\doi{10.1016/j.jspi.2010.06.020}.

\bibitem{Halasz}
K. C. Halasz, \emph{Among graphs, groups, and Latin squares}, Ph.D.
thesis, Simon Fraser University, 2021.

\bibitem{M}
R. Montgomery, \emph{A proof of the Ryser--Brualdi--Stein conjecture for
large even $n$}, \arxiv{2310.19779v1}, 2023.

\bibitem{Msurvey}
R. Montgomery, \emph{Transversals in Latin squares},
\arxiv{2406.19873v1}, 2024.

\bibitem{Pula}
K. Pula, \emph{A generalization of plexes of Latin squares}, Discrete
Math. \textbf{311} (2011), 577--581.
\doi{10.1016/j.disc.2011.01.007}. Numbering from \arxiv{1008.0176v1}.

\bibitem{Vine}
E. Vine, \emph{Counting partial transversals in Latin squares and
matchings in Steiner triple systems}, Zenodo, 2026.
\doi{10.5281/zenodo.25770847}.

\bibitem{Wanless}
I. M. Wanless, \emph{A generalisation of transversals for Latin
squares}, Electron. J. Combin. \textbf{9} (2002), R12.
\doi{10.37236/1629}.

\end{thebibliography}
\end{document}